\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Critical site percolation dies on (almost) every quasi-transitive graph},pdfauthor={Yan Ru Pei},pdfkeywords={site percolation, critical percolation, quasi-transitive graphs, Benjamini--Schramm conjecture, two-cluster bound}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\cC}{\mathcal C}
\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}
\newcommand{\cD}{\mathcal D}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\pb}{p_c^{\mathrm{bond}}}
\newcommand{\lr}{\leftrightarrow}
\newcommand{\nlr}{\mathrel{\not\leftrightarrow}}

\newcommand{\ps}{p_c^{\mathrm{site}}}
\newcommand{\gr}{\mathrm{gr}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\setlist{itemsep=1pt,topsep=3pt}

\title{Critical site percolation dies on (almost) every quasi-transitive graph}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 3, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24791513}{DOI 10.5281/zenodo.24791513}}}
\begin{document}
\maketitle

\begin{abstract}
Benjamini and Schramm conjectured in 1996 that critical site percolation has no infinite cluster on
any quasi-transitive graph with $p_c<1$. We prove this for quasi-transitive graphs with polynomial
growth along a sequence of radii, for all quasi-transitive graphs of exponential growth, and for
quasi-transitive graphs of subexponential growth whose simple random walk satisfies
$p_n(v,v)\le\exp(-cn^\gamma)$ for some $\gamma\in(1/2,1]$. The exponential case includes a complete
proof of the site, quasi-transitive form of Tim\'ar's theorem for nonunimodular automorphism groups.
Two further results reach into intermediate growth. First, the return-probability condition can be
traded against the displacement of the walk: it suffices that $(1-\gamma)\nu<\gamma$ when
$d(X_0,X_t)\le Ct^\nu$ with probability bounded below, and growth at most $\exp(Ar^b)$ with $b<1$
lowers the threshold to $\gamma>1/(3-b)$. Second, with no return-probability hypothesis at all,
critical site percolation has no infinite cluster on graphs of subexponential growth that carry an
equivariant $\Z^2$-valued coordinate with connected slabs, for instance $H\square\Z^2$ for every
quasi-transitive $H$ of subexponential growth, such as a Cayley graph of the first Grigorchuk group.
The conjecture remains open for the quasi-transitive graphs of intermediate growth that satisfy
neither set of hypotheses. Towards them we prove a site form of the depth-first pivotal second-moment
bound used in the bond proof. On the graphs covered, the percolation probability is continuous on
$[0,1]$; and on those of polynomial scales, exponential growth or return-probability decay with
$\gamma\in(1/2,1]$, for site probabilities constant on the orbits of an automorphism group with
finitely many orbits, the set of percolating parameters is open, except possibly for nonunimodular
groups with at least two orbits on nonamenable graphs. This includes mixed site--bond percolation.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The site form of the Benjamini--Schramm conjecture}

Let $G=(V,E)$ be an infinite, connected, locally finite graph. In \emph{Bernoulli site
percolation} with parameter $p\in[0,1]$, each vertex is \emph{open} independently with probability
$p$ and \emph{closed} otherwise; $\Pp_p$ denotes the law. The open cluster $C_x$ of a vertex $x$ is
the set of vertices joined to $x$ by a path all of whose vertices, endpoints included, are open; in
particular $C_x=\varnothing$ when $x$ is closed. Write $\theta_x(p)=\Pp_p(|C_x|=\infty)$ and
\[
\ps(G)=\inf\{p\in[0,1]:\Pp_p(\text{there is an infinite open cluster})>0\}.
\]
The graph is \emph{quasi-transitive} if its automorphism group $\Aut(G)$ has finitely many orbits
on $V$, and \emph{vertex-transitive} if it has one.

Benjamini and Schramm's study of percolation beyond $\Z^d$ is written for site percolation:
``Throughout the paper, site percolation is discussed. Except when dealing with planar graphs, the
results and questions remain equally valid, with only minor modifications, for bond percolation''
\cite[p.~72]{BS96}. Their criticality conjecture reads
\begin{quote}
``Critical percolation dies in every almost transitive graph (assuming $p_c<1$).''
\cite[Conjecture~4, p.~75]{BS96}
\end{quote}
where almost transitive means quasi-transitive \cite[p.~72]{BS96}. In its original form, then,
the conjecture asserts that $\theta_x(\ps(G))=0$ for every vertex $x$ whenever $G$ is
quasi-transitive and $\ps(G)<1$.

The bond form was recently proved on every quasi-transitive graph in a manuscript produced by an AI
system and released by OpenAI~\cite{OAIQT}; it has not been refereed. That theorem does not give the
site form, and the site form is the more general one: bond percolation on a graph $H$ is site
percolation on its line graph, which is quasi-transitive when $H$ is, so a site theorem implies the
corresponding bond theorem but not conversely. For site percolation the conjecture was known on
$\Z^2$~\cite[Theorem~2(b)]{Rus81}, on $\Z^d$ in high dimensions~\cite[p.~335]{HS90},
\cite[Theorem~1.1]{HM20}, on $\Z^3$~\cite[Theorem~1.1]{OAIZ3} and on $\Z^d$ for every
$d\ge3$~\cite{Site26}; on nonamenable graphs whose automorphism group is
unimodular~\cite[Theorem~1.3]{BLPS99b}, \cite[Theorem~8.21]{LP16}; and on vertex-transitive graphs
whose automorphism group is nonunimodular~\cite[Auxiliary Lemma~5.F]{TN26}.

\subsection{Results}

Throughout, graphs are simple unless stated otherwise; Remark~\ref{rem:multigraph} extends
Theorems~\ref{thm:main} and~\ref{thm:nonunimod} to graphs with loops and multiple edges. Let $d(x,y)$ be the graph distance,
$B(x,r)=\{y:d(x,y)\le r\}$, and
\[
V_-(r)=\min_{x\in V}|B(x,r)|,\qquad V_+(r)=\max_{x\in V}|B(x,r)|,
\]
which are finite for quasi-transitive $G$. The limit $\gr(G)=\lim_{r\to\infty}V_+(r)^{1/r}$ exists
\cite[Lemma~2.1]{OAIQT}. We say that $G$ has \emph{exponential growth} if $\gr(G)>1$, and
\emph{subexponential growth} otherwise; in the latter case $\log V_+(r)=o(r)$. A graph is
\emph{amenable} if $\inf_K|\partial_E K|/|K|=0$, where $K$ ranges over finite nonempty vertex sets
and $\partial_E K$ is the set of edges with exactly one endpoint in $K$. The group $\Aut(G)$ is
\emph{unimodular} if $|\Stab_x y|=|\Stab_y x|$ whenever $x$ and $y$ lie in one orbit, where
$\Stab_x y=\{\gamma y:\gamma\in\Aut(G),\ \gamma x=x\}$~\cite[Chapter~8]{LP16}.

\begin{theorem}\label{thm:main}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph with $\ps(G)<1$. Suppose
that one of the following holds.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textup{(Polynomial scales.)} There are $d<\infty$ and radii $R_j\to\infty$ with
$V_-(R_j)\le R_j^d$.
\item \textup{(Exponential growth.)} $\gr(G)>1$.
\end{enumerate}
Then Bernoulli site percolation at $p_c=\ps(G)$ has almost surely no infinite cluster;
equivalently, $\theta_x(p_c)=0$ for every vertex $x$.
\end{theorem}

Parts of case (2) are known. For nonamenable graphs whose automorphism group is unimodular it
is~\cite[Theorem~1.3]{BLPS99b}, \cite[Theorem~8.21]{LP16}. For vertex-transitive graphs whose
automorphism group is nonunimodular it is due to Tran and Nguyen~\cite[Auxiliary Lemma~5.F]{TN26},
who combine Hutchcroft's argument~\cite{Hut16} with Tim\'ar's theorem~\cite[Corollary~5.7]{Tim06} and
his remark that his proofs apply to site percolation~\cite[Remark~5.11]{Tim06}. We have not found the
amenable subcase written elsewhere; it combines Hutchcroft's argument with a site Burton--Keane
theorem for quasi-transitive amenable graphs (Proposition~\ref{prop:BK}). The remaining graphs are
not vertex-transitive and have a nonunimodular automorphism group. For them we prove the following
theorem in Section~\ref{sec:nonunimod}.

\begin{theorem}\label{thm:nonunimod}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph such that $\Aut(G)$ is
nonunimodular and $\ps(G)<1$. Then critical Bernoulli site percolation on $G$ has almost surely no
infinite cluster. \textup{(}Vertex-transitivity is neither assumed nor excluded.\textup{)}
\end{theorem}

For bond percolation, Hutchcroft notes that Tim\'ar's proof ``easily extends to the
quasi-transitive case''~\cite[p.~946]{Hut16}, without giving the details. Section~\ref{sec:nonunimod}
gives a complete proof of the site, quasi-transitive form of Tim\'ar's argument, and along the way
complete arguments in place of several of its steps that we were unable to verify as written
(Remark~\ref{rem:timar}). A nonunimodular automorphism group forces nonamenability, hence exponential
growth (Section~\ref{sec:prelim}), so Theorem~\ref{thm:nonunimod} is the nonunimodular part of case (2)
of Theorem~\ref{thm:main}; Section~\ref{sec:exponential} proves the rest of that case.

Case (1) contains every graph of polynomial growth. More generally, a quasi-transitive graph of
subexponential growth satisfies (1) unless $\log V_-(r)/\log r\to\infty$~\cite[Section~2.2]{OAIQT}.
The remaining subexponential graphs, with $\log V_+(r)=o(r)$ and $\log V_-(r)/\log r\to\infty$, are
said to have \emph{intermediate growth}. For a part of this class we prove a quantitative statement.
Let $p_n(u,v)$ denote the $n$-step transition probabilities of simple random walk on $G$, and
consider, for $c>0$ and $0<\gamma\le1$, the return-probability bound
\begin{equation}\label{eq:HK}
p_n(v,v)\le\exp(-cn^\gamma)\qquad\text{for every }v\in V\text{ and }n\ge1.
\tag{$\mathrm{HK}_{\gamma,c}$}
\end{equation}

\begin{theorem}\label{thm:HH}
Let $G$ be an infinite, connected, locally finite, quasi-transitive simple graph with maximum degree
$M$. Assume that $\log V_+(r)=o(r)$ and that $G$ satisfies \eqref{eq:HK} for some $c>0$ and
$\gamma\in(1/2,1]$. Put $\alpha=(1-\gamma)/\gamma\in[0,1)$. Then for every
$\beta\in[0,1-\alpha)=[0,(2\gamma-1)/\gamma)$ there is $K_\beta<\infty$ such that
\[
\sup_{v\in V}\E_p\exp\bigl[\log^\beta\max(1,|C_v|)\bigr]\le K_\beta
\qquad\text{for every }p\le\ps(G).
\]
In particular $\ps(G)<1$, and critical Bernoulli site percolation on $G$ has almost surely no infinite
cluster.
\end{theorem}

The return-probability bound forces superpolynomial growth: by the Cauchy--Schwarz inequality,
$p_{2n}(v,v)\ge 1/(M|B(v,n)|)$, so $|B(v,n)|\ge M^{-1}\exp(c(2n)^\gamma)$. The graphs of
Theorem~\ref{thm:HH} therefore have intermediate growth. Hermon and Hutchcroft describe groups of
intermediate growth whose Cayley graphs satisfy \eqref{eq:HK} with $\gamma\in(1/2,1]$
\cite[Section~1]{HH21}; we have not checked these examples here.

The condition $\gamma>1/2$ can be relaxed when the random walk is known to travel less than
ballistically. Hermon and Hutchcroft state such an extension for bond percolation and do not include
its proof~\cite[Remark~5.1]{HH21}. Section~\ref{sec:beyond-HK} proves the site version.

\begin{theorem}\label{thm:HH-disp}
Let $G$ be an infinite, connected, locally finite, quasi-transitive simple graph with maximum degree
$M$ and $\log V_+(r)=o(r)$. Suppose that the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $G$ satisfies \eqref{eq:HK} for some $c>0$ and $\gamma\in(0,1]$; put $\alpha=(1-\gamma)/\gamma$.
\item There are $\nu\in[1/2,1]$, $C_d<\infty$ and $c_d>0$ such that simple random walk $(X_t)$ on
$G$ satisfies $\mathrm P_v(d(v,X_t)\le C_dt^\nu)\ge c_d$ for every $v\in V$ and every integer $t\ge1$,
where $\mathrm P_v$ is the law of the walk started at $v$.
\item $\nu\alpha<1$, that is, $(1-\gamma)\nu<\gamma$.
\end{enumerate}
Then for every $\beta\in(0,\min\{1,1/\nu-\alpha\})$ there is $K_\beta<\infty$ such that
\[
\sup_{v\in V}\E_p\exp\bigl[\log^\beta\max(1,|C_v|)\bigr]\le K_\beta
\qquad\text{for every }p\le\ps(G).
\]
In particular $\ps(G)<1$, and critical Bernoulli site percolation on $G$ has almost surely no infinite
cluster.
\end{theorem}

Theorem~\ref{thm:HH} is the case $\nu=1$, with $C_d=c_d=1$ since $d(v,X_t)\le t$; there (iii) reads
$\gamma>1/2$. Growth alone supplies a displacement exponent below one, through the Varopoulos--Carne
bound~\cite[Theorem~13.4]{LP16}, which Hermon and Hutchcroft use for zero speed~\cite[Remark~5.3]{HH21}.

\begin{corollary}\label{cor:VC}
Let $G$ be an infinite, connected, locally finite, quasi-transitive simple graph. Suppose that
$V_+(r)\le\exp(Ar^b)$ for every $r\ge1$, for some $A<\infty$ and $b\in(0,1)$, and that $G$ satisfies
\eqref{eq:HK} for some $c>0$ and $\gamma\in(1/(3-b),1]$. Then $\ps(G)<1$, and critical Bernoulli site
percolation on $G$ has almost surely no infinite cluster.
\end{corollary}

Since $1/(3-b)<1/2$, the threshold $\gamma>1/2$ of Theorem~\ref{thm:HH} drops below $1/2$ under
such growth. Conversely, growth bounds limit return-probability bounds: Lemma~\ref{lem:HK-growth}
shows that Theorem~\ref{thm:HH} applies to no graph with $\liminf_rr^{-2/3}\log V_+(r)<\infty$, and
that Corollary~\ref{cor:VC} with exponent $b$ is vacuous unless $b>2-\sqrt2$. We know of no graph that satisfies
the hypotheses of Corollary~\ref{cor:VC} but not those of Theorem~\ref{thm:HH}
(Remark~\ref{rem:scope-HK}).

The next result uses no return-probability bound at all. It applies to graphs with a
$\Z^2$-valued coordinate whose slabs are connected. For $u\in\Z^2$ and an integer $N\ge0$, let
$\cQ(u,N)=u+[-N,N]^2\subseteq\Z^2$.

\begin{theorem}\label{thm:Z2}
Let $G$ be an infinite, connected, locally finite graph, and let a group $\Lambda$ act on $G$ by
automorphisms with finitely many vertex orbits. Let $\pi:V\to\Z^2$ be onto, with edge increments at
most $D_\pi$ in Euclidean norm, such that $\pi(gx)=\pi(x)+a_g$ for an epimorphism $g\mapsto a_g$ from
$\Lambda$ onto $\Z^2$. Suppose that there is an integer $\ell_0\ge0$ such that, for all $u\in\Z^2$
and $N\ge\ell_0$,
\begin{equation}\label{eq:Sprime}
\pi^{-1}(\cQ(u,N-\ell_0))\text{ lies in a single connected component of }G[\pi^{-1}(\cQ(u,N))].
\tag{S$'$}
\end{equation}
If $\log V_+(r)=o(r)$ and $\ps(G)<1$, then $\theta_v(\ps(G))=0$ for every vertex $v$: critical
Bernoulli site percolation on $G$ has almost surely no infinite cluster.
\end{theorem}

\begin{corollary}\label{cor:product}
Let $H$ be a connected, locally finite, quasi-transitive graph with $\log V^H_+(r)=o(r)$, where
$V^H_+$ is the function $V_+$ of $H$. Then critical Bernoulli site percolation on the Cartesian
product $G=H\square\Z^2$ has almost surely no infinite cluster.
\end{corollary}

If $H$ has intermediate growth, then so has $H\square\Z^2$, and no heat-kernel hypothesis is used.
For example, $G$ may be the Cayley graph of $\mathfrak G\times\Z^2$ with respect to
$S\sqcup\{\pm e_1,\pm e_2\}$, where $\mathfrak G$ is the first Grigorchuk group and $S$ is any finite
symmetric generating set of $\mathfrak G$. Whether some of these graphs already satisfy the hypotheses
of Theorem~\ref{thm:HH-disp} or Corollary~\ref{cor:VC} is not known to us either way. Section~\ref{sec:Z2}
proves Theorem~\ref{thm:Z2} and Corollary~\ref{cor:product}.

Together Theorems~\ref{thm:main}, \ref{thm:HH}, \ref{thm:HH-disp} and~\ref{thm:Z2} cover the
following classes.

\begin{corollary}\label{cor:classes}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph with $\ps(G)<1$. Critical
site percolation on $G$ has almost surely no infinite cluster in each of the following cases.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item A finitely generated, virtually nilpotent group acts on $G$ by automorphisms with finitely
many vertex orbits and finite vertex stabilizers. This includes every $\Z^d$-periodic graph, that
is, every graph on which $\Z^d$ acts freely by automorphisms with finitely many vertex orbits, such
as the nearest-neighbour graphs of the face-centred cubic, body-centred cubic, diamond, hexagonal
close-packed and triangular-prism lattices; and every Cayley graph of a finitely generated,
virtually nilpotent group, such as the discrete Heisenberg group.
\item $G$ has exponential growth. This includes every Cayley graph of a finitely generated group of
exponential growth, for instance every nonamenable Cayley graph, such as a regular tree of degree at
least three, and every Cayley graph of the lamplighter group $\Z_2\wr\Z$; and every quasi-transitive
graph whose automorphism group is nonunimodular.
\item $G$ has subexponential growth and satisfies \eqref{eq:HK} for some $c>0$ and $\gamma\in(1/2,1]$.
Here the hypothesis $\ps(G)<1$ is not needed: it follows from Theorem~\ref{thm:HH}.
\item $G$ has subexponential growth and satisfies (i)--(iii) of Theorem~\ref{thm:HH-disp}.
This includes every $G$ with $V_+(r)\le\exp(Ar^b)$ for all $r\ge1$, for some $A<\infty$ and
$b\in(0,1)$, that satisfies \eqref{eq:HK} for some $c>0$ and $\gamma\in(1/(3-b),1]$. Here too the
hypothesis $\ps(G)<1$ is not needed: it follows from Theorem~\ref{thm:HH-disp}.
\item $G$ has subexponential growth, and a group $\Lambda$ and a coordinate $\pi$ as in
Theorem~\ref{thm:Z2} satisfy \eqref{eq:Sprime}. This includes $H\square\Z^2$ for every connected,
locally finite, quasi-transitive graph $H$ of subexponential growth, for which $\ps(G)<1$ holds
automatically.
\end{enumerate}
Consequently, critical site percolation on $G$ has no infinite cluster unless $G$ has intermediate
growth, satisfies (i)--(iii) of Theorem~\ref{thm:HH-disp} for no choice of the constants, and carries
no group action and coordinate that satisfy the hypotheses of Theorem~\ref{thm:Z2}, including
\eqref{eq:Sprime}.
\end{corollary}

The proof is given in Appendix~\ref{sec:cor-proof}; each item is a specialization of
Theorem~\ref{thm:main}, \ref{thm:HH}, \ref{thm:HH-disp} or~\ref{thm:Z2}, or of
Corollary~\ref{cor:VC} or~\ref{cor:product}, together with a growth estimate in (a). The hypothesis
$\ps(G)<1$ in (a), (b) and (e) is part of the conjecture. It holds whenever $G$ has superlinear volume growth, by a theorem
of Grimmett and Stacey together with~\cite{DGRSY20} (Corollary~\ref{cor:site-bond}), and
Corollary~\ref{cor:lattices} proves it directly for $\Z^d$-periodic graphs with $d\ge2$.

\begin{remark}[Orbit-dependent parameters]\label{rem:orbit-intro}
The proofs give more. Let $\Gamma\le\Aut(G)$ act with $k<\infty$ vertex orbits, and let the
probability that a vertex is open depend only on its $\Gamma$-orbit. Then the set of parameter vectors
in $(0,1)^k$ at which an infinite cluster exists is open in each case of Theorems~\ref{thm:main}
and~\ref{thm:HH}, except possibly when $G$ is nonamenable, $\Gamma$ is nonunimodular and $k\ge2$
(Theorem~\ref{thm:open} and Remark~\ref{rem:scope}). In that class Theorem~\ref{thm:main}(2) still
excludes percolation at the homogeneous vector $(\ps(G),\dots,\ps(G))$, but we do not claim
openness. This includes mixed site--bond percolation with
parameters depending on the orbits of vertices and edges (Corollary~\ref{cor:mixed}).
Section~\ref{sec:further} also proves that $\theta_x$ is continuous and a sharpness theorem for such
parameters, and records that $\ps(G)<1$ is equivalent to the corresponding bound for bond
percolation~\cite{GS98}.
\end{remark}

\subsection{Relation to earlier work}\label{sec:earlier}

\paragraph{Polynomial scales.} Case~(1) of Theorem~\ref{thm:main} is proved along the route of the
polynomial branch of~\cite{OAIQT}; we rewrite every step that changes for sites and cite the rest by
number. It extends the site results on $\Z^d$ of~\cite{OAIZ3,Site26}.

\paragraph{Exponential growth.} For bond percolation the exponential case is
Hutchcroft's theorem~\cite[Theorem~1.2]{Hut16}: the two-point function decays like
$\gr(G)^{-n}$ at criticality~\cite[Theorem~1.3]{Hut16}, which excludes a unique infinite cluster, and
infinitely many clusters are excluded by Burton--Keane~\cite{BK89} in the amenable case,
by~\cite{BLPS99a} in the nonamenable unimodular case, and by Tim\'ar~\cite{Tim06} in the
nonunimodular case. Tim\'ar's theorem is stated for transitive graphs, and Hutchcroft notes that
``his proof easily extends to the quasi-transitive case''~\cite[p.~946]{Hut16}. Tran and Nguyen
carried out the site version of this argument for vertex-transitive graphs with nonunimodular
automorphism group~\cite[Auxiliary Lemma~5.F]{TN26}, using Tim\'ar's
theorem~\cite[Corollary~5.7]{Tim06} and his remark that his proofs apply to site
percolation~\cite[Remark~5.11]{Tim06}. The nonamenable unimodular site case
is~\cite[Theorem~1.3]{BLPS99b}, \cite[Theorem~8.21]{LP16}. The amenable site case is written here
(Section~\ref{sec:exponential}); it needs the Burton--Keane argument for site percolation on
quasi-transitive amenable graphs, for which we give a complete proof (Proposition~\ref{prop:BK}).
For nonunimodular automorphism groups, transitive or not, Section~\ref{sec:nonunimod} gives a
complete proof of the site, quasi-transitive form of Tim\'ar's argument
(Theorem~\ref{thm:nonunimod}). It uses Hutchcroft's tilted mass-transport principle for
quasi-transitive groups~\cite[Proposition~2.2]{HutNU}, an exhaustion of the levels that does not
need the group to act transitively on them, and finite connected separating sets in place of
Tim\'ar's encounter points, which are single vertices and need not exist for site percolation.
Remark~\ref{rem:timar} lists the steps of~\cite{Tim06} that we were unable to verify as written and
in place of which the proof gives complete arguments.

\paragraph{The two-cluster bound.} Proposition~\ref{prop:two-cluster} below bounds the probability
that a closed vertex is adjacent to two distinct clusters of size at least $s$. For
vertex-transitive graphs it is the site two-ghost inequality of Tran and
Nguyen~\cite[Lemma~3.1]{TN26}; on $\Z^d$ it is the argument of Gandolfi, Grimmett and
Russo~\cite{GGR88} as written by Cerf~\cite[Section~3]{Cer15}; and the bond version on
quasi-transitive graphs of subexponential growth is~\cite[Proposition~3.1]{OAIQT}. We include the
quasi-transitive extension for completeness. Its proof follows the finite-volume averaging of~\cite[Proposition~3.1]{OAIQT}, which adapts
the boundary-discrepancy method of Aizenman, Kesten and Newman~\cite[Section~3]{AKN87} and
Hutchcroft's ghost field~\cite[Section~3]{Hut20}.

\paragraph{Intermediate growth.} Theorem~\ref{thm:HH} is the site version of the theorem of Hermon
and Hutchcroft~\cite[Theorems~1.2 and~4.1]{HH21} for bond percolation on unimodular quasi-transitive
graphs satisfying \eqref{eq:HK} with $\gamma\in(1/2,1]$. We are not aware of an earlier site statement.
Theorem~\ref{thm:HH-disp} is the site form of the extension that Hermon and Hutchcroft describe after
their main theorem: under a displacement bound $\Pp(d(X_0,X_n)\le Cn^\nu)\ge c$ with $1/2\le\nu\le1$,
their proof ``can easily be generalized'' to the condition $(1-\gamma)\nu<\gamma$, and they did not
include that proof~\cite[Remark~5.1]{HH21}. We write the site proof out. Its only new step is the
comparison between the two-point function and the walk at time $t$ with $C_dt^\nu\le k$
(Lemma~\ref{lem:kappa-disp}). Hermon and Hutchcroft also record that Tianyi Zheng suggested the
stronger theorem might apply to the first Grigorchuk group~\cite[Remark~5.1]{HH21}, and they note that
zero speed follows from the Varopoulos--Carne bound~\cite[Remark~5.3]{HH21}; Corollary~\ref{cor:VC}
uses that bound to choose $\nu=1/(2-b)$. Theorem~\ref{thm:Z2} reaches intermediate growth with no
return-probability hypothesis. For bond percolation its conclusion is contained in the theorem
of~\cite{OAIQT}, which covers every quasi-transitive graph with $\pb<1$; for site percolation we are
not aware of an earlier statement on a quasi-transitive graph of intermediate growth.

\paragraph{The pivotal second moment.} Appendix~\ref{app:pivotal} proves a site form of the
depth-first pivotal second-moment bound~\cite[Lemma~3.3]{OAIQT} and follows its proof. The new step is
a separate tilted martingale for each branch that the search opens at a pivotal site
(Lemma~\ref{lem:branches}). The avoidance correlation used there (Lemma~\ref{lem:site-avoidance}) is
the site form of~\cite[Lemma~3.2]{OAIQT}, whose proof by alternating cluster updates is the method of
van den Berg, H\"aggstr\"om and Kahn~\cite[Section~2.1]{vdBHK06}.

\paragraph{Unrefereed inputs.} The proof of Theorem~\ref{thm:main}(1) uses statements from two
unrefereed manuscripts produced by an AI system and released by OpenAI. From~\cite{OAIQT} we use
Lemma~2.1, Proposition~7.2 and Lemma~7.3, the construction of equivariant coordinates and the
group-theoretic part of the proof of Lemma~7.4, the proof of Proposition~8.1, Lemma~9.1 together with
the layout and scale estimates of Sections~9.1--9.2, and the conditional-law and contour arguments
in the proof of Proposition~9.3. From~\cite{OAIZ3} we use Proposition~2.1, a joint connection
inequality on finite hypergraphs. Theorem~\ref{thm:Z2} uses the same statements except Proposition~7.2,
Lemmas~7.3 and~7.4 and the construction of coordinates, which it does not need; the proof
of~\cite[Proposition~8.1]{OAIQT} enters only through Proposition~\ref{prop:moves}, in one of two
cases. Theorem~\ref{thm:main}(2), including Theorem~\ref{thm:nonunimod}, and
Theorems~\ref{thm:HH} and~\ref{thm:HH-disp} use only~\cite[Lemma~2.1]{OAIQT}, an elementary statement
about ball sizes. Appendix~\ref{app:pivotal} follows the proofs of~\cite[Lemmas~3.2 and~3.3]{OAIQT}
and uses no statement of~\cite{OAIQT}. We check the hypotheses at
each use but have not re-proved these statements. The author's earlier
paper~\cite{Pei26} adapts the $\Z^3$ argument of~\cite{OAIZ3} to long-range bond percolation.

\subsection{Ideas of the proof}\label{sec:ideas}

The polynomial and intermediate arguments rest on one site-specific estimate. For a vertex $z$ and
$s\ge1$, let
\[
H_s(z)=\bigl\{z\text{ is closed, and two distinct open clusters adjacent to }z\text{ each have at least
}s\text{ vertices}\bigr\}.
\]
In bond percolation the corresponding event concerns a closed edge whose endpoints lie in distinct
large clusters. For sites the pivotal object is a closed vertex, and opening it can join up to $D$
clusters, where $D$ is the maximum degree.

\begin{proposition}\label{prop:two-cluster}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph with $\log V_+(r)=o(r)$
and maximum degree $D$, and let $C_0$ be an integer such that every vertex orbit meets every ball of
radius $C_0$. For every $p_*\in(0,1)$ there is a constant $C_2=C_2(D,p_*)<\infty$, depending only on
$D$ and $p_*$, such that
\[
\Pp_p(H_s(z))\le 2C_2\,V_+(C_0)\,s^{-1/2}\qquad\text{for all }z\in V,\ s\ge1,\ p\in[p_*,1).
\]
\end{proposition}

The proof (Section~\ref{sec:two-cluster}) first proves the averaged bound
$\sum_z\Pp_p(H_s(z))\le C_2|V(F)|s^{-1/2}$ on every finite graph $F$ of maximum degree at most $D$
(Lemma~\ref{lem:finite-AKN}), by the AKN boundary-discrepancy identity with ghost marks. For sites a
closed vertex can be adjacent to more than two clusters and an open vertex carries its own ghost
mark, so the identity becomes an inequality with an error of order $h|V(F)|$ for ghost intensity
$h$, harmless at $h=1/s$; and the exploration of a site cluster also queries its outer boundary.
Subexponential growth then passes from the average to a single vertex. The bound gives uniqueness of
the infinite cluster (Lemma~\ref{lem:uniqueness}).

\paragraph{Polynomial scales (Section~\ref{sec:polynomial}).} Following~\cite{OAIQT},
Tessera--Tointon gives an action with a finitely generated nilpotent quotient; an induction on its
number of infinite cyclic factors excludes infinite open rays with bounded projection to $\Z^2$;
uniqueness and this exclusion give two approximate coordinate moves that persist at some $p'<p_c$;
and a fresh-collar transfer through an oriented lattice of corridors, with an adaptive exploration
and a planar contour count, produces an infinite cluster at $p'$. The site changes are local. Multiple
edges are removed by simplification, not subdivision, which would add random sites. In the rank-one
case, closed bands of vertices replace closed edge cuts. The gluing inequality is the hypergraph
inequality of~\cite[Proposition~2.1]{OAIZ3} on the incidence hypergraph, extended to countable graphs
(Lemma~\ref{lem:failure}), with a separate argument when the source lies in the relay set, because a
site is connected to itself only when it is open. In the fresh-collar transfer the exterior contact
$v$ is a bit already used by the exterior exploration, so the seed trial starts one step inside, at
the inner end $y_v$ of a short geodesic (Proposition~\ref{prop:transfer}). Finally, the root of the
exploration may be closed, which the argument never uses.

\paragraph{Exponential and intermediate growth.} Hutchcroft's argument
(Section~\ref{sec:exponential}) uses only Harris's inequality, site sharpness~\cite{AV08} and left
continuity of the two-point function, and transfers directly; for the amenable case we prove the
site Burton--Keane theorem on quasi-transitive graphs, building site-furcations as
in~\cite[Theorem~7.6]{LP16} with two adjustments (Remark~\ref{rem:LP}). For
Theorem~\ref{thm:HH} (Section~\ref{sec:intermediate}), the site surgery opens the interior vertices of
a geodesic between two large distinct clusters one at a time; the first vertex whose opening merges
them is closed and adjacent to both, so it witnesses $H_n$ at a cost $p^{-i}$ for the $i$ vertices
opened before it (Lemma~\ref{lem:surgery}).

\paragraph{Beyond heat-kernel bounds (Sections~\ref{sec:beyond-HK} and~\ref{sec:Z2}).} In the proof of
Theorem~\ref{thm:HH}, the two-point function at distance $k$ is compared with the walk at time $k$.
Under a displacement bound the walk at time $t$ stays within distance $C_dt^\nu$ with probability at
least $c_d$, so the comparison can be made at the later time $t\approx(k/C_d)^{1/\nu}$, where the
escape estimate is stronger; the rest of the bootstrap is unchanged (Theorem~\ref{thm:HH-disp}).
Theorem~\ref{thm:Z2} returns to the polynomial branch instead. After the coordinates are built, that
branch needs uniqueness of the infinite cluster and the absence at $p_c$ of infinite open paths with
bounded $\pi$-projection, and only the second needs the nilpotent structure. Under \eqref{eq:Sprime}
such a path is not an obstacle. It makes a slab $\pi^{-1}(\cQ(0,N))$ percolate at $p_c$; the slab
component given by \eqref{eq:Sprime} is a quasi-transitive graph of subexponential growth, so it has a
unique infinite cluster, and nested slab components then have nested infinite clusters. Uniqueness in a large slab
joins a seed near the origin to any target slab with probability bounded below uniformly in the scale.
This gives the two coordinate moves of Proposition~\ref{prop:moves} directly, and the corridor
construction of the polynomial case produces an infinite cluster below $p_c$.

\paragraph{Nonunimodular automorphism groups (Section~\ref{sec:nonunimod}).} Steps 1--4 of
Hutchcroft's argument leave infinitely many infinite clusters at $p_c$ to be excluded, and we follow
Tim\'ar~\cite{Tim06}. Hutchcroft's modular function~\cite{HutNU} gives the vertices a height, and his
tilted mass-transport principle, which replaces the unimodular one, is effective for transports that
change the height by less than one. An infinite cluster is light if the sum over it of $e^{t_0h}$,
with $h$ the height and $t_0>0$ a constant of the graph, is finite, and heavy otherwise. Infinite light clusters at $p_c$ are excluded by
growing, at a slightly smaller parameter, a branching structure whose generations sit between
successive lines of height; the input is a bound on the number of exits of a light cluster through a
line, uniform in the position of the line (Lemma~\ref{lem:L2}). For heavy clusters, Tim\'ar's cut
vertices are replaced by finite connected sets whose removal leaves three heavy pieces of a cluster
that meets every finite union of levels only in finite pieces, a bad cluster; with these, his forest
construction runs for sites and shows that at most two heavy clusters are bad
(Theorem~\ref{thm:55s}). Infinitely many heavy clusters would then include two good ones, which meet
one component of a finite union of levels. The group acts on that component quasi-transitively and
unimodularly, and the theorem of Benjamini, Lyons, Peres and Schramm there gives a contradiction at
$p_c$ (Lemma~\ref{lem:level-components}).

\paragraph{What remains open (Section~\ref{sec:discussion}).} For intermediate growth outside
Theorems~\ref{thm:HH-disp} and~\ref{thm:Z2}, the bond proof of~\cite{OAIQT} rests on a finite
interpolation that moves two large distinct clusters along a path until they are adjacent. Every step
of that branch transfers to sites except one: opening a contact vertex can join clusters from both
sides of the interpolation. We isolate the missing finite statement as Conjecture~\ref{conj:interp}
and reduce it to locating the first merging contact. One input that the site interpolation would need,
the pivotal second-moment bound, is proved in Appendix~\ref{app:pivotal}; another is still open. The
graphs of intermediate growth that satisfy the hypotheses of neither Theorem~\ref{thm:HH-disp} nor
Theorem~\ref{thm:Z2} are the only quasi-transitive graphs with $\ps<1$ that our results leave open.

\paragraph{Organization.} Section~\ref{sec:prelim} collects conventions and standard inputs.
Section~\ref{sec:two-cluster} proves Proposition~\ref{prop:two-cluster}, Sections~\ref{sec:polynomial}
and~\ref{sec:exponential} prove the two cases of Theorem~\ref{thm:main}, Section~\ref{sec:intermediate}
proves Theorem~\ref{thm:HH}, Section~\ref{sec:beyond-HK} proves Theorem~\ref{thm:HH-disp} and
Corollary~\ref{cor:VC}, Section~\ref{sec:Z2} proves Theorem~\ref{thm:Z2} and
Corollary~\ref{cor:product}, Section~\ref{sec:nonunimod} proves Theorem~\ref{thm:nonunimod}, which
Section~\ref{sec:exponential} uses for nonunimodular automorphism groups, Section~\ref{sec:further}
states the consequences described in Remark~\ref{rem:orbit-intro}, and Section~\ref{sec:discussion}
discusses the open cases. Routine and long proofs are deferred to the appendices, ordered by the
sections they serve: the multigraph reduction and the proof of Corollary~\ref{cor:classes}
(Appendix~\ref{app:prelim}), the finite-volume two-cluster bound (Appendix~\ref{app:two-cluster}), the
proof of Lemma~\ref{lem:failure} and the corridor construction (Appendix~\ref{app:polynomial}), the
site Burton--Keane theorem (Appendix~\ref{app:BK}), the bootstrap for Theorem~\ref{thm:HH}
(Appendix~\ref{app:intermediate}), the main steps of Section~\ref{sec:nonunimod} (Appendix~\ref{app:nonunimod}) and our remarks
on~\cite{Tim06} (Appendix~\ref{app:timar}), the proofs for Section~\ref{sec:further}
(Appendix~\ref{app:further}), and the site pivotal second moment discussed in
Section~\ref{sec:discussion} (Appendix~\ref{app:pivotal}).

\paragraph{Changes in version 2.} Version~1 (6 November 2026) contained Theorems~\ref{thm:main},
\ref{thm:nonunimod} and~\ref{thm:HH} and everything that depends on them, unchanged here. Version~2
adds Theorem~\ref{thm:HH-disp}, Corollary~\ref{cor:VC} and Lemma~\ref{lem:HK-growth}
(Section~\ref{sec:beyond-HK}); Theorem~\ref{thm:Z2} and Corollary~\ref{cor:product}
(Section~\ref{sec:Z2}); and the site pivotal second moment, Theorem~\ref{thm:pivotal}
(Appendix~\ref{app:pivotal}). It extends Corollary~\ref{cor:classes} by items (d) and (e), revises
Remark~\ref{rem:scope} and Section~\ref{sec:discussion} accordingly, and replaces the statements of
version~1 that the conjecture remained open for every graph of intermediate growth without
\eqref{eq:HK} for some $\gamma\in(1/2,1]$. The corridor construction of Appendix~\ref{app:corridors}
is unchanged; Remark~\ref{rem:interface} records which of its inputs Theorem~\ref{thm:Z2} uses.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}

Graph distance $d$ counts edges. For a vertex $x$, $N(x)$ is the set of its neighbours and
$N[x]=N(x)\cup\{x\}$. For $K\subseteq V$, the \emph{outer vertex boundary} is
$\partial K=\{y\in V\setminus K:y\sim x\text{ for some }x\in K\}$, and $G[K]$ is the induced
subgraph. The maximum degree is $D$, finite for quasi-transitive graphs. We write $x\lr y$ when
$y\in C_x$, which requires both $x$ and $y$ to be open; $x\lr A$ when $C_x\cap A\ne\varnothing$;
$A\lr T$ when $a\lr T$ for some $a\in A$; and we add ``in $W$'' when only vertices of $W$ may be
used. Every vertex of $\partial C_x$ is closed. Put $\tau_p(x,y)=\Pp_p(x\lr y)$. A configuration is
an element $\omega\in\{0,1\}^V$, with $1$ meaning open; events and functions are increasing if they
are increasing in $\omega$. Remark~\ref{rem:multigraph} in Appendix~\ref{app:prelim} reduces graphs
with loops
and multiple edges to simple graphs.

\begin{lemma}[Basic facts]\label{lem:basic}
Let $G$ be infinite, connected, locally finite and quasi-transitive, with maximum degree $D$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $\ps(G)\ge1/D$, since an open self-avoiding path of $n+1$ sites from $x$ has probability at most
$D^np^{n+1}$.
\item For every $p$, the existence of an infinite cluster has probability $0$ or $1$: opening a site
joins at most $D$ clusters to it and closing one splits the rest of its cluster into at most $D$
pieces, so the event is a tail event.
\item \textup{(Harris)} Bounded increasing functions of the configuration are positively
correlated~\cite{Har60}; for countably many bits see~\cite[Section~2.1]{OAIQT}.
\item If $\Pp_{p_c}(\text{there is an infinite cluster})>0$, then
$\theta:=\min_x\theta_x(p_c)>0$: some $\theta_x(p_c)$ is positive, Harris's inequality along a path
$y=y_0,\dots,y_\ell=x$ gives $\theta_y(p_c)\ge p_c^{\ell}\theta_x(p_c)$, and there are finitely many
orbits.
\item If $K\ni x$ is finite and connected, then $\{C_x=K\}=\{K\text{ open},\ \partial K\text{
closed}\}$, so conditionally on it the sites outside $K\cup\partial K$ keep their product law.
\item The event $\{|C_x|\ge s\}$ depends only on the sites of $B(x,s-1)$.
\end{enumerate}
\end{lemma}

\subsection{Growth, amenability and unimodularity}\label{sec:growth}

\begin{lemma}[{\cite[Lemma~2.1 and its proof]{OAIQT}}]\label{lem:orbit-growth}
Let $G$ be infinite, connected, locally finite and quasi-transitive. There is an integer $C_0$ such
that every vertex orbit meets every ball of radius $C_0$. For integers $r,s\ge0$,
$V_+(r)\le V_-(r+C_0)$ and $V_+(r+s)\le V_+(r)V_+(s)$. The limit $\gr(G)=\lim_rV_+(r)^{1/r}$ exists,
and $V_+(r-C_0)\le|B(x,r)|\le V_+(r)$ for $r\ge C_0$ and every $x$; so
$\lim_r|B(x,r)|^{1/r}=\gr(G)$ for every vertex $x$. If $\gr(G)=1$, then $\log V_+(r)=o(r)$.
\end{lemma}

If $\gr(G)=1$, then either $\log V_-(r)/\log r\to\infty$, or this quotient is bounded along an
unbounded sequence of radii, which is case (1) of Theorem~\ref{thm:main}~\cite[Section~2.2]{OAIQT}.
We use three standard facts about amenability and unimodularity.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Nonamenable graphs have exponential growth.} If $|\partial_EK|\ge\eps|K|$ for every
finite $K$, then $|\partial B(x,r)|\ge|\partial_E B(x,r)|/D\ge(\eps/D)|B(x,r)|$, and
$B(x,r+1)=B(x,r)\cup\partial B(x,r)$ gives $|B(x,r)|\ge(1+\eps/D)^r$. In particular, graphs of
subexponential growth are amenable.
\item \emph{Amenable quasi-transitive graphs are unimodular.} More precisely, every
quasi-transitive group of automorphisms of an amenable graph is unimodular. For transitive groups
this is due to Soardi and Woess~\cite{SW90}, and for quasi-transitive groups to
Salvatori~\cite{Sal92}; see~\cite[Proposition~8.14 and Exercise~8.30]{LP16}.
\item \emph{Mass transport.} If $G$ is quasi-transitive and $\Aut(G)$ is unimodular, and $\cO$ is a
set of orbit representatives, there is a probability measure $\mu$ on $\cO$ such that
\begin{equation}\label{eq:MTP}
\sum_{o\in\cO}\mu(o)\sum_{v\in V}F(o,v)=\sum_{o\in\cO}\mu(o)\sum_{v\in V}F(v,o)
\end{equation}
for every $F:V\times V\to[0,\infty]$ with $F(\gamma u,\gamma v)=F(u,v)$ for all
$\gamma\in\Aut(G)$~\cite[Corollary~8.11]{LP16}, \cite[Section~2]{HH21}. A random vertex $\rho$ with
law $\mu$ is called a random root.
\end{enumerate}

\subsection{Two classical inputs}

\emph{Newman--Schulman.} If every vertex of a connected graph has an infinite $\Aut(G)$-orbit, then
the number $N_\infty$ of infinite clusters is $\Pp_p$-almost surely a constant in
$\{0,1,\infty\}$~\cite{NS81}, \cite[Theorem~7.5]{LP16}; Lyons and Peres state the bond case and
note that ``the proof for site percolation is parallel''. In an infinite, connected,
quasi-transitive graph every orbit meets every ball of radius $C_0$, so it is infinite.

\emph{Sharpness.} For every quasi-transitive graph and for both site and bond percolation, the
critical point for infinite expected cluster size equals the critical point for an infinite
cluster~\cite[Theorem~2]{AV08}. In particular $\E_p|C_x|<\infty$ for every $x$ and every
$p<\ps(G)$.

\section{The two-cluster bound}\label{sec:two-cluster}

We prove Proposition~\ref{prop:two-cluster} and deduce uniqueness of the infinite cluster on
quasi-transitive graphs of subexponential growth. The heart of the argument is a bound averaged
over the vertices of a finite graph. For a finite graph $F$, write $\Pp^F_p$ for site percolation on
$F$ and $H^F_s(z)$ for the event $H_s(z)$ in $F$.

Lemma~\ref{lem:finite-AKN}, proved in Appendix~\ref{app:two-cluster}, gives this bound: for every
finite graph $F$ of maximum degree at most $D$, all $s\ge1$ and all $p\in[p_*,1)$,
$\sum_{z\in V(F)}\Pp^F_p(H^F_s(z))\le C_2|V(F)|s^{-1/2}$, with $C_2=C_2(D,p_*)$. Its proof follows the
finite-volume averaging of~\cite[Proposition~3.1]{OAIQT}, with the boundary-discrepancy method
of~\cite{AKN87} and ghost marks~\cite{Hut20}. The new point for sites is the flip step: opening a
closed vertex can join up to $D$ clusters, and an open vertex carries its own ghost mark, so the
flip identity of the bond proof becomes an inequality, with an error of order $h|V(F)|$ for ghost
intensity $h$, which is harmless at $h=1/s$. The exploration of a site cluster also queries its outer
boundary.

\begin{proof}[Proof of Proposition~\ref{prop:two-cluster}]
Fix $z$, $s$ and a vertex $o$, and let $C_2$ be as in Lemma~\ref{lem:finite-AKN}. For each vertex
of $B(o,n)$ choose a point of the orbit $\Aut(G)z$ within distance $C_0$; each orbit point is chosen
at most $V_+(C_0)$ times, so this gives at least $|B(o,n)|/V_+(C_0)$ distinct points of $\Aut(G)z$
in $B(o,n+C_0)$. Since $\log V_+(r)=o(r)$, there are arbitrarily large $n$ with
$|B(o,n+C_0+s+1)|\le2|B(o,n)|$; otherwise $|B(o,n)|$ would grow exponentially along an arithmetic
progression. For such $n$ put $F=G[B(o,n+C_0+s+1)]$, with the restricted configuration. For each
chosen point $z'$, the event $H_s(z')$ in $G$ implies $H^F_s(z')$. Indeed, $z'$ is closed, and each
of the two clusters has a neighbour $a$ of $z'$ and a connected open set of $s$ vertices containing
$a$ inside $B(a,s-1)\subseteq V(F)$; restriction to $F$ cannot join distinct clusters. All chosen
points have probability $\Pp_p(H_s(z))$ by invariance, so Lemma~\ref{lem:finite-AKN} gives
\[
\frac{|B(o,n)|}{V_+(C_0)}\Pp_p(H_s(z))\le C_2|V(F)|s^{-1/2}\le2C_2|B(o,n)|s^{-1/2}.\qedhere
\]
\end{proof}

\begin{lemma}[Uniqueness]\label{lem:uniqueness}
Under the hypotheses of Proposition~\ref{prop:two-cluster}, let $p\in(0,1)$, and suppose that an
infinite cluster exists with positive $\Pp_p$-probability. Then $\Pp_p$-almost surely there is
exactly one infinite cluster.
\end{lemma}

\begin{proof}
For every $z$, the event that $z$ is closed and adjacent to two distinct infinite clusters is
contained in $H_s(z)$ for every $s$, so it has probability zero by
Proposition~\ref{prop:two-cluster} with $p_*=p$.

Suppose two infinite clusters coexist with positive probability. By countability there are fixed
$x,y$ such that $E=\{C_x,C_y\text{ are distinct and infinite}\}$ has $\Pp_p(E)>0$. Fix a simple path
$x=x_0,\dots,x_d=y$. On $E$ let $k=\min\{i:x_i\in C_y\cup\partial C_y\}$. Then $k\ge1$: $x_0$ is
open and not in $C_y$, so if it were adjacent to $C_y$ it would lie in $C_y$. Fix $k$ with
$\Pp_p(E\cap\{k\})>0$, and let $\omega'$ be obtained from $\omega\in E\cap\{k\}$ by opening
$x_1,\dots,x_{k-1}$. None of these sites lies in $C_y\cup\partial C_y$, so in $\omega'$ the set $C_y$
is still open with closed outer boundary, that is, still a cluster. The open consecutive sites
$x_0,\dots,x_{k-1}$ lie in one $\omega'$-cluster, which contains $C_x(\omega)$ and is therefore
infinite, and which differs from $C_y$. Since $x_{k-1}\notin C_y\cup\partial C_y$, the vertex
$x_{k-1}$ is not adjacent to $C_y$, so $x_k\notin C_y$; hence $x_k\in\partial C_y$, which is closed.
Thus in $\omega'$ the vertex $x_k$ is closed and adjacent to two distinct infinite clusters. The map
$\omega\mapsto\omega'$ sends the law $\Pp_p$ to $\Pp_p(\,\cdot\mid x_1,\dots,x_{k-1}\text{ open})$,
so the set of such $\omega'$ has probability at least $p^{k-1}\Pp_p(E\cap\{k\})>0$, a contradiction.
So there is at most one infinite cluster, and since existence is a tail event
(Lemma~\ref{lem:basic}(b)) of positive probability, there is exactly one.
\end{proof}

\section{Polynomial scales}\label{sec:polynomial}

This section proves case (1) of Theorem~\ref{thm:main}. We follow the polynomial branch
of~\cite[Sections~6--9]{OAIQT}. Section~\ref{sec:failure} states the gluing input for site
percolation, which replaces~\cite[Theorem~6.1 and Corollary~6.4]{OAIQT}. Section~\ref{sec:action}
reduces the theorem to an action with a nilpotent quotient and runs the induction, whose last step,
the construction of an infinite cluster below $p_c$ through corridors, is outlined in
Section~\ref{sec:corridors} and carried out in Appendix~\ref{app:corridors}. Each step that changes
for sites is written in full; the others are cited by number.

\subsection{A failure bound for site percolation}\label{sec:failure}

\begin{lemma}\label{lem:failure}
Let $\Gamma$ be a countable simple graph whose vertices are independently open with probabilities
$p_x\in[0,1]$. Let $o$ be a vertex, $A$ and $T$ vertex sets and $b\in[0,1]$, and suppose that
$\Pp(a\lr T)\ge1-b$ for every $a\in A$. Then
\[
\Pp(o\lr A,\ o\nlr T)\le b\,\Pp(o\lr A)\le b.
\]
\end{lemma}

For finite graphs the bound $\le b$ is~\cite[Corollary~2.3]{OAIZ3}; the bond version on countable
graphs is~\cite[Corollary~6.4]{OAIQT}. We need the countable site version, and we treat separately
the case $o\in A$, where the hypergraph comparison does not apply because a site is connected to
itself only when it is open. The proof, in Appendix~\ref{app:failure}, compares site connections
with connections in the incidence hypergraph, to which~\cite[Proposition~2.1]{OAIZ3} applies.

\subsection{The nilpotent action and the induction}\label{sec:action}

\begin{proposition}[{\cite[Proposition~7.2]{OAIQT}}]\label{prop:nilpotent}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph, and suppose that there
are $d<\infty$ and radii $R_j\to\infty$ with $V_-(R_j)\le R_j^d$. Then there are a finite-index
subgroup $\Lambda\le\Aut(G)$, a finitely generated nilpotent group $N$, and an epimorphism
$\varrho:\Lambda\to N$ such that $\Lambda$ has finitely many vertex orbits, $\ker\varrho$ has finite
vertex orbits, and $\varrho(\Lambda_v)$ is finite for every vertex $v$, where $\Lambda_v$ is the
stabilizer of $v$ in $\Lambda$.
\end{proposition}

This is a statement about $G$ and $\Aut(G)$ only; in~\cite{OAIQT} it is deduced from the structure
theorem of Tessera and Tointon~\cite[Corollary~2.4]{TT21}.

\begin{theorem}[Site version of {\cite[Theorem~7.1]{OAIQT}}]\label{thm:structured}
Let $G$ be an infinite, connected, locally finite graph. Suppose that a group $\Lambda$ acts on $G$
by automorphisms, not necessarily faithfully, with finitely many vertex orbits, that
$\log V_+(r)=o(r)$, and that there is an epimorphism $\varrho:\Lambda\to N$ onto a finitely generated
nilpotent group such that $\ker\varrho$ has finite vertex orbits and $\varrho(\Lambda_v)$ is finite
for every vertex $v$. If $\ps(G)<1$, then $\theta_v(\ps(G))=0$ for every vertex $v$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}, case \textup{(1)}]
Lemma~\ref{lem:orbit-growth} gives $V_+(R_j-C_0)\le V_-(R_j)\le R_j^d$, so $\gr(G)=1$ and
$\log V_+(r)=o(r)$. Proposition~\ref{prop:nilpotent} supplies the data of
Theorem~\ref{thm:structured}, which gives $\theta_v(p_c)=0$ for every $v$. By countability there is
almost surely no infinite cluster.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structured}]
A cyclic series of $N$ exists by~\cite[Lemma~7.3]{OAIQT}. We use induction on the number $h$ of
infinite factors of a chosen cyclic series, proving the theorem simultaneously for all data
admitting a series with at most $h$ infinite factors, as in~\cite[Section~7.3]{OAIQT}. If $h=0$,
then $N$ is finite, each $\Lambda$-orbit is a finite union of finite $\ker\varrho$-orbits, and $G$
is finite, which is excluded. Assume the theorem for fewer than $h\ge1$ infinite factors, and
suppose, for a contradiction, that $\ps(G)<1$ and that critical site percolation has an infinite
cluster with positive probability. Since $G$ is quasi-transitive, Lemma~\ref{lem:basic} gives
$0<p_c<1$ and $\theta=\min_x\theta_x(p_c)>0$.

\emph{Step 1: coordinates.} For an epimorphism $\phi:N\to\Z^j$, $j\in\{1,2\}$, and representatives
$v_1,\dots,v_k$ of the $\Lambda$-orbits, the map $\pi(gv_i)=\phi\varrho(g)$ is well defined, satisfies
$\pi(gx)=\phi\varrho(g)+\pi(x)$, is onto, and has bounded increments
$D_\pi=\sup_{x\sim y}|\pi(x)-\pi(y)|<\infty$~\cite[Section~7.3]{OAIQT}; these are statements about $G$
and the action only.

\emph{Step 2: the rank-one case.} We show that if $\phi:N\to\Z$ has finite kernel, then $\ps(G)=1$;
closed bands of vertices replace the closed edge cuts of~\cite[Section~7.3]{OAIQT}. The levels
$\pi^{-1}(t)$ are finite and all have the same size $\ell$~\cite[Section~7.3]{OAIQT}. Let
$J\ge\max(1,D_\pi)$ be an integer and $S_t=\pi^{-1}([t,t+J))$. A path from $\{\pi<t\}$ to
$\{\pi\ge t+J\}$ visits $S_t$, since its first vertex with $\pi\ge t$ has $\pi<t+D_\pi$. The bands
$S_t$, $t\in2J\Z$, are disjoint with $J\ell$ vertices each, so for $p<1$ almost surely infinitely many
of them are entirely closed in each direction, and every cluster is confined to finitely many finite
levels. Thus $\ps(G)=1$. By~\cite[Lemma~7.3]{OAIQT}, if the abelianization of $N$ has rank at most
one, then $N$ is finite or admits an epimorphism onto $\Z$ with finite kernel. Since $N$ is infinite
($h\ge1$) and $\ps(G)<1$, we may fix an epimorphism $\phi:N\to\Z^2$ and the corresponding $\pi$.

\emph{Step 3: no rays with bounded projection.} We show, as in~\cite[Lemma~7.4]{OAIQT}, that at
$p_c$ there is almost surely no infinite open self-avoiding path with bounded $\pi$-projection.
Otherwise some fixed finite box $Q\subset\Z^2$ and some infinite component $G'$ of $G[\pi^{-1}(Q)]$
contain an infinite open cluster at $p_c(G)$ with positive probability. Site percolation on $G'$ is
the restriction of that on $G$, so $\ps(G')\ge\ps(G)$, and the positive probability gives
$\ps(G')=\ps(G)<1$: $G'$ percolates at its own critical point. The proof of~\cite[Lemma~7.4]{OAIQT}
shows, using only the group and the graph, that $G'$ satisfies the hypotheses of the theorem for the
action of $\Lambda'=\{g\in\ker(\phi\varrho):gG'=G'\}$ and the restricted epimorphism onto
$\varrho(\Lambda')$, which has a cyclic series with fewer than $h$ infinite factors. The induction
hypothesis contradicts the critical infinite cluster of $G'$.

\emph{Step 4: uniqueness and moves.} Since $G$ is quasi-transitive with subexponential growth,
Lemma~\ref{lem:uniqueness} gives almost surely a unique infinite cluster at $p_c$; with Step 3, the
hypotheses of Proposition~\ref{prop:moves} below hold.

\emph{Step 5: an infinite cluster below $p_c$.} With the coordinates of
Proposition~\ref{prop:moves}, Proposition~\ref{prop:exploration} below produces an infinite cluster
with positive probability at some $p'<p_c$, contradicting the definition of $p_c$.
\end{proof}

\begin{proposition}[Site version of {\cite[Proposition~8.1]{OAIQT}}]\label{prop:moves}
Let a group $\Lambda$ act by automorphisms with finitely many vertex orbits on an infinite,
connected, locally finite graph $G$. Let $\pi:V\to\Z^2$ be onto, with edge increments at most $D_\pi$
in Euclidean norm and $\pi(gx)=\pi(x)+a_g$ for an epimorphism $g\mapsto a_g$ from $\Lambda$ to
$\Z^2$. Suppose that $0<\ps(G)<1$ and that at $p_c=\ps(G)$ there is almost surely a unique infinite
cluster and no infinite open self-avoiding path with bounded $\pi$-projection. Then for every
$0<e,\eta<1/10$ there is an integer $m$ such that for every $\rho_0>0$ there are an invertible linear
map $\Phi$ of $\R^2$ and $p'\in[p_c/2,p_c)$ with the following properties: the coordinates
$(t,z)=\Phi\pi$ have edge increments at most $\rho_0$ in the supremum norm, and for every $y\in V$ and
$\sigma\in\{-1,1\}$ the event $E_\sigma(y)$ that a site-open path starts in $B(y,m)$, stays within
supremum coordinate distance $100$ of $(t(y),z(y))$, and ends within supremum distance $e/4$ of
$(t(y)+1,z(y)+\sigma)$ satisfies $\Pp_{p'}(E_\sigma(y))\ge1-\eta$.
\end{proposition}

\begin{proof}
The proof of~\cite[Proposition~8.1]{OAIQT} applies with site-open paths in place of open paths
(loop erasure and K\"onig's lemma apply to them as well) and with Harris's inequality and the bound
$\theta>0$ for site events (Lemma~\ref{lem:basic}(c),(d)). Its two tail statements, that the union of
the infinite clusters is unbounded above in $\ell\circ\pi$ for every nonzero linear functional
$\ell$, and that a ray in a fixed strip exists, use finite site modifications: if $\omega'$ differs
from $\omega$ on a finite set $W$, a ray of $\omega'$ has a suffix avoiding $W$, which is a ray of
$\omega$, and the union of the infinite clusters changes by finitely many sites, as in
Lemma~\ref{lem:basic}(b). The final passage to $p'<p_c$ approximates each event by finite unions of
path witnesses, whose probabilities are polynomials in $p$. Everything else is deterministic geometry
of $\pi$ and $\Phi$.
\end{proof}

\subsection{Corridors for sites}\label{sec:corridors}

Step~5 of the proof of Theorem~\ref{thm:structured} follows~\cite[Section~9]{OAIQT} and is carried
out in Appendix~\ref{app:corridors}. Corridors indexed by the oriented lattice $\N_0^2$ carry the
moves of Proposition~\ref{prop:moves} from each relay region of a corridor to the next. A fresh-collar
transfer (Proposition~\ref{prop:transfer}) bounds the probability that the cluster of a source reaches
one relay region but not the next, and an adaptive exploration with a contour count
(Proposition~\ref{prop:exploration}) then produces an infinite cluster at the parameter $p'<p_c$ of
Proposition~\ref{prop:moves}. The changes for sites are local. Corridors and the domains of the
prospective graphs are vertex sets, each contributing its induced edges. In the fresh-collar transfer
the exterior contact $v$ is a bit already used by the exterior exploration, so the seed trial starts
one step inside, at the inner end $y_v$ of a short geodesic, and the gluing step uses
Lemma~\ref{lem:failure}. The root of the exploration may be closed, which the argument never uses. The
other steps, including the conditional-kernel argument for countable reveal domains and the contour
count, apply verbatim.

\section{Exponential growth}\label{sec:exponential}

This section proves case (2) of Theorem~\ref{thm:main}, using Theorem~\ref{thm:nonunimod}, proved
in Section~\ref{sec:nonunimod}, for nonunimodular automorphism groups. Steps 1--4 are Hutchcroft's
argument~\cite{Hut16} for site percolation, as carried out for transitive graphs
in~\cite[Auxiliary Lemma~5.F]{TN26}; they exclude a unique infinite cluster at $p_c$. Step~5 excludes
infinitely many. Let $\gr=\gr(G)>1$ and
\[
\kappa_p(n)=\inf\{\tau_p(x,y):d(x,y)\le n\}.
\]

\emph{Step 1: supermultiplicativity.} If $d(u,v)\le m+n$, choose $w$ with $d(u,w)\le m$ and
$d(w,v)\le n$. Then $\{u\lr w\}\cap\{w\lr v\}\subseteq\{u\lr v\}$, since $w$ is open on both events
and the paths concatenate. Harris's inequality gives $\kappa_p(m+n)\ge\kappa_p(m)\kappa_p(n)$. Also
$\kappa_p(n)\ge p^{n+1}>0$ for $p>0$. By Fekete's lemma,
$\lim_n\kappa_p(n)^{1/n}=\sup_n\kappa_p(n)^{1/n}$.

\emph{Step 2: the subcritical bound.} For $p<p_c$ and a vertex $\rho$, sharpness
(Section~\ref{sec:prelim}) gives $\sum_x\tau_p(\rho,x)=\E_p|C_\rho|<\infty$. Hence
$\kappa_p(n)|B(\rho,n)|\le\E_p|C_\rho|$, and by Lemma~\ref{lem:orbit-growth},
$\sup_n\kappa_p(n)^{1/n}\le\lim_n|B(\rho,n)|^{-1/n}=\gr^{-1}$. So $\kappa_p(n)\le\gr^{-n}$ for every $n$
and every $p<p_c$.

\emph{Step 3: left continuity.} The function $p\mapsto\tau_p(x,y)$ is the supremum over $r$ of the
probabilities of an open path from $x$ to $y$ with at most $r$ sites, each a polynomial in $p$; so
it is lower semicontinuous and nondecreasing, hence left continuous. Up to automorphisms there are
finitely many pairs with $d(x,y)\le n$, so $\kappa_p(n)$ is a minimum of finitely many such
functions and is left continuous as well. Since $p_c>0$, Step 2 gives $\kappa_{p_c}(n)\le\gr^{-n}$
for every $n$.

\emph{Step 4: no unique infinite cluster.} Suppose, for a contradiction, that critical site
percolation has an infinite cluster with positive probability, so that
$\theta=\min_x\theta_x(p_c)>0$ by Lemma~\ref{lem:basic}(d). If there were almost surely a unique
infinite cluster, Harris's inequality would give $\tau_{p_c}(x,y)\ge\theta_x(p_c)\theta_y(p_c)\ge\theta^2$
for all $x,y$, contradicting Step 3 as $n\to\infty$. By Newman--Schulman (Section~\ref{sec:prelim}),
the number of infinite clusters at $p_c$ is therefore almost surely infinite.

\emph{Step 5: no infinitely many infinite clusters.} By fact (ii) of Section~\ref{sec:prelim},
amenable quasi-transitive graphs are unimodular, so $G$ falls into one of the following three
subcases.
\begin{itemize}
\item $G$ is amenable. Then Proposition~\ref{prop:BK} below gives at most one infinite cluster, a
contradiction.
\item $G$ is nonamenable and $\Aut(G)$ is unimodular. Then $\theta_x(p_c)=0$ directly
by~\cite[Theorem~8.21]{LP16}, whose proof is written for bond percolation with the remark that
``the proof for site percolation is similar''; for Cayley graphs this
is~\cite[Theorem~1.3]{BLPS99b} and~\cite[Theorem~1.1]{BLPS99a}, both stated for site and bond percolation, and the
proof of the latter is said to apply with minor modifications to unimodular quasi-transitive
graphs~\cite[p.~1349]{BLPS99a}.
\item $\Aut(G)$ is nonunimodular. Then $\theta_x(p_c)=0$ by Theorem~\ref{thm:nonunimod}, whose
proof in Section~\ref{sec:nonunimod} uses Steps 1--4 above and excludes infinitely many infinite
clusters at $p_c$ by a site, quasi-transitive form of Tim\'ar's argument
(Corollary~\ref{cor:57s}). For vertex-transitive $G$, Tim\'ar's theorem excludes infinitely many
infinite clusters at $p_c$~\cite[Corollary~5.7]{Tim06}, his proofs ``can be repeated for site
percolation instead of bond percolation''~\cite[Remark~5.11]{Tim06}, and this subcase
is~\cite[Auxiliary Lemma~5.F]{TN26}.
\end{itemize}
This proves case (2) of Theorem~\ref{thm:main}, given Theorem~\ref{thm:nonunimod} and the following
proposition.

\begin{proposition}\label{prop:BK}
Let $G$ be an infinite, connected, locally finite, quasi-transitive, amenable graph, and let
$p\in(0,1)$. Then $\Pp_p$-almost surely there is at most one infinite cluster.
\end{proposition}

This is the site case of the quasi-transitive extension of the Burton--Keane theorem~\cite{BK89},
\cite[Theorems~7.6 and~7.9 and Exercise~7.27]{LP16}. The proof, in Appendix~\ref{app:BK},
constructs site-furcations as in~\cite[Theorem~7.6]{LP16}, with the two adjustments of
Remark~\ref{rem:LP}, and shows that a positive density of them forces
$G$ to be nonamenable.

\section{Intermediate growth: proof of Theorem~\ref{thm:HH}}\label{sec:intermediate}

We follow Hermon and Hutchcroft~\cite{HH21}. Their proof combines a two-ghost inequality, a surgery
lemma~\cite[Lemma~1.6]{HH21}, an escape estimate for random walk~\cite[Proposition~3.1]{HH21} and
the mass-transport principle into a bootstrap inequality for
$\E_p\exp[\log^\beta|C_v|]$. The random-walk estimate is a statement about simple random walk only,
and the final calculus is model free; the other steps are replaced below. Let $G$ be as in
Theorem~\ref{thm:HH}. Put $P_p(n)=\inf_v\Pp_p(|C_v|\ge n)$, with
$\kappa_p(k)=\inf\{\tau_p(u,v):d(u,v)\le k\}$ as before.

\begin{lemma}[Site surgery]\label{lem:surgery}
Let $G$ be connected and locally finite, and let $p\in(0,1)$. Then for all $n,k\ge1$,
\[
P_p(n)^2\le\kappa_p(k)+\Bigl[\sum_{j=0}^{k-2}p^{-j}\Bigr]\sup_z\Pp_p(H_n(z)).
\]
\end{lemma}

\begin{proof}
Fix $u,v$ with $d(u,v)\le k$. By Harris's inequality,
$P_p(n)^2\le\Pp(|C_u|\ge n)\Pp(|C_v|\ge n)\le\Pp(|C_u|\ge n,\,|C_v|\ge n)\le\tau_p(u,v)+\Pp(E)$,
where $E=\{|C_u|\ge n,\ |C_v|\ge n,\ u\nlr v\}$. On $E$ both $u$ and $v$ are open. Let $m=d(u,v)$. If
$m\le1$ then $E=\varnothing$, since $u\lr u$ and adjacent open sites are connected. So assume $m\ge2$
and fix a geodesic $u=y_0,y_1,\dots,y_m=v$.

For $\omega\in E$, let $\omega_j$ be $\omega$ with $y_1,\dots,y_j$ set open, so $\omega_0=\omega$. In
$\omega_{m-1}$ all of $y_0,\dots,y_m$ are open, so $u\lr v$. Let
$i=i(\omega)=\min\{j\ge1:u\lr v\text{ in }\omega_j\}$, so $1\le i\le m-1$. We claim that
$\omega_{i-1}\in H_n(y_i)$.
\begin{itemize}
\item The site $y_i$ is closed in $\omega_{i-1}$, since otherwise $\omega_i=\omega_{i-1}$,
contradicting minimality.
\item The sites $y_0,\dots,y_{i-1}$ are open in $\omega_{i-1}$, so $y_i$ is adjacent to
$C_u(\omega_{i-1})$.
\item Every open path from $u$ to $v$ in $\omega_i$ visits $y_i$, because there is none in
$\omega_{i-1}$. Its segment after the last visit to $y_i$ is open in $\omega_{i-1}$, starts at a
neighbour of $y_i$ and ends at $v$; so $y_i$ is adjacent to $C_v(\omega_{i-1})$.
\item The clusters $C_u(\omega_{i-1})$ and $C_v(\omega_{i-1})$ are distinct, because $u\nlr v$ in
$\omega_{i-1}$, and both have at least $n$ vertices, because opening sites only enlarges clusters.
\end{itemize}
Let $Y=\{y_1,\dots,y_{i-1}\}$. The map $\omega\mapsto\omega_{i-1}$, which opens $Y$, sends $\Pp_p$ to
$\Pp_p(\,\cdot\mid Y\text{ open})$, and it maps $E\cap\{i(\omega)=i\}$ into $H_n(y_i)$. Hence
\[
\Pp(E\cap\{i(\omega)=i\})\le\Pp(H_n(y_i)\mid Y\text{ open})\le p^{-(i-1)}\Pp(H_n(y_i)).
\]
Summing over $1\le i\le m-1\le k-1$ gives
$\Pp(E)\le\sum_{j=0}^{k-2}p^{-j}\sup_z\Pp(H_n(z))$, and taking the infimum over the pair proves
the lemma.
\end{proof}

In the bond surgery~\cite[Lemma~1.6]{HH21}, the first merging edge is closed and joins two clusters.
Here the first merging site is closed and adjacent to two clusters; the counting is the same, and
since $H_n(z)$ has no finiteness clause the lemma holds for every $p\in(0,1)$.

Appendix~\ref{app:intermediate} completes the proof of Theorem~\ref{thm:HH}. There a site version
of~\cite[Lemma~4.2]{HH21} (Lemma~\ref{lem:kappa}) bounds $\kappa_p(k)$ through the escape estimate for
random walk and the mass-transport principle; combined with Lemma~\ref{lem:surgery} and
Proposition~\ref{prop:two-cluster}, it gives a bootstrap inequality for $\E_p\exp[\log^\beta|C_v|]$
that is uniform in $p<\ps(G)$.

\begin{remark}\label{rem:HH-changes}
Compared with~\cite{HH21}, the two-ghost inequality~\cite[Theorem~2.1]{HH21} is replaced by
Proposition~\ref{prop:two-cluster}, which needs subexponential growth, whereas the bond inequality
holds on all unimodular quasi-transitive graphs; this is why Theorem~\ref{thm:HH} assumes subexponential growth. The
surgery~\cite[Lemma~1.6]{HH21} is replaced by Lemma~\ref{lem:surgery}; $P_p(n)$ is defined through
$|C_v|$ rather than the edges touching the cluster, and the Harris comparison costs $p^{d+1}$ rather
than $p^d$; the bound $p_c\ge1/(M-1)$ counts site paths; sharpness is~\cite{AV08}; and the
mass-transport function uses $C_\rho=\varnothing$ for closed $\rho$.
\end{remark}

\section{Intermediate growth beyond heat-kernel bounds}\label{sec:beyond-HK}

This section proves Theorem~\ref{thm:HH-disp} and Corollary~\ref{cor:VC}, and records how growth
limits the return-probability bounds that Theorems~\ref{thm:HH} and~\ref{thm:HH-disp} can use. We keep
the notation of Section~\ref{sec:intermediate} and Appendix~\ref{app:intermediate}: $P_p(n)$,
$\kappa_p(k)$, the random root $\rho$, $\Psi_\beta(p)$, and the walk $(X_t)$ with law $\mathrm P_v$
from $v$.

\subsection{A displacement exponent}

Hermon and Hutchcroft state the bond form of the following extension without
proof~\cite[Remark~5.1]{HH21}. The only change from the proof of Theorem~\ref{thm:HH} is the first
inequality of Lemma~\ref{lem:kappa}, which compares the two-point function with the walk at a
time $t$ instead of at the distance $k$.

\begin{lemma}\label{lem:kappa-disp}
Let $G$ be quasi-transitive with unimodular automorphism group and degrees at most $M$, and suppose
that \textup{(i)} and \textup{(ii)} of Theorem~\ref{thm:HH-disp} hold. Let $p<\ps(G)$ and
$\beta\in(0,1]$, let $c_2=c_2(\beta,\alpha,c,M)$ be as in Lemma~\ref{lem:kappa}, and put
$t(k)=\lfloor(k/C_d)^{1/\nu}\rfloor$. Then for every $k$ with $t(k)\ge1$,
\[
c_d\,\kappa_p(k)\le\E_p\bigl[\mathrm P_\rho(X_{t(k)}\in C_\rho)\bigr]
\le2M^{1/2}\,\Psi_\beta(p)\exp\bigl(-c_2\,t(k)^{\beta/(\alpha+\beta)}\bigr).
\]
\end{lemma}

\begin{proof}
Write $t=t(k)$, so that $C_dt^\nu\le k$. Then
\[
\E_p\mathrm P_\rho(X_t\in C_\rho)=\E_\mu\sum_vp_t(\rho,v)\tau_p(\rho,v)
\ge\E_\mu\sum_{v:\,d(\rho,v)\le k}p_t(\rho,v)\,\kappa_p(k)\ge c_d\,\kappa_p(k)
\]
by (ii). The second inequality is the second inequality of Lemma~\ref{lem:kappa} at time $t$ in place
of $k$. Its proof uses \eqref{eq:HK} only with $0<\gamma\le1$, and the absorption of the term
$e^{-c_1t^\gamma}$ uses $\gamma=1/(1+\alpha)\ge\beta/(\alpha+\beta)$ and $t\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:HH-disp}]
The proof is that of Theorem~\ref{thm:HH} in Appendix~\ref{app:intermediate}, with
Lemma~\ref{lem:kappa-disp} in place of Lemma~\ref{lem:kappa}. Let
$\beta\in(0,\min\{1,1/\nu-\alpha\})$, a nonempty interval by (iii), and put
\[
b=\frac{\beta}{\nu(\alpha+\beta)}.
\]

\emph{Setup.} As there, $\ps(G)\ge1/(M-1)>1/(2M)$, the graph is amenable and hence unimodular, and for
$p\in[1/(2M),\ps(G))$ Proposition~\ref{prop:two-cluster} with $p_*=1/(2M)$ gives
$\sup_z\Pp_p(H_n(z))\le C_Gn^{-1/2}$.

\emph{The $\kappa$ term.} If $t(k)\ge1$, then $t(k)\ge(k/C_d)^{1/\nu}/2$, and
Lemma~\ref{lem:kappa-disp} gives $\kappa_p(k)\le C\Psi_\beta(p)\exp(-c_3k^b)$, where $C,c_3>0$ do not
depend on $p$. For the finitely many $k$ with $t(k)=0$ the same bound holds after enlarging $C$,
since $\kappa_p(k)\le1\le\Psi_\beta(p)$.

\emph{Choice of $k$.} With $k=\max\bigl(1,\lceil\tfrac14\log_{2M}n\rceil\bigr)$ in
Lemma~\ref{lem:surgery}, the surgery term is at most $2MC_Gn^{-1/4}$ as before, and the $\kappa$ term
is at most $C\Psi_\beta(p)\exp(-c_3'\log^bn)$. Since $n^{-1/4}\le C\exp(-c\log^{\min(b,1)}n)$ and
$\Psi_\beta\ge1$,
\[
P_p(n)^2\le C'\,\Psi_\beta(p)\exp\bigl(-c_4\log^{\min(b,1)}n\bigr).
\]

\emph{From the infimum to the supremum over $v$} the passage is unchanged:
$\sup_v\Pp_p(|C_v|\ge n)\le C_4\Psi_\beta(p)^{1/2}\exp(-\tfrac{c_4}2\log^{\min(b,1)}n)$.

\emph{Integration.} With $Y_v=\exp(\log^\beta\max(1,|C_v|))$, for $x\ge1$,
\[
\Pp(Y_v>x)\le C_4\Psi_\beta(p)^{1/2}\exp\bigl(-\tfrac{c_4}2\log^{\min(b,1)/\beta}x\bigr).
\]
Here $\min(b,1)/\beta>1$: indeed $b/\beta=1/(\nu(\alpha+\beta))>1$ because $\beta<1/\nu-\alpha$, and
$1/\beta>1$ because $\beta<1$. So the integral of the right side over $[1,\infty)$ is finite, and
$\Psi_\beta(p)\le\sup_v\E_pY_v\le1+C_5\Psi_\beta(p)^{1/2}$.

\emph{Conclusion.} Finiteness of $\Psi_\beta(p)$ for $p<\ps(G)$, the rearrangement, the extension to
$p<1/(2M)$, the passage to $\ps(G)$ by monotone convergence and the proof that $\ps(G)<1$ are verbatim
as in the proof of Theorem~\ref{thm:HH}.
\end{proof}

\subsection{Growth and the displacement exponent}

\begin{lemma}\label{lem:VC}
Let $G$ be as in Theorem~\ref{thm:HH-disp}, without hypotheses \textup{(i)--(iii)}. If
$V_+(j)\le\exp(Aj^b)$ for every integer $j\ge1$, with $A<\infty$ and $b\in(0,1)$, then \textup{(ii)}
of Theorem~\ref{thm:HH-disp} holds with $\nu=1/(2-b)$, $c_d=1/2$ and a constant $C_d=C(A,b,M)$.
\end{lemma}

\begin{proof}
Simple random walk is reversible with respect to $\pi(x)=\deg x\in[1,M]$, so the Varopoulos--Carne
bound~\cite[Theorem~13.4]{LP16} gives
$p_t(x,y)\le2(\pi(y)/\pi(x))^{1/2}\exp(-d(x,y)^2/(2t))\le2M^{1/2}\exp(-d(x,y)^2/(2t))$. Hence
\[
\mathrm P_v(d(v,X_t)>R)\le2M^{1/2}\sum_{j>R}V_+(j)e^{-j^2/(2t)}\le2M^{1/2}\sum_{j>R}\exp\Bigl(Aj^b-\frac{j^2}{2t}\Bigr).
\]
If $R=Ct^{1/(2-b)}$ and $j>R$, then $j^{2-b}>C^{2-b}t$, so $j^2/(2t)>(C^{2-b}/2)j^b$. Choose
$K=K(b,M)$ with $2M^{1/2}\sum_{j\ge1}e^{-Kj^b}\le1/2$, and $C$ with $C^{2-b}/2\ge A+K$. Then
$\mathrm P_v(d(v,X_t)>Ct^{1/(2-b)})\le1/2$ for every $v$ and $t\ge1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:VC}]
The bound $V_+(r)\le\exp(Ar^b)$ gives $\log V_+(r)=o(r)$, and Lemma~\ref{lem:VC} gives (ii) of
Theorem~\ref{thm:HH-disp} with $\nu=1/(2-b)\in(1/2,1)$. Condition (iii) then reads
$(1-\gamma)/\gamma<2-b$, that is, $\gamma>1/(3-b)$, which is assumed. Theorem~\ref{thm:HH-disp}
applies.
\end{proof}

\subsection{Growth bounds limit return-probability bounds}

The following lemma is the standard test-function argument with balls at good radii; we include its
short proof.

\begin{lemma}\label{lem:HK-growth}
Let $G$ be a connected graph with all degrees in $[1,M]$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Fix a vertex $v$ and $R_0\ge1$, and suppose that $|B(v,2R_0)|\le\exp(A(2R_0)^\beta)$ with
$A\ge1$ and $\beta\in(0,1)$. Put $m=\lceil2A(2R_0)^\beta\rceil$ and $h=\lfloor R_0/m\rfloor$, and
assume that $h^2\ge4M$. Then for every $n\ge1$,
\[
\max_{x\in B(v,2R_0)}p_{2n}(x,x)\ge(2M^2)^{-1}\exp\bigl(-2A(2R_0)^\beta-8Mn/h^2\bigr).
\]
\item If $\liminf_{r\to\infty}r^{-\beta}\log V_+(r)<\infty$ for some $\beta\in(0,1)$, then
\eqref{eq:HK} fails for every $c>0$ and every $\gamma>\beta/(2-\beta)$. In particular, if
$\liminf_rr^{-2/3}\log V_+(r)<\infty$, then $G$ satisfies \eqref{eq:HK} for no $c>0$ and
$\gamma>1/2$, and Theorem~\ref{thm:HH} does not apply to $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
Simple random walk $P$ is self-adjoint on $\ell^2(\pi)$ with $\pi(x)=\deg x\in[1,M]$. For finitely
supported $f\ge0$ write $\langle\cdot,\cdot\rangle$ for the $\pi$-inner product,
$\mathcal E(f)=\langle f,(I-P)f\rangle=\sum_{xy\in E}(f(x)-f(y))^2$ and $\|f\|_1=\sum_x\pi(x)f(x)$.

\emph{Step 1.} By reversibility and the Cauchy--Schwarz inequality,
\[
\frac{p_{2n}(x,y)}{\pi(y)}\le\Bigl(\frac{p_{2n}(x,x)\,p_{2n}(y,y)}{\pi(x)\pi(y)}\Bigr)^{1/2},
\]
so
\[
\langle f,P^{2n}f\rangle=\sum_{x,y}\pi(x)f(x)p_{2n}(x,y)f(y)\le\|f\|_1^2\max_{x\in\operatorname{supp}f}
\frac{p_{2n}(x,x)}{\pi(x)}\le\|f\|_1^2\max_{x\in\operatorname{supp}f}p_{2n}(x,x).
\]

\emph{Step 2.} Let $\nu_f$ be the spectral measure of $f$. If $\langle f,Pf\rangle\ge0$, Jensen's
inequality for $s\mapsto s^n$ applied to $\lambda^2$ gives
\[
\langle f,P^{2n}f\rangle=\int\lambda^{2n}\,d\nu_f\ge\|f\|^2\Bigl(\frac{\|Pf\|^2}{\|f\|^2}\Bigr)^n
\ge\|f\|^2\Bigl(\frac{\langle f,Pf\rangle}{\|f\|^2}\Bigr)^{2n},
\]
and $\langle f,Pf\rangle/\|f\|^2=1-\mathcal E(f)/\|f\|^2$.

\emph{Step 3: a good radius.} Let $\ell(t)=\log|B(v,t)|$. The $m$ increments
$\ell(R_0+jh)-\ell(R_0+(j-1)h)$, $j=1,\dots,m$, are nonnegative and sum to at most
$\ell(2R_0)\le A(2R_0)^\beta\le m/2$, so one of them is at most $1/2<\log2$. For that $j$ put
$R=R_0+jh\le2R_0$; then $|B(v,R)|\le2|B(v,R-h)|$.

\emph{Step 4: a test function.} Let $f(x)=\min\bigl(1,(R-d(v,x))_+/h\bigr)$. Then $f=1$ on $B(v,R-h)$,
$\operatorname{supp}f\subseteq B(v,R)$ and $|f(x)-f(y)|\le1/h$ along edges, and only edges with an
endpoint in $B(v,R)$ contribute to $\mathcal E(f)$. So $\mathcal E(f)\le M|B(v,R)|/h^2$,
$\|f\|^2\ge|B(v,R-h)|$ and $\|f\|_1\le M|B(v,R)|$. Hence $\mathcal E(f)/\|f\|^2\le2M/h^2\le1/2$, and
\[
\frac{\|f\|^2}{\|f\|_1^2}\ge\frac{|B(v,R-h)|}{M^2|B(v,R)|^2}\ge\frac{1}{2M^2|B(v,R)|}
\ge\frac{1}{2M^2|B(v,R)|^2}.
\]

\emph{Step 5.} Combining Steps 1, 2 and 4 with $1-s\ge e^{-2s}$ for $s\in[0,1/2]$,
\[
\max_{x\in B(v,R)}p_{2n}(x,x)\ge(2M^2)^{-1}|B(v,R)|^{-2}e^{-8Mn/h^2}
\ge(2M^2)^{-1}\exp\bigl(-2A(2R_0)^\beta-8Mn/h^2\bigr),
\]
which proves (a).

\emph{Step 6.} For (b), let $A\ge1$ be such that $\log V_+(2R_0)\le A(2R_0)^\beta$ along an unbounded
sequence of $R_0$. Then $h\ge R_0/(2m)\ge c_AR_0^{1-\beta}$ for large $R_0$. For each such $R_0$ take
$n=\lfloor R_0^{2-\beta}\rfloor$. Both exponents in (a) are then $O(n^{\beta/(2-\beta)})$, so
$\max_xp_{2n}(x,x)\ge\exp(-Cn^{\beta/(2-\beta)})$ along an unbounded sequence of $n$, which
contradicts \eqref{eq:HK} when $\gamma>\beta/(2-\beta)$. For $\beta=2/3$, $\beta/(2-\beta)=1/2$.
\end{proof}

\begin{remark}[Scope]\label{rem:scope-HK}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item By Lemma~\ref{lem:HK-growth}(b) with $\beta=2/3$, Theorem~\ref{thm:HH} misses every
quasi-transitive graph whose growth is at most $\exp(Cr^{2/3})$ along a sequence of radii.
\item If $V_+(r)\le\exp(Ar^b)$ for all $r$, Lemma~\ref{lem:HK-growth}(b) allows \eqref{eq:HK} only with
$\gamma\le b/(2-b)$. So Corollary~\ref{cor:VC} with exponent $b$ applies to some graph only if
$1/(3-b)<b/(2-b)$, that is, $b^2-4b+2<0$, or $b>2-\sqrt2$. In particular, for $b\le2-\sqrt2$ neither
Corollary~\ref{cor:VC} nor Theorem~\ref{thm:HH} covers a graph with $V_+(r)\le\exp(Ar^b)$.
\item Theorem~\ref{thm:HH-disp} has a weaker hypothesis than Theorem~\ref{thm:HH} whenever $\nu<1$ is
available, and Corollary~\ref{cor:VC} lowers the threshold from $\gamma>1/2$ to $\gamma>1/(3-b)$. We
cannot certify that this enlarges the class of graphs covered: we know of no quasi-transitive graph
of intermediate growth with $V_+(r)\le\exp(Ar^b)$ for some $b<1$ that satisfies \eqref{eq:HK} with
some $\gamma\in(1/(3-b),1/2]$ and with no $\gamma>1/2$.
\item Since $\nu\ge1/2$ in (ii), condition (iii) of Theorem~\ref{thm:HH-disp} forces
$(1-\gamma)/2<\gamma$, that is, $\gamma>1/3$. For the first Grigorchuk group the known bounds are
$e^{-n^{1/2}}\lesssim p_{2n}(\mathrm{id},\mathrm{id})\lesssim e^{-n^{1/3}}$~\cite[Proposition~1.4]{Zhe24},
which do not give \eqref{eq:HK} with any $\gamma>1/3$. So neither Theorem~\ref{thm:HH-disp} nor
Corollary~\ref{cor:VC} is known to apply to its Cayley graphs. Corollary~\ref{cor:product} covers
their products with $\Z^2$.
\end{enumerate}
\end{remark}

\section{Graphs with a \texorpdfstring{$\Z^2$}{Z\^{}2} coordinate}\label{sec:Z2}

This section proves Theorem~\ref{thm:Z2} and Corollary~\ref{cor:product}. Throughout, $G$, $\Lambda$,
$\pi$, $D_\pi$, the epimorphism $a:g\mapsto a_g$ and $\ell_0$ are as in Theorem~\ref{thm:Z2}, and
$\log V_+(r)=o(r)$.
Since $\Lambda$ acts with finitely many vertex orbits, $G$ is quasi-transitive; let $k$ be the number
of $\Lambda$-orbits and $D$ the maximum degree. For $u\in\Z^2$ and $N\ge0$, the \emph{slab}
$\cS(u,N)=G[\pi^{-1}(\cQ(u,N))]$ is the subgraph induced on the vertices with coordinate in
$\cQ(u,N)$. For $N\ge\ell_0$ the set $\pi^{-1}(\cQ(u,N-\ell_0))$ is nonempty because $\pi$ is onto,
and we let $\mathcal M(u,N)$ be the component of $\cS(u,N)$ that contains it, given by~\eqref{eq:Sprime}.

\paragraph{Products.} Let $H$ be connected, locally finite and quasi-transitive, and $G=H\square\Z^2$,
the graph on $V(H)\times\Z^2$ in which $(h,n)\sim(h',n')$ if $h\sim h'$ and $n=n'$, or $h=h'$ and
$|n-n'|_1=1$. The group $\Lambda=\Aut(H)\times\Z^2$ acts by $(\gamma,u)(h,n)=(\gamma h,n+u)$ with
finitely many vertex orbits, $\pi(h,n)=n$ is onto with $D_\pi=1$, and $a_{(\gamma,u)}=u$. Every slab
$H\times\cQ(u,N)$ is connected, so~\eqref{eq:Sprime} holds with $\ell_0=0$.

\begin{lemma}[Slabs]\label{lem:slabs}
Let $N,N'\ge\ell_0$ and $u,u'\in\Z^2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\mathcal M(u,N)$ is connected and locally finite, and quasi-transitive under its automorphism
group: the stabilizer of $\mathcal M(u,N)$ in $\ker a$ already acts on it with at most $k|\cQ(u,N)|$
orbits. Its balls in its own graph metric have at most $V_+(r)$ vertices. If $\mathcal M(u,N)$ is
infinite, then for every $p\in(0,1)$ site percolation on $\mathcal M(u,N)$ has an infinite cluster with
probability $0$ or $1$, and in the second case almost surely exactly one.
\item If $\cQ(u,N)\subseteq\cQ(u',N'-\ell_0)$, then $\mathcal M(u,N)\subseteq\mathcal M(u',N')$, as an
induced subgraph.
\item $g\mathcal M(u,N)=\mathcal M(u+a_g,N)$ for every $g\in\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $x,y\in\pi^{-1}(q)$ and $y=gx$ with $g\in\Lambda$, then $a_g=\pi(y)-\pi(x)=0$. So two vertices
of one $\Lambda$-orbit with the same coordinate lie in one $\ker a$-orbit, and $\ker a$, which
preserves every level set of $\pi$, acts on $\pi^{-1}(\cQ(u,N))$ with at most $k|\cQ(u,N)|$ orbits
and preserves $\cS(u,N)$. If $x,y\in\mathcal M(u,N)$ and $y=gx$ with $g\in\ker a$, then $g$ maps
$\mathcal M(u,N)$ onto the component of $\cS(u,N)$ containing $y$, which is $\mathcal M(u,N)$. So the
stabilizer of $\mathcal M(u,N)$ in $\ker a$ acts on it with at most $k|\cQ(u,N)|$ orbits. A path in
$\mathcal M(u,N)$ is a path in $G$, so its balls are contained in balls of $G$. The zero--one
statement is Lemma~\ref{lem:basic}(b) for $\mathcal M(u,N)$, and uniqueness is
Lemma~\ref{lem:uniqueness} applied to the graph $\mathcal M(u,N)$, whose hypotheses (infinite,
connected, locally finite, quasi-transitive, $\log V_+(r)=o(r)$) have just been checked.

(b) $\mathcal M(u,N)\subseteq\pi^{-1}(\cQ(u,N))\subseteq\pi^{-1}(\cQ(u',N'-\ell_0))\subseteq
\mathcal M(u',N')$, and both carry the edges induced from $G$.

(c) $g$ maps $\pi^{-1}(\cQ(u,N))$ onto $\pi^{-1}(\cQ(u+a_g,N))$ and $\pi^{-1}(\cQ(u,N-\ell_0))$ onto
$\pi^{-1}(\cQ(u+a_g,N-\ell_0))$, and it maps the components of $\cS(u,N)$ onto those of
$\cS(u+a_g,N)$.
\end{proof}

\begin{proposition}[Moves without the bounded-ray hypothesis]\label{prop:moves-Z2}
Assume, in addition, that $0<p_c:=\ps(G)<1$ and that critical site percolation on $G$ has an infinite
cluster with positive probability. Then the conclusion of Proposition~\ref{prop:moves} holds: for
every $0<e,\eta<1/10$ there is an integer $m$ such that for every $\rho_0>0$ there are an invertible
linear map $\Phi$ of $\R^2$ and $p'\in[p_c/2,p_c)$ such that $(t,z)=\Phi\pi$ has edge increments at
most $\rho_0$ in the supremum norm and, for every $y\in V$ and $\sigma\in\{-1,1\}$, the event
$E_\sigma(y)$ of Proposition~\ref{prop:moves} satisfies $\Pp_{p'}(E_\sigma(y))\ge1-\eta$.
\end{proposition}

\begin{proof}
Since $G$ is quasi-transitive with $\log V_+(r)=o(r)$, Lemma~\ref{lem:uniqueness} gives almost surely
exactly one infinite cluster at $p_c$.

\emph{Case A: at $p_c$ there is almost surely no infinite open self-avoiding path with bounded
$\pi$-projection.} Then all hypotheses of Proposition~\ref{prop:moves} hold, and it gives the
conclusion.

\emph{Case B: such a path exists with positive probability.} Its vertices lie in $\pi^{-1}(\cQ(0,N))$
for some $N$, so for some $N_0$ the restriction of the configuration to $\cS(0,N_0)$ has an infinite
open cluster with positive probability. By~\eqref{eq:Sprime}, $\pi^{-1}(\cQ(0,N_0))\subseteq
\mathcal M(0,N_1)$ with $N_1:=N_0+\ell_0$. So $\mathcal M(0,N_1)$ is infinite and has an infinite open
cluster with positive probability, hence almost surely, and that cluster is almost surely unique
(Lemma~\ref{lem:slabs}(a)); call it $\mathcal J(0,N_1)$. Since $g\mapsto a_g$ is onto,
Lemma~\ref{lem:slabs}(c) and the invariance of $\Pp_{p_c}$ give the same for every
$\mathcal M(u,N_1)$: it has almost surely a unique infinite open cluster $\mathcal J(u,N_1)$. If
$\cQ(u,N_1)\subseteq\cQ(u',N'-\ell_0)$, then by Lemma~\ref{lem:slabs}(b) $\mathcal M(u',N')$ contains
the infinite open connected set $\mathcal J(u,N_1)$; so it is infinite and has almost surely a unique
infinite open cluster $\mathcal J(u',N')$, and $\mathcal J(u,N_1)\subseteq\mathcal J(u',N')$.

Fix $o$ with $\pi(o)=0$ and $0<e,\eta<1/10$. The balls $B(o,m_0)$ exhaust $V$ and
$\mathcal J(0,N_1)\ne\varnothing$ almost surely, so there is $m_0$ with
$\Pp_{p_c}(B(o,m_0)\cap\mathcal J(0,N_1)\ne\varnothing)\ge1-\eta/10$. Let $c$ be such that every vertex is
within distance $c$ of $\Lambda o$, and put $m=m_0+c$. Thus $m$ depends only on $\eta$, $N_1$, the
graph and the law at $p_c$, not on $\rho_0$.

Given $\rho_0>0$, choose an integer $U$ with $U\ge8(N_1+\ell_0)/e$, $D_\pi/U\le\rho_0$ and
$cD_\pi/U<e/8$, and put $\Phi=U^{-1}\mathrm{Id}$; then $(t,z)=\Phi\pi$ has edge increments at most
$\rho_0$ in the supremum norm. For $\sigma=\pm1$ let $u_\sigma=(U,\sigma U)$. Then
$\cQ(0,N_1)\cup\cQ(u_\sigma,N_1)\subseteq\cQ(0,3U-\ell_0)$, so
$\mathcal J(0,N_1)\cup\mathcal J(u_\sigma,N_1)\subseteq\mathcal J(0,3U)$. Let $E'_\sigma$ be the event
that a site-open path starts in $B(o,m_0)$, has all its vertices in $\pi^{-1}(\cQ(0,3U))$, and ends in
$\pi^{-1}(\cQ(u_\sigma,N_1))$. On the event $\{B(o,m_0)\cap\mathcal J(0,N_1)\ne\varnothing\}$,
intersected with the almost sure events above, take $a\in B(o,m_0)\cap\mathcal J(0,N_1)$ and
$b\in\mathcal J(u_\sigma,N_1)$. They lie in the cluster $\mathcal J(0,3U)$ of $\mathcal M(0,3U)$, so a
site-open path inside $\mathcal M(0,3U)$ joins them, and $E'_\sigma$ occurs. Hence
$\Pp_{p_c}(E'_\sigma)\ge1-\eta/10$. On $E'_\sigma$ the path has coordinates $\Phi\pi$ within
supremum distance $3$ of $(0,0)$, and its endpoint $b$ satisfies $|\pi(b)-u_\sigma|_\infty\le N_1\le
eU/8$, so its coordinates are within $e/8$ of $(1,\sigma)$.

For $y\in V$ take $g\in\Lambda$ with $d(go,y)\le c$. Since $\pi(go)=a_g$, the translate $gE'_\sigma$
gives a site-open path that starts in $B(go,m_0)\subseteq B(y,m)$, stays within $3$ of $\Phi\pi(go)$
and ends within $e/8$ of $\Phi\pi(go)+(1,\sigma)$. As $|\Phi\pi(go)-\Phi\pi(y)|_\infty\le cD_\pi/U<e/8$,
it stays within $100$ of $(t(y),z(y))$ and ends within $e/4$ of $(t(y)+1,z(y)+\sigma)$. So
$gE'_\sigma\subseteq E_\sigma(y)$.

Finally, $E'_\sigma$ is an increasing union of events ``one of finitely many given finite paths is
open''; choose such a finite union $F_\sigma\subseteq E'_\sigma$ with $\Pp_{p_c}(F_\sigma)\ge1-\eta/5$
for both $\sigma$. Its probability is a polynomial in $p$, so there is $p'\in[p_c/2,p_c)$ with
$\Pp_{p'}(F_\sigma)\ge1-\eta$ for both $\sigma$, and by invariance
$\Pp_{p'}(E_\sigma(y))\ge\Pp_{p'}(gF_\sigma)\ge1-\eta$ for every $y$. The radius $m$ was fixed before
$\rho_0$, and $\Phi$ before $p'$.
\end{proof}

In the proof of~\cite[Proposition~8.1]{OAIQT}, the hypothesis that excludes rays with bounded
projection is used to find a first exit from an ellipse and to make a ray longitudinally unbounded.
Case~B is exactly the situation it excludes.

\begin{proof}[Proof of Theorem~\ref{thm:Z2}]
Suppose that $\theta_v(p_c)>0$ for some $v$. Then critical site percolation has an infinite cluster with
positive probability, which is the hypothesis of Proposition~\ref{prop:moves-Z2}. Since $G$ is
quasi-transitive, $0<p_c<1$ by Lemma~\ref{lem:basic}(a) and the hypothesis $\ps(G)<1$. So
Proposition~\ref{prop:moves-Z2} gives the conclusion of Proposition~\ref{prop:moves}. With it, the
corridor construction of Appendix~\ref{app:corridors} (layout and Lemma~\ref{lem:corridors}, the
parameters, the relay regions with~\ref{R1}--\ref{R2}, Proposition~\ref{prop:transfer} and
Proposition~\ref{prop:exploration}) produces an infinite cluster with positive probability at the
parameter $p'<p_c$, a contradiction. Remark~\ref{rem:interface} checks that the construction uses only
the conclusion of Proposition~\ref{prop:moves}.
\end{proof}

\begin{remark}[What the corridor construction uses]\label{rem:interface}
Appendix~\ref{app:corridors} is written under the hypotheses of Proposition~\ref{prop:moves}, but it
uses only the following: the data $(\Lambda,\pi)$ and $0<p_c<1$; the maximum degree $D$ of $G$ and the
ball sizes $V_+(m)$ and $V_+(4m+2)$; a vertex $o$ with $\pi(o)=0$; the integer $m$, and then $\Phi$
and $p'$ with $p_c/2\le p'\le p_c$, given by the conclusion of Proposition~\ref{prop:moves} in its order
of quantifiers; the event $E_{\pm1}(y)$ and the fact that a prefix of a site-open path is site-open,
in~\ref{R2}; and the general Lemma~\ref{lem:failure} and Harris's inequality
(Lemma~\ref{lem:basic}(c)). Neither Proposition~\ref{prop:transfer} nor
Proposition~\ref{prop:exploration} uses uniqueness of the infinite cluster, the absence of rays with
bounded projection, the growth of $G$ or a nilpotent structure, and the same holds for the material
of~\cite[Section~9]{OAIQT} that they import: the layout and Lemma~9.1, the scales of Section~9.2, and
the conditional-kernel and contour arguments in the proof of Proposition~9.3.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:product}]
With $\Lambda$ and $\pi$ as in the paragraph on products, $G=H\square\Z^2$ is infinite, connected and
locally finite, and satisfies the hypotheses of Theorem~\ref{thm:Z2} on the action and the coordinate,
with~\eqref{eq:Sprime} for $\ell_0=0$. The graph metric of $G$ is $d_H+d_{\Z^2}$, so
$B_G((h,n),r)\subseteq B_H(h,r)\times B_{\Z^2}(n,r)$ and $V^G_+(r)\le V^H_+(r)(2r+1)^2$; hence
$\log V^G_+(r)=o(r)$. Finally $\{h_0\}\times\Z^2$ induces a copy of $\Z^2$ in $G$, so
$\ps(G)\le\ps(\Z^2)<1$ (Corollary~\ref{cor:lattices}). Theorem~\ref{thm:Z2} applies. If $H$ has
intermediate growth, then so has $G$, since in addition $V^G_-(r)\ge V^H_-(r)$.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{thm:Z2}]\label{rem:scope-Z2}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item The theorem needs a group action with an epimorphism onto $\Z^2$. A torsion group, such as the
first Grigorchuk group, has no such epimorphism, so the theorem does not apply to its Cayley graphs
through the group itself; we have not examined other groups acting on them. Graphs with a single
coordinate, such as $H\square\Z$, are not covered either: the exploration of
Proposition~\ref{prop:exploration} runs on the oriented lattice $\N_0^2$ of corridors.
\item Condition~\eqref{eq:Sprime} is used in Case~B. Without it the slab clusters
$\mathcal J(0,N_1)$ and $\mathcal J(u_\sigma,N_1)$ need not be joined within a window of width of order
$U$; the polynomial case uses the nilpotent induction instead (Step~3 of the proof of
Theorem~\ref{thm:structured}).
\item Quasi-transitivity enters three times: uniqueness in $G$ and in the slab components, the
transport of the move events from $o$ to every $y$, and the finiteness of $D$ and $V_+$ in the
corridor parameters. Subexponential growth enters through uniqueness.
\item For bond percolation the conclusion of Theorem~\ref{thm:Z2} is contained
in~\cite[Theorem~1.1]{OAIQT}.
\end{enumerate}
\end{remark}

\section{Nonunimodular automorphism groups}\label{sec:nonunimod}

This section proves Theorem~\ref{thm:nonunimod}. Throughout it, $G$ is an infinite, connected,
locally finite, quasi-transitive simple graph with maximum degree $D$, and $\Gamma=\Aut(G)$ is
nonunimodular. By fact (ii) of Section~\ref{sec:growth}, whose quasi-transitive case is
Salvatori's~\cite{Sal92}, \cite[Exercise~8.30]{LP16}, $G$ is nonamenable, so it has exponential
growth by fact (i). Steps 1--4 of Section~\ref{sec:exponential} therefore apply: if
critical site percolation has an infinite cluster with positive probability, then it has infinitely
many almost surely. It remains to exclude infinitely many infinite clusters at $p_c$, and we follow
Tim\'ar's argument for bond percolation on transitive graphs~\cite{Tim06}.

Hutchcroft's modular function gives every vertex a height, and his tilted mass-transport principle
controls transports between vertices of bounded height difference
(Section~\ref{sec:tilted}). An infinite cluster is \emph{light} or \emph{heavy} according to whether
its tilted weight is finite. Section~\ref{sec:light} excludes infinite light clusters at $p_c$: from
one at $p_c$ we build a supercritical branching structure at a slightly smaller parameter.
Section~\ref{sec:heavy} shows, for every $p\in(0,1)$, that at most two heavy clusters are \emph{bad},
that is, meet every finite union of levels only in finite pieces. Section~\ref{sec:assembly}
concludes: infinitely many heavy clusters would include two good ones, and the component of a finite
union of levels that contains both carries a quasi-transitive unimodular group. The theorem of
Benjamini, Lyons, Peres and Schramm on that component then places $p_c$ strictly above the critical
point of the component, which is at least $p_c$.

Two features of the general setting change Tim\'ar's argument. For quasi-transitive $G$ the group
need not act transitively on the levels, which affects the exhaustion of the levels by finite
partitions (Lemma~\ref{lem:levels-exhaust}). For site percolation, Tim\'ar's encounter points,
vertices whose removal leaves at least three heavy pieces of their cluster, need not exist: in the
line graph of a graph the neighbours of a vertex form at most two cliques, so removing one vertex
splits a site cluster into at most two pieces. We use finite connected separating sets instead
(Section~\ref{sec:heavy}). Remark~\ref{rem:timar} lists the steps of~\cite{Tim06} that we were
unable to verify as written; the argument below gives a complete proof without them.

Here we state the main steps and assemble the proof. Appendix~\ref{app:nonunimod} proves
Theorems~\ref{thm:light} and~\ref{thm:55s} and Lemma~\ref{lem:level-components}, together with the
auxiliary lemmas that they use.

\subsection{Heights and the tilted mass-transport principle}\label{sec:tilted}

Fix a set $\cO$ of representatives of the $\Gamma$-orbits and a vertex $o\in\cO$, and write $[v]$ for
the orbit of $v$. Let $\nu$ be the probability measure $\mu_{G,\Gamma}$ on $\cO$
of~\cite[Section~2.1]{HutNU}: the stationary measure of the lazy orbit chain, the image of lazy
simple random walk on the orbits, biased by $\deg^{-1}$ and normalized. Hutchcroft's modular function
is
\[
\Delta(u,v)=\frac{\nu([v])\,|\Stab_vu|}{\nu([u])\,|\Stab_uv|},\qquad u,v\in V.
\]
It is diagonally $\Gamma$-invariant, satisfies the cocycle identity
$\Delta(u,v)\Delta(v,w)=\Delta(u,w)$, and $v\mapsto\Delta(x,v)$ is harmonic for simple random walk
for every $x$~\cite[Lemma~2.3]{HutNU}; harmonicity holds for this choice of $\nu$, not for an
arbitrary measure on the orbits. Moreover $\Gamma$ is unimodular if and only if
$\Delta\equiv1$~\cite[Section~2.1]{HutNU}. Let $\rho$ be a random root with law $\nu$, independent of
everything else. The \emph{tilted mass-transport principle}~\cite[Proposition~2.2]{HutNU} states that
\begin{equation}\label{eq:tilted-MTP}
\E\sum_{v\in V}F(\rho,v)=\E\sum_{v\in V}F(v,\rho)\Delta(\rho,v)
\end{equation}
for every diagonally $\Gamma$-invariant $F:V\times V\to[0,\infty]$.

\paragraph{Heights.} Since $\Gamma$ is nonunimodular, $\Delta\not\equiv1$, so by the cocycle
identity and connectedness $\Delta(u,v)\ne1$ for some edge $\{u,v\}$. As
$\Delta(v,u)=\Delta(u,v)^{-1}$ and there are finitely many orbits of edges,
$t_0:=\max_{u\sim v}\log\Delta(u,v)$ is positive. The \emph{height} of $v$ is
$h(v)=t_0^{-1}\log\Delta(o,v)$. It has the following properties.
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=2.6em]
\item $\Delta(u,v)=e^{t_0(h(v)-h(u))}$ for all $u,v$, and $|h(u)-h(v)|\le1$ for $u\sim v$.
\item $h(\gamma v)=h(v)+h(\gamma o)$ for $\gamma\in\Gamma$, since
$\Delta(o,\gamma v)=\Delta(o,\gamma o)\Delta(\gamma o,\gamma v)=\Delta(o,\gamma o)\Delta(o,v)$.
\item $e^{t_0h}=\Delta(o,\cdot)$ is harmonic.
\end{enumerate}
A \emph{level} is a nonempty set $\{h=\lambda\}$, and a \emph{slab} is a set $\{a\le h<b\}$ with
$b-a\ge1$. By (H1) a slab separates $\{h<a\}$ from $\{h\ge b\}$: on a path from the first set to the
second, the first vertex with $h\ge a$ has $h<a+1\le b$. By (H2) every $\gamma\in\Gamma$ shifts all
heights by $h(\gamma o)$, so it maps levels to levels and slabs to slabs. If $G$ is transitive, then
$\nu$ is constant and $e^{t_0h(v)}=|\Stab_vo|/|\Stab_ov|$ is Tim\'ar's weight of
$v$~\cite[Section~2]{Tim06}, so the levels are his.

\paragraph{Light and heavy clusters.} An infinite cluster $C$ is \emph{light} if
$\sum_{x\in C}e^{t_0h(x)}<\infty$ and \emph{heavy} otherwise; for transitive $G$ this is Tim\'ar's
definition. A light cluster meets every set $\{h>c\}$ in finitely many vertices, so it attains its
maximum height, and if it is infinite it is unbounded below. By (H2), $\Gamma$ maps light clusters
to light clusters.

\paragraph{Transports inside classes.} Let $U$ be uniform on $[0,1)$, independent of the percolation.
The classes of the \emph{$1$-partition} are the slabs $\{n+U\le h<n+1+U\}$, $n\in\Z$. An element
$\gamma\in\Gamma$ maps the $1$-partition for $U$ to the one for $U+h(\gamma o)$ modulo $1$, so its law
is $\Gamma$-invariant. All random objects below are equivariant functions of the configuration, of $U$,
and of independent auxiliary randomness with $\Gamma$-invariant law (families of i.i.d.\ labels, and
the partitions of Lemma~\ref{lem:levels-exhaust}); so their joint law is $\Gamma$-invariant, and for a
random mass transport the expected mass $F(u,v)$ sent from $u$ to $v$ is diagonally invariant. If
mass is sent only between vertices of one class, then $|h(v)-h(\rho)|<1$ whenever $F(\rho,v)>0$ or
$F(v,\rho)>0$, so $\Delta(\rho,v)\in(e^{-t_0},e^{t_0})$ by (H1), and~\eqref{eq:tilted-MTP} gives
\begin{equation}\label{eq:MTP-class}
e^{-t_0}\,\E[\text{mass received at }\rho]\le\E[\text{mass sent from }\rho]\le
e^{t_0}\,\E[\text{mass received at }\rho].
\end{equation}
If with positive probability some vertex has an equivariantly defined property, then so does $\rho$:
some fixed vertex has it with positive probability, hence by invariance so does the representative of
its orbit, and $\nu$ charges every orbit. We use this without comment.

Appendix~\ref{app:tools} collects the tools used in the proofs: monotone paths
(Lemma~\ref{lem:descend}), finite modifications~\eqref{eq:finite-mod}, and the site, quasi-transitive
forms of~\cite[Lemmas~5.1 and~5.2 and Proposition~5.4]{Tim06} (Lemmas~\ref{lem:forest-degree},
\ref{lem:unbounded} and~\ref{lem:levels-exhaust}).

\subsection{No infinite light clusters at criticality}\label{sec:light}

\begin{theorem}[{Site, quasi-transitive form of~\cite[Theorem~4.3]{Tim06}}]\label{thm:light}
If $p_c=\ps(G)<1$, then $\Pp_{p_c}(\text{there is an infinite light cluster})=0$.
\end{theorem}

The proof uses only $p_c<1$; it does not use that $G$ is or is not vertex-transitive. It is
given in Appendix~\ref{app:light}. From an infinite light cluster at $p_c$, it grows, at a slightly
smaller parameter, a branching structure whose generations sit between successive lines of
height; the input is a bound on the number of exits of a light cluster through a line, uniform in the
position of the line (Lemma~\ref{lem:L2}).

\subsection{At most two bad heavy clusters}\label{sec:heavy}

In this subsection $0<p<1$, the configuration $\omega$ is Bernoulli($p$), and for a finite $S\subseteq V$,
$\omega^S$ denotes $\omega$ with every site of $S$ closed. An infinite cluster $C$ is \emph{good} if,
for some finite union $L$ of levels, $G[C\cap L]$ has an infinite component, and \emph{bad} otherwise.
Light clusters are bad, since a finite union of levels lies in some $\{h>c\}$; so good clusters are
heavy. Let $N_{\mathrm{good}}$, $N_{\mathrm{bad}}$ and $N_{\mathrm{heavy}}$ be the numbers of good
clusters, of bad heavy clusters and of heavy clusters; they are $\Gamma$-invariant by (H2). Since
$h(V)\subseteq A$ is countable (Lemma~\ref{lem:levels-exhaust}), there are countably many finite unions of
levels.

\begin{theorem}[{Site, quasi-transitive form of~\cite[Theorem~5.5]{Tim06}}]\label{thm:55s}
For every $p\in(0,1)$, $\Pp_p(\text{there are at least three bad heavy clusters})=0$.
\end{theorem}

The proof, in Appendix~\ref{app:heavy}, runs Tim\'ar's forest construction with \emph{candidates} in
place of his encounter points: finite connected sets of bounded size, contained in a bad cluster,
whose removal from that cluster leaves at least three heavy components. The members, a disjoint
family of candidates, yield an equivariant forest $\Phi$ whose expected degree exceeds the bound of
Lemma~\ref{lem:forest-degree}, while the exhaustion of the levels (Lemma~\ref{lem:levels-exhaust})
approximates $\Phi$ by forests with finite components, to which that bound applies.

\subsection{Proof of Theorem~\ref{thm:nonunimod}}\label{sec:assembly}

\begin{corollary}\label{cor:Nbad}
For every $p\in(0,1)$, $N_{\mathrm{bad}}$ is almost surely a constant in $\{0,1\}$, and
$N_{\mathrm{heavy}}$ is almost surely a constant in $\{0,1,\infty\}$.
\end{corollary}

\begin{proof}
Both counts are $\Gamma$-invariant, and $\Pp_p$ is $\Gamma$-ergodic~\cite[Proposition~7.3]{LP16}, so
they are almost surely constant; $N_{\mathrm{bad}}\le2$ by Theorem~\ref{thm:55s}. If
$N_{\mathrm{bad}}=2$, choose $R$ so that both bad heavy clusters meet $B=B(o,R)$ with positive
probability, and open $B$. The new clusters are the cluster of $B$ and the clusters of $\omega$ that do
not meet $B(o,R+1)$, which are unchanged; so at most one bad heavy cluster remains, and
by~\eqref{eq:finite-mod} $\Pp_p(N_{\mathrm{bad}}\le1)>0$, a contradiction. The same opening excludes a
finite value $k\ge2$ of $N_{\mathrm{heavy}}$, since the cluster of $B$ then absorbs two heavy clusters.
\end{proof}

\begin{corollary}[Two good clusters suffice]\label{cor:two-good}
If with positive probability there are two distinct good clusters, then there are a finite union $L$
of levels and an infinite component $H_L$ of $G[L]$ such that, with positive probability, site
percolation restricted to $H_L$ has at least two infinite clusters.
\end{corollary}

\begin{proof}
There are countably many choices of finite unions $L_1,L_2$ of levels and vertices $x_1,x_2$. Fix one
such that, with positive probability, $x_1,x_2$ lie in distinct clusters $C_1,C_2$ and the component
$I_j$ of $x_j$ in $G[C_j\cap L_j]$ is infinite for $j=1,2$. Fix a path $\pi$ from $x_1$ to $x_2$, let $L$ be
$L_1\cup L_2$ together with the levels met by $\pi$, and let $H_L$ be the component of $G[L]$ containing
$\pi$. Each $I_j$ is connected, lies in $L$ and contains $x_j\in\pi$, so $I_j\subseteq H_L$. The clusters
of the restricted configuration containing $I_1$ and $I_2$ are infinite, and distinct because they lie
in $C_1\ne C_2$.
\end{proof}

\begin{lemma}[Level components]\label{lem:level-components}
Let $L$ be a finite union of levels, $H_L$ an infinite component of $G[L]$, and $p\in(0,1)$, and suppose
that with positive probability Bernoulli($p$) site percolation on $H_L$ has at least two infinite
clusters. Then $\Aut(H_L)$ is quasi-transitive and unimodular, $H_L$ is nonamenable, the percolation on
$H_L$ has infinitely many infinite clusters almost surely, and $p>\ps(H_L)\ge\ps(G)$.
\end{lemma}

The proof, in Appendix~\ref{app:level-components}, shows that the automorphisms of $G$ that preserve
$H_L$ act on it quasi-transitively and unimodularly, and then applies Proposition~\ref{prop:BK} and the
site case of the theorem of Benjamini, Lyons, Peres and Schramm~\cite[Theorem~8.21]{LP16}.

\begin{corollary}[{Site, quasi-transitive form of~\cite[Corollary~5.6]{Tim06}}]\label{cor:56s}
Let $p\in(0,1)$. If $\Pp_p(N_{\mathrm{heavy}}=\infty)>0$, then almost surely $N_{\mathrm{heavy}}=\infty$,
$N_{\mathrm{bad}}\le1$ and $N_{\mathrm{good}}=\infty$, and there are a finite union $L$ of levels and an
infinite component $H_L$ of $G[L]$ on which site percolation has infinitely many infinite clusters
almost surely; $H_L$ is nonamenable, $\Aut(H_L)$ is quasi-transitive and unimodular, and
$p>\ps(H_L)$.
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:Nbad}, $N_{\mathrm{heavy}}=\infty$ and $N_{\mathrm{bad}}\le1$ almost surely, so
$N_{\mathrm{good}}=\infty$. Apply Corollary~\ref{cor:two-good} and Lemma~\ref{lem:level-components}.
\end{proof}

\begin{corollary}[{Site, quasi-transitive form of~\cite[Corollary~5.8]{Tim06}}]\label{cor:58s}
If for every finite union $L$ of levels every component of $G[L]$ is amenable, for instance finite,
then for every $p\in(0,1)$ almost surely $N_{\mathrm{heavy}}\in\{0,1\}$.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:56s} would give a nonamenable component, and Corollary~\ref{cor:Nbad} excludes
finite values at least $2$.
\end{proof}

\begin{corollary}[{Site, quasi-transitive form of~\cite[Corollary~5.7]{Tim06}}]\label{cor:57s}
If $p_c=\ps(G)<1$, then almost surely critical site percolation on $G$ does not have infinitely many
infinite clusters.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:basic}(a), $p_c\in(0,1)$. By Theorem~\ref{thm:light} there is almost surely no
infinite light cluster at $p_c$, so the infinite clusters are the heavy ones. If there were infinitely
many with positive probability, Corollary~\ref{cor:56s} would give $p_c>\ps(H_L)\ge p_c$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonunimod}]
As explained at the beginning of this section, $G$ has exponential growth, so by Steps 1--4 of
Section~\ref{sec:exponential} an infinite cluster at $p_c$ with positive probability would give
infinitely many almost surely, which Corollary~\ref{cor:57s} excludes.
\end{proof}

\begin{remark}[Comparison with~\cite{Tim06}]\label{rem:timar}
We were unable to verify four steps of Tim\'ar's argument as written, and the proof above
gives a complete argument that does not use them. We do not claim that the corresponding statements
fail. The four steps, described in Appendix~\ref{app:timar}, are: (a) the assertion
of~\cite[Lemma~5.3]{Tim06} that, when there are infinitely many heavy clusters, every heavy cluster
contains infinitely many encounter points, in place of which Theorem~\ref{thm:55s} and
Corollary~\ref{cor:Nbad} bound the number of bad heavy clusters and Corollary~\ref{cor:two-good} uses
two good clusters; (b) the uniform choice of parameters in the proof of~\cite[Theorem~4.3]{Tim06},
given here by Lemma~\ref{lem:L2}; (c) the choice, in the proof of~\cite[Corollary~5.6]{Tim06}, of a
union of levels that is connected, in place of which Corollary~\ref{cor:two-good} uses a component of
a union of levels; and (d) the tie-breaking in the construction of bags in the proof
of~\cite[Theorem~5.5]{Tim06}, in place of which Lemma~\ref{lem:B} uses one label for each marked
member.
The quasi-transitive extension of Tim\'ar's theorem for bond percolation is stated by Hutchcroft, who
notes that ``his proof easily extends to the quasi-transitive case''~\cite[p.~946]{Hut16}. The site
analogue of~\cite[Corollary~5.10]{Tim06}, that a heavy cluster meets every level in infinitely many
vertices, is not covered here: its proof uses~\cite[Theorem~5.5]{Tim06} in the case of exactly one bad
heavy cluster.
\end{remark}

\section{Further consequences}\label{sec:further}

This section collects consequences of Theorems~\ref{thm:main} and~\ref{thm:HH} and of their proofs.
Section~\ref{sec:continuity} proves that $\theta_x$ is continuous. Sections~\ref{sec:sharpness}
and~\ref{sec:openness} let the site probabilities depend on the orbit of the vertex under a group of
automorphisms: the proofs of the two theorems then run with local changes and show that the set of
percolating parameters is open, outside one nonunimodular class, and this includes mixed site--bond
percolation; the one input that needs a new proof is sharpness. Section~\ref{sec:pc-less-one} discusses the hypothesis $\ps<1$ and
periodic lattices. Nothing in this section is used in
Sections~\ref{sec:two-cluster}--\ref{sec:intermediate}. The proofs are given in
Appendix~\ref{app:further}.

\subsection{Continuity of the percolation probability}\label{sec:continuity}

Let $p_u(G)=\inf\{p:\Pp_p\text{-almost surely there is exactly one infinite cluster}\}$.

\begin{proposition}\label{prop:continuity}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph, consider Bernoulli site
percolation on $G$, and let $x$ be a vertex.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\theta_x$ is nondecreasing, and right-continuous on $[0,1)$.
\item $\theta_x$ is left-continuous at every $p\in(\ps(G),1]$.
\item $\theta_x=0$ on $[0,\ps(G))$.
\end{enumerate}
Hence $\theta_x$ is continuous on $[0,1]$ if and only if $\theta_x(\ps(G))=0$. In particular,
$\theta_x$ is continuous on all of $[0,1]$, including at $p_u(G)$, whenever $\ps(G)<1$ and $G$
satisfies \textup{(1)} or \textup{(2)} of Theorem~\ref{thm:main}, and whenever $G$ satisfies the
hypotheses of Theorem~\ref{thm:HH}.
\end{proposition}

By the equivalence in the proposition, $\theta_x$ is also continuous on $[0,1]$ under the hypotheses of
Theorem~\ref{thm:HH-disp} or Theorem~\ref{thm:Z2}, which give $\theta_x(\ps(G))=0$.
The hypothesis $\ps(G)<1$ is needed: on $\Z$, $\theta_x=0$ on $[0,1)$ and $\theta_x(1)=1$. The
proposition is the site form of~\cite[Exercise~7.33]{LP16}, and the proof is the standard one. For
amenable $G$, item~(b) also follows from uniqueness of the infinite cluster for every $p$
(Proposition~\ref{prop:BK}), by the argument of van den Berg and Keane~\cite{vdBK84}: the infinite
cluster at level $p$ then contains every infinite cluster at a lower level. The proof is in
Appendix~\ref{app:continuity}; item~(b) uses the merging theorem~\cite[Theorem~7.21]{LP16}.

By Dini's theorem, for the graphs listed in Proposition~\ref{prop:continuity},
$\Pp_p(|C_x|\ge n)\to\theta_x(p)$ uniformly in $p\in[0,1]$.

\subsection{Orbit-dependent parameters and sharpness}\label{sec:sharpness}

For the rest of this section, $G$ is infinite, connected and locally finite, with maximum degree
$D$, and $\Gamma\le\Aut(G)$ acts on $V$ with finitely many orbits $O_1,\dots,O_k$; in particular $G$
is quasi-transitive. For $x\in V$ let $i(x)$ be the index with $x\in O_{i(x)}$. We call $\Gamma$
\emph{unimodular} if $|\Gamma_xy|=|\Gamma_yx|$ whenever $x$ and $y$ lie in one $\Gamma$-orbit, where
$\Gamma_xy=\{\gamma y:\gamma\in\Gamma,\ \gamma x=x\}$. For $q=(q_1,\dots,q_k)\in[0,1]^k$, let $\Pp_q$ be
the product law on $\{0,1\}^V$ under which each $x$ is open with probability $q_{i(x)}$. It is
$\Gamma$-invariant, and $\Pp_{p\1}=\Pp_p$, where $\1=(1,\dots,1)$. In the \emph{monotone coupling},
$(U_x)_{x\in V}$ are independent and uniform on $[0,1]$, and $x$ is open at level $q$ if and only if
$U_x<q_{i(x)}$. We write $\theta_x(q)$, $\tau_q(x,y)$ and $C_x$ as before,
$\chi_x(q)=\E_q|C_x|=\sum_y\tau_q(x,y)$, $q_{\min}=\min_iq_i$ and $q_{\max}=\max_iq_i$, and $a\le b$ for
the coordinatewise order. Let
\[
\cP=\cP(G,\Gamma)=\bigl\{q\in(0,1)^k:\Pp_q(\text{there is an infinite cluster})>0\bigr\}.
\]
By the monotone coupling, $\cP$ is an up-set in $(0,1)^k$. If $\ps(G)<1$, its intersection with the
diagonal is $\{p\1:\ps<p<1\}$ or $\{p\1:\ps\le p<1\}$, and the first case occurs exactly when
$\theta_x(\ps)=0$ for every $x$. Openness of $\cP$ is therefore the orbit-dependent form of the
statement $\theta(p_c)=0$.

For a vertex $r$, a finite set $S\ni r$ and $c\in[0,1]^k$, put
\[
\varphi_c(r,S)=\sum_{y\in\partial S}c_{i(y)}\,\Pp_c\bigl(r\lr N(y)\text{ in }S\bigr),
\]
where $\{r\lr N(y)\text{ in }S\}$ is the event that an open path inside $S$ joins $r$ to a neighbour
of $y$; it requires $r$ to be open. Both factors are nondecreasing in $c$, $\varphi_c(r,S)$ is a
polynomial in $c$, and $\varphi_c(\gamma r,\gamma S)=\varphi_c(r,S)$ for $\gamma\in\Gamma$. Fix a set
$\cO$ of representatives of the $\Gamma$-orbits. The following lemma is the site form, with
orbit-dependent parameters, of the sharpness theorem of Duminil-Copin and Tassion~\cite{DT16}, and
follows their method.

\begin{lemma}[Sharpness for orbit-dependent parameters]\label{lem:DT}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \textup{(Finite criterion.)} Let $c\in[0,1]^k$. If every $r\in\cO$ has a finite set $S_r\ni r$
with $\varphi_c(r,S_r)<1/(2D)$, then $\sup_x\chi_x(c)\le2\max_{r\in\cO}|S_r|+1$.
\item \textup{(Lower bound.)} Let $a\le b$ in $[0,1]^k$ with $a_{\min}>0$ and
$\delta:=\min_i(b_i-a_i)>0$. If $\chi_x(a)=\infty$ for some $x$, then some $r\in\cO$ has
\[
\theta_r(b)\ge1-\exp\bigl(-\delta\min(a_{\min},1/(2D))\bigr)>0.
\]
\end{enumerate}
\end{lemma}

Part~(a) follows from the van den Berg--Kesten inequality and part~(b) from a differential inequality
for the probability that $r$ is joined to the sphere of radius $n+1$; see Appendix~\ref{app:sharpness}.

\begin{corollary}[Sharpness]\label{cor:sharpness}
Let $b\in[0,1]^k$ with $\Pp_b(\text{there is an infinite cluster})=0$. Then $\chi_x(a)<\infty$ for every
$x$ and every $a\le b-\delta\1$ with $\delta>0$ and $a_{\min}>0$. In particular $\E_p|C_x|<\infty$ for
every $x$ and every $p<\ps(G)$.
\end{corollary}

It follows from Lemma~\ref{lem:DT}(b); see Appendix~\ref{app:sharpness}. For $\Gamma=\Aut(G)$ and
homogeneous parameters this reproves the site sharpness
of~\cite[Theorem~2]{AV08} used in Sections~\ref{sec:exponential} and~\ref{sec:intermediate}.

\begin{corollary}[Infinite susceptibility on the boundary]\label{cor:chi}
Let $q\in(0,1)^k$. If $\chi_x(q)<\infty$ for some $x$, then $q+\eps\1\in(0,1)^k\setminus\cP$ for some
$\eps>0$. Consequently $\chi_x(q)=\infty$ for every $x$ and every $q\in(0,1)^k\setminus\cP$ in the
closure of $\cP$. In particular, if $\ps(G)<1$, then $\E_{p_c}|C_x|=\infty$ for every $x$, whether or
not $\theta_x(p_c)=0$.
\end{corollary}

The proof, in Appendix~\ref{app:sharpness}, shows that $\varphi_q(r,B(r,n))\to0$ as $n\to\infty$
when $\chi_r(q)<\infty$, and applies Lemma~\ref{lem:DT}(a) at $q+\eps\1$.

\subsection{Openness of the percolating set}\label{sec:openness}

\begin{theorem}\label{thm:open}
Let $G$ and $\Gamma$ be as in Section~\ref{sec:sharpness}, and suppose that one of the following
holds.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textup{(Polynomial scales.)} There are $d<\infty$ and radii $R_j\to\infty$ with
$V_-(R_j)\le R_j^d$.
\item \textup{(Exponential growth.)} $\gr(G)>1$, and $G$ is amenable or $\Gamma$ is unimodular.
\item \textup{(Return-probability decay.)} $\log V_+(r)=o(r)$, and $G$ satisfies \eqref{eq:HK} for
some $c>0$ and $\gamma\in(1/2,1]$.
\item $k=1$, and $G$ satisfies \textup{(1)} or \textup{(2)} of Theorem~\ref{thm:main} or the
hypotheses of Theorem~\ref{thm:HH}.
\end{enumerate}
Then $\cP(G,\Gamma)$ is an open subset of $(0,1)^k$. Equivalently, $\Pp_q(\text{there is an infinite
cluster})=0$ for every $q$ in the boundary of $\cP$ relative to $(0,1)^k$.
\end{theorem}

No hypothesis $\ps(G)<1$ is needed: if $\cP=\varnothing$ there is nothing to prove. For
$\Gamma=\Aut(G)$, the intersection of $\cP$ with the diagonal shows that cases (1)--(3) contain the
statement $\theta(p_c)=0$ of Theorem~\ref{thm:HH}, and of Theorem~\ref{thm:main} except its
nonunimodular subcase. For vertex-transitive $G$ that subcase is case (4); for the other graphs it is
Theorem~\ref{thm:nonunimod}, which Theorem~\ref{thm:open} does not extend to orbit-dependent
parameters (Remark~\ref{rem:scope}). The proof, in Appendix~\ref{app:openness},
reruns the proofs of Sections~\ref{sec:two-cluster}--\ref{sec:intermediate} at a vector parameter,
with Corollary~\ref{cor:sharpness} in place of the homogeneous sharpness.

\begin{corollary}[Curves of parameters]\label{cor:curves}
Under the hypotheses of Theorem~\ref{thm:open}, let $p:[0,1]\to(0,1)^k$ be continuous, and suppose
that $\{t:p(t)\in\cP\}\ne\varnothing$ and $t_c:=\inf\{t:p(t)\in\cP\}>0$. Then
$\Pp_{p(t_c)}(\text{there is an infinite cluster})=0$.
\end{corollary}

It follows from openness and the continuity of $p$; see Appendix~\ref{app:openness}. Continuity
cannot be replaced by monotonicity. On $\Z^2$, with $k=1$ and $p_c=\ps(\Z^2)\in(0,1)$
(Corollary~\ref{cor:lattices}), the nondecreasing curve equal to $p_c/2$ on $[0,1/2)$ and to
$(1+p_c)/2$ on $[1/2,1]$ has $t_c=1/2$, and it percolates at $p(t_c)$.

\begin{corollary}[Mixed site--bond percolation]\label{cor:mixed}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph. Open each vertex with
probability $s_O$, where $O$ is its $\Aut(G)$-orbit, and each edge with probability $b_E$, where $E$
is its $\Aut(G)$-orbit of edges, independently, with all parameters in $(0,1)$. The \emph{mixed
cluster} of $x$ is the set of vertices joined to $x$ by a path whose vertices, endpoints included,
and edges are all open. Suppose that $G$ satisfies \textup{(1)} of Theorem~\ref{thm:open}, or has
exponential growth and is amenable or has a unimodular automorphism group, or satisfies
$\log V_+(r)=o(r)$ and \eqref{eq:HK} for some $c>0$ and $\gamma\in(1/2,1]$. Then the set of parameter
vectors at which an infinite mixed cluster exists with positive probability is open in $(0,1)^K$,
where $K$ is the number of vertex orbits plus the number of edge orbits.

In particular, give every vertex the probability $s$ and every edge the probability $b$, and let
$b_c(s)=\inf\{b\in(0,1):\text{an infinite mixed cluster exists with positive probability at }(s,b)\}$,
with $\inf\varnothing=1$, and define $s_c(b)$ symmetrically. For every $s\in(0,1)$ with $b_c(s)<1$
there is almost surely no infinite mixed cluster at $(s,b_c(s))$, and for every $b\in(0,1)$ with
$0<s_c(b)<1$ there is none at $(s_c(b),b)$.
\end{corollary}

The proof, in Appendix~\ref{app:openness}, identifies mixed percolation on $G$ with site percolation
on the subdivision of $G$, transfers the hypotheses to the subdivision, and applies
Theorem~\ref{thm:open}.

\begin{remark}[What Theorem~\ref{thm:open} leaves open]\label{rem:scope}
Two classes remain outside Theorem~\ref{thm:open}.
\begin{itemize}
\item $G$ is nonamenable, $\Gamma$ is nonunimodular, and $k\ge2$. This is the orbit-dependent analogue
of Theorem~\ref{thm:nonunimod}. For homogeneous parameters the question is settled: the only boundary
point of $\cP$ on the diagonal is $\ps(G)\1$ when $\ps(G)<1$, and it is not in $\cP$ by
Theorem~\ref{thm:main}(2), since $G$ has exponential growth. We do not claim that $\cP$ is open
(Section~\ref{sec:nonunimodular}). The class contains mixed site--bond percolation on nonunimodular
transitive graphs such as the grandparent graph~\cite[Example~7.1 and Section~8.2]{LP16}: its
subdivision is nonamenable~\cite[Exercise~6.5]{LP16} and carries the nonunimodular group $\Aut(G)$
with $k\ge2$ orbits.
\item $G$ has intermediate growth and satisfies \eqref{eq:HK} for no $c>0$ and $\gamma\in(1/2,1]$, for
every $k$ including $k=1$. For homogeneous parameters, Theorems~\ref{thm:HH-disp} and~\ref{thm:Z2}
settle $\theta(p_c)=0$ on two subclasses, those that satisfy (i)--(iii) of Theorem~\ref{thm:HH-disp}
and those with a coordinate as in Theorem~\ref{thm:Z2}; we do not claim that $\cP$ is open there for
$k\ge2$. On the remaining graphs of intermediate growth $\theta(p_c)=0$ is open even for homogeneous
parameters (Section~\ref{sec:discussion}).
\end{itemize}
The faces of the cube, where some $q_i\in\{0,1\}$, are not treated: the proofs open and close sites
by finite energy.
\end{remark}

In its polynomial and intermediate cases, the proof of Theorem~\ref{thm:open} also uses the
following forms of Proposition~\ref{prop:two-cluster} and Lemma~\ref{lem:uniqueness} for
orbit-dependent parameters.

\begin{lemma}[Two-cluster bound for orbit-dependent parameters]\label{lem:two-cluster-orbit}
Suppose that $\log V_+(r)=o(r)$, and let $p_*\in(0,1)$. There is $C=C(G,\Gamma,p_*)$ such that
$\Pp_c(H_s(z))\le Cs^{-1/2}$ for all $z\in V$, $s\ge1$ and $c\in[p_*,1)^k$.
\end{lemma}

Its proof, in Appendix~\ref{app:openness}, adapts those of Lemma~\ref{lem:finite-AKN} and
Proposition~\ref{prop:two-cluster} to site-dependent probabilities.

\begin{lemma}[Uniqueness for orbit-dependent parameters]\label{lem:uniqueness-orbit}
Suppose that $\log V_+(r)=o(r)$, and let $c\in(0,1)^k$ with $\Pp_c(\text{there is an infinite
cluster})>0$. Then $\Pp_c$-almost surely there is exactly one infinite cluster.
\end{lemma}

Its proof is that of Lemma~\ref{lem:uniqueness}, with Lemma~\ref{lem:two-cluster-orbit} in place of
Proposition~\ref{prop:two-cluster}; see Appendix~\ref{app:openness}.

\subsection{The hypothesis \texorpdfstring{$\ps<1$}{p\_c<1}, and periodic lattices}\label{sec:pc-less-one}

Let $\pb(G)$ denote the critical point of Bernoulli bond percolation. The first assertion below is due
to Grimmett and Stacey; we record what it gives for Theorem~\ref{thm:main}.

\begin{corollary}[{\cite[p.~1791]{GS98}}]\label{cor:site-bond}
For every infinite, connected graph $G$ of bounded degree, $\ps(G)<1$ if and only if $\pb(G)<1$.
Hence Theorem~\ref{thm:main} holds with the hypothesis $\ps(G)<1$ replaced by $\pb(G)<1$. In
particular $\ps(G)<1$ for every quasi-transitive graph $G$ of superlinear volume growth, so
Theorem~\ref{thm:main} applies to every such graph that satisfies \textup{(1)} or \textup{(2)}.
\end{corollary}

The proof, in Appendix~\ref{app:pc-less-one}, combines the two inequalities between $\pb$ and $\ps$
of~\cite{GS98} with the theorem of~\cite{DGRSY20}.

\begin{corollary}[Periodic lattices]\label{cor:lattices}
Let $G$ be connected and locally finite, and let $\Z^d$, with $d\ge2$, act freely on $V$ by
automorphisms with finitely many vertex orbits. Then the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $0<\ps(G)<1$, and critical Bernoulli site percolation on $G$ has almost surely no infinite
cluster.
\item $\cP(G,\Z^d)$ is open in $(0,1)^k$, where $k$ is the number of $\Z^d$-orbits of vertices.
\item For mixed site--bond percolation with one parameter in $(0,1)$ for each $\Z^d$-orbit of vertices
and each $\Z^d$-orbit of edges, the set of parameter vectors at which an infinite mixed cluster exists
with positive probability is open.
\item $\theta_x$ is continuous on $[0,1]$ for every vertex $x$.
\end{enumerate}
\end{corollary}

This covers, for example, the square, triangular, honeycomb, kagome, cubic, face-centred cubic,
body-centred cubic, diamond and hexagonal close-packed lattices. For these graphs, part (a) removes
the hypothesis $\ps(G)<1$ from Corollary~\ref{cor:classes}(a). The proof, in
Appendix~\ref{app:pc-less-one}, proves $\ps(G)<1$ by comparison with bond percolation on $\Z^2$ as
in~\cite[proof of Theorem~7.15]{LP16}; the rest follows from Theorems~\ref{thm:main}(1)
and~\ref{thm:open}(1), Proposition~\ref{prop:continuity} and the subdivision of Corollary~\ref{cor:mixed}.

\section{Discussion and open problems}\label{sec:discussion}

Corollary~\ref{cor:classes} leaves one class of quasi-transitive graphs with $\ps<1$ open: graphs of
intermediate growth that satisfy (i)--(iii) of Theorem~\ref{thm:HH-disp} for no choice of the
constants and carry no coordinate as in Theorem~\ref{thm:Z2}. Remark~\ref{rem:scope} lists the
corresponding classes for orbit-dependent parameters. Nothing in this section is used above;
Conjecture~\ref{conj:interp} is a conjecture, and the other statements describe obstructions to
particular methods or the limits of our arguments.

\subsection{Intermediate growth and the finite interpolation}

For bond percolation the intermediate case is~\cite[Theorem~5.1]{OAIQT}. Assuming an infinite
critical cluster, its proof finds, at a slightly smaller parameter, two distinct clusters of size at
least $s$ at a small distance $d$, and a finite interpolation~\cite[Proposition~4.1]{OAIQT} moves
them along a path until they are adjacent, contradicting the two-cluster bound. Every other step
transfers to sites: the band of cluster sizes; the nearby large distinct clusters, resampling
$K\cup\partial K$, which affects at most $s^2+Ds^2+D^2s^3\ll s^4\le|B(z,r)|$ sites; the bound
$d\ge3$, since adjacent open sites share a cluster and $d=2$ is excluded by
Proposition~\ref{prop:two-cluster} at a common neighbour; the short connections
$\tau(u,v)\ge\theta^2/8$ for $d(u,v)<d$; and the enlargement of the finite graph. The missing
statement is the site form of~\cite[Proposition~4.1]{OAIQT}.

\begin{conjecture}[Site interpolation]\label{conj:interp}
For every $c,p_*>0$ and $D$ there is $C$ such that the following holds. Let $\mu$ be site
percolation with parameter $p\in[p_*,1-p_*]$ on a finite graph of maximum degree at most $D$. Let
$x_0,\dots,x_d$, with $d\ge3$, be a path such that $\mu(x_j\lr x_k)\ge c$ whenever $0\le j<k\le d$ and
$k-j<d$. Suppose that $C_{x_0}$ and $C_{x_d}$ are distinct and both have at least $s$ vertices with
probability $\delta>0$. Then some vertex $z$ within distance $1$ of the path satisfies
\[
-\log\mu(H_s(z))\le C\bigl(\log(1/\delta)+\lceil\log_2d\rceil+1\bigr).
\]
\end{conjecture}

Given Conjecture~\ref{conj:interp}, the proof of~\cite[Theorem~5.1]{OAIQT} runs for site percolation
with the changes listed above and one more: the final union over the at most $(D+1)(d+1)$ candidate
vertices $z$ costs $\log((D+1)(d+1))=o(\log s)$, and the finite graph is enlarged until the clusters
of the neighbours of all these vertices escape it with probability at most $s^{-1}$. So the
conclusion of Theorem~\ref{thm:main} would extend to every quasi-transitive graph of intermediate
growth with $\ps<1$, and hence to every quasi-transitive graph with $\ps<1$.

\emph{Why the bond interpolation does not transfer.} The bond interpolation exposes clusters along
the path, chooses for each a closed contact edge on its boundary, and opens the active contacts;
distinctness of the two output clusters rests on the observation that ``all original cluster
boundaries were closed, and the only newly opened edges join clusters within one of the two
same-side chains''~\cite[Section~4.3]{OAIQT}. For sites a contact is a closed vertex $f$ on the outer
boundary of an exposed cluster, and $f$ may be adjacent to exposed clusters of both sides; opening
such a \emph{mixed contact} joins the two sides. For example, take the path $x_0,\dots,x_4$ and a
vertex $f$ adjacent to $x_0,x_2,x_4$, with $x_0,x_2,x_4$ open, $x_1,x_3,f$ closed, $s=1$ and $d=4$. The
bases are $\{x_0\}$ and $\{x_4\}$, the cluster exposed at the midpoint is $\{x_2\}$, and its contact
$f$ has positive weight and is adjacent to both bases, so opening it merges all three clusters
whichever side $\{x_2\}$ is assigned to. This is an obstruction to the method, not a counterexample
to the conjecture. Restricting the weights to single-side contacts makes the normalizing constant
depend on the exposure, and closing the other neighbours of $f$ can cut an exposed base cluster.

\emph{Locating the first merging contact.} Open the active contacts in increasing order and stop
just before the first opening that connects the two base clusters. As in Lemma~\ref{lem:surgery},
the stopping contact $f$ is closed and adjacent to the current clusters of both bases, so $H_s(f)$
holds; every failure of distinctness becomes a two-cluster event. What remains is the location of
$f$. If $\mu(H_s(z))\le u$ for every $z$, and $Q$ is a law on pairs $(\eta,Z)$ with $\eta\in H_s(Z)$,
then for every probability $\nu$ on locations
\[
D(Q_\eta\,\|\,\mu)+\E_Q\,D(Q_{Z\mid\eta}\,\|\,\nu)\ge\log(1/u),
\]
by comparing $Q$ with the measure $\mu(\eta)\nu(z)\1\{\eta\in H_s(z)\}$ of total mass at most $u$.
With $u=Cs^{-1/2}$, and since in the setting of~\cite[Section~5]{OAIQT} the interpolation itself costs
$D(Q_\eta\|\mu)=o(\log s)$, a contradiction needs $\E_QD(Q_{Z\mid\eta}\|\nu)\le(\frac12-\eps)\log s$ for a fixed
$\nu$ and some $\eps>0$, for instance a location confined to a deterministic set of size $s^{1/2-2\eps}$; the
merging contact is confined only to the boundaries of clusters of size at least $s$, which allow a location
entropy of order $\log s$. Short separations are not the
problem: in the setting of~\cite[Section~5]{OAIQT}, where the pair is distinct and large with
probability at least of order $(\log s)^{-2}$, if $d\le\frac14\log_{2/p_c}s$ then the surgery of
Lemma~\ref{lem:surgery} along a geodesic costs $p^{-d}\le s^{1/4}$ and already contradicts
Proposition~\ref{prop:two-cluster}. The interpolation is
needed only for $d$ between a multiple of $\log s$ and the radius $r$ with $V_-(r)\approx s^4$, where
the surgery cost $p^{-r}$ is superpolynomial in $s$.

\emph{Status of the entropy accounting.} The remaining entropy accounting of~\cite[Section~4]{OAIQT}
must also transfer to a stopped site construction. We have examined it for a construction in which,
after each contact is chosen, the clusters of its open neighbours are exposed as well. We record the
outcome as statements; only the first is proved in this paper.
\begin{itemize}
\item \emph{The pivotal second moment holds for sites.} Theorem~\ref{thm:pivotal} in
Appendix~\ref{app:pivotal} is the site form of~\cite[Lemma~3.3]{OAIQT}: for the site lazy
depth-first search, $\E W\le1/4$ and $\E W^2\le(1+2q^{-(D-1)})/4$, so $\E[W(1+W)]$ is bounded by a
constant depending only on $D$ and a lower bound for $q$. This is the form in which~\cite[(30)]{OAIQT}
uses the bond bound.
\item \emph{The configuration entropy holds.} The bounds of~\cite[Section~4.4]{OAIQT} remain true when
the exposed sets depend on earlier contact choices, with $X=\sum_i\log^+A_i$ replaced by the sum over
contact steps of $\log^+$ of the total contact weight given the earlier choices.
\item \emph{The normalization needs a contact rule.} The contact weights of~\cite[Section~4.1]{OAIQT}
are no longer normalized once exposing the neighbours of a chosen contact reveals closed sites outside
the boundary of the exposed union. They are normalized again, with expected total weight $h$ and
second moment at most $3h$, if every queried site that has been revealed closed counts as a contact
(rule R1).
\item \emph{Parents without an anchor are open.} Under rule R1 the parent of a chosen contact can be
an earlier chosen contact, or an exposed cluster that contains no anchor of the interpolation. For such
contacts the admissibility and single-flip pivot step of~\cite[Section~4.3]{OAIQT}, by which opening
one contact makes it a queried actual open pivot, is not justified, and we have no replacement.
\end{itemize}
Closed midpoints and the site form of the terminal step have not been checked. These items concern
the accounting only; the location of the first merging contact, discussed above, is a separate
obstacle.

\emph{Return probabilities.} Hermon and Hutchcroft describe the obstacle at
$\gamma<1/2$ as analytic~\cite[Remark~5.5]{HH21}, so it applies equally to sites, and they note that
the optimal return-probability exponent of the first Grigorchuk group is
unknown~\cite[Remark~5.1]{HH21}. Simple random walk on it satisfies
$e^{-n^{1/2}}\lesssim p_{2n}(\mathrm{id},\mathrm{id})\lesssim e^{-n^{1/3}}$~\cite[Proposition~1.4]{Zhe24}, so
\eqref{eq:HK} fails for every $\gamma>1/2$ and Theorem~\ref{thm:HH} does not apply to this Cayley graph.
The displacement form, Theorem~\ref{thm:HH-disp}, needs $\gamma>1/3$ for every $\nu\ge1/2$, and the
known bounds do not decide whether it applies (Remark~\ref{rem:scope-HK}(d)). The first Grigorchuk
group is a torsion group, so Theorem~\ref{thm:Z2} does not apply to its Cayley graphs through the
group itself; its products with $\Z^2$ are covered by Corollary~\ref{cor:product}.

\subsection{Nonunimodular graphs: what Section~\ref{sec:nonunimod} does not give}\label{sec:nonunimodular}

Theorem~\ref{thm:nonunimod} settles the homogeneous case. Two related statements are not covered by
our argument. First, for every $p\in(0,1)$ it shows that there is at most one bad heavy cluster
(Corollary~\ref{cor:Nbad}), but not that there is none when there are infinitely many heavy clusters,
which is the content of~\cite[Theorem~5.5]{Tim06}; consequently the site analogue
of~\cite[Corollary~5.10]{Tim06}, that a heavy cluster meets every level in infinitely many vertices, is
not covered (Remark~\ref{rem:timar}). Second, for orbit-dependent parameters with $\Gamma$
nonunimodular and $k\ge2$, openness of $\cP(G,\Gamma)$ remains open (Remark~\ref{rem:scope}); we have
not checked whether the argument of Section~\ref{sec:nonunimod} runs at a boundary point of $\cP$ off
the diagonal.

\paragraph{Acknowledgment and AI assistance.}
Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, and searched for precedents.

\appendix

\section{Conventions and routine facts}\label{app:prelim}

This appendix contains two routine items deferred from Section~\ref{sec:prelim}: the reduction from
multigraphs to simple graphs, and the proof of Corollary~\ref{cor:classes}.

\subsection{Multigraphs}\label{app:multigraph}

\begin{remark}[Multigraphs]\label{rem:multigraph}
Site clusters depend only on the adjacency relation, so deleting loops and identifying parallel edges
changes neither the law of the clusters nor $\ps$, and preserves connectedness, local finiteness and
quasi-transitivity. (The subdivision used for bonds in~\cite[Section~2.1]{OAIQT} must not be used: it
adds random sites.) Vertex set, adjacency and metric are unchanged, so growth and polynomial scales
are, and the hypotheses of Theorem~\ref{thm:main} survive. The automorphism group of the multigraph
acts on $V$ through a quasi-transitive subgroup $\Gamma_1$ of $\Aut(G_s)$, where $G_s$ is the simple
graph, with the same sets $\Stab_xy$. So if it is nonunimodular, then so is $\Gamma_1$; then $G_s$ is
nonamenable by fact (ii) of Section~\ref{sec:growth}, hence has exponential growth by fact (i), and
Theorem~\ref{thm:main}(2) for $G_s$ gives the conclusion of Theorem~\ref{thm:nonunimod}.
\end{remark}

\subsection{Proof of Corollary~\ref{cor:classes}}\label{sec:cor-proof}

For a group $\Lambda$ with finite generating set $\Sigma$, let $|g|_\Sigma$ be the word length and
$\beta_\Sigma(n)=|\{g:|g|_\Sigma\le n\}|$.

\begin{lemma}\label{lem:action-growth}
Let a group $\Lambda$ with finite generating set $\Sigma$ act on $G$ by automorphisms with finitely
many vertex orbits and finite vertex stabilizers. Then there is $L<\infty$ such that
$|B(x,r)|\le L\,\beta_\Sigma(Lr)$ for every vertex $x$ and every $r\ge0$.
\end{lemma}

\begin{proof}
Let $F$ be a finite set of orbit representatives; since $|B(gx,r)|=|B(x,r)|$, it suffices to take
$x\in F$. Put $S=\{g\in\Lambda:gF\cap N[F]\ne\varnothing\}$, where $N[F]=\bigcup_{y\in F}N[y]$. For
$y\in F$ and $w\in N[F]$, the set $\{g:gy=w\}$ is empty or a coset of the finite stabilizer of $y$, so
$S$ is finite; let $L_0=\max_{g\in S}|g|_\Sigma$. Let $x=v_0,v_1,\dots,v_r$ be a path and write
$v_i=g_ix_i$ with $x_i\in F$ and $g_0$ the identity. Since $v_{i+1}\sim v_i$, the vertex
$g_i^{-1}v_{i+1}=g_i^{-1}g_{i+1}x_{i+1}$ is a neighbour of $x_i$, so $g_i^{-1}g_{i+1}\in S$. Hence
$|g_r|_\Sigma\le L_0r$, and $B(x,r)\subseteq\{gy:y\in F,\ |g|_\Sigma\le L_0r\}$. Take
$L=\max(|F|,L_0)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:classes}]
(a) A finitely generated, virtually nilpotent group satisfies $\beta_\Sigma(n)\le Cn^{d}$ for some
$C,d$~\cite{Wol68}; see~\cite[proof of Theorem~7.18]{LP16}. By Lemma~\ref{lem:action-growth},
$V_-(R)\le V_+(R)\le LC(LR)^{d}\le R^{d+1}$ for all large $R$, which is case (1) of
Theorem~\ref{thm:main}. For $\Lambda=\Z^d$ with its standard generators, $\beta_\Sigma(n)\le(2n+1)^d$
directly. The translation lattice of each listed crystal lattice is a copy of $\Z^3$ acting freely
with finitely many vertex orbits, and a group acts on its Cayley graph freely and transitively.
(b) This is case (2) of Theorem~\ref{thm:main}. Nonamenable graphs have exponential growth by (i)
above, graphs with a nonunimodular automorphism group are nonamenable by (ii), and the lamplighter
group $\Z_2\wr\Z$ has exponential growth~\cite[Section~3.4]{LP16}.
(c) This is Theorem~\ref{thm:HH}.
(d) This is Theorem~\ref{thm:HH-disp}; the included graphs are those of Corollary~\ref{cor:VC}.
(e) This is Theorem~\ref{thm:Z2}, and the products are Corollary~\ref{cor:product}, whose proof shows
$\ps(H\square\Z^2)<1$.
For the final assertion, if $\gr(G)>1$, case (2) applies. If $\gr(G)=1$, either case (1) applies or
$G$ has intermediate growth, and in the latter case Theorem~\ref{thm:HH-disp} applies when (i)--(iii)
hold for some choice of the constants, and Theorem~\ref{thm:Z2} applies when $G$ carries a group action
and coordinate that satisfy its hypotheses.
\end{proof}

\section{The finite-volume two-cluster bound}\label{app:two-cluster}

This appendix proves Lemma~\ref{lem:finite-AKN}; $\Pp^F_p$ and $H^F_s(z)$ are as in
Section~\ref{sec:two-cluster}.

\begin{lemma}[Finite-volume two-cluster bound]\label{lem:finite-AKN}
Let $F$ be a finite graph with maximum degree at most $D$, and let $p_*\in(0,1)$. There is an
absolute constant $C_3$ such that for all $s\ge1$ and $p\in[p_*,1)$,
\[
\sum_{z\in V(F)}\Pp^F_p\bigl(H^F_s(z)\bigr)\le C_2\,|V(F)|\,s^{-1/2},\qquad
C_2=(1-e^{-1})^{-2}\bigl((D+1)C_3p_*^{-1/2}+1\bigr).
\]
\end{lemma}

\begin{proof}
Write $q=1-p$. Independently of the sites, mark each vertex with probability $1-e^{-h}$, where
$0<h\le1$; a cluster is \emph{marked} if it contains a marked vertex. For $z\in V(F)$, let $\cK_z$
be the set of clusters $K$ with $z\in K\cup\partial K$, let $N_z$ be the number of marked clusters in
$\cK_z$, and let $I_z$ be the indicator that some cluster of the percolation on $F-z$ that is
adjacent to $z$ is marked. Then $I_z$ depends neither on the state nor on the mark of $z$. Let
$T_z=\{z\text{ closed},\ N_z\ge2\}$.

\emph{The flip inequality.} If $z$ is closed, then $\cK_z$ is the set of clusters of $F-z$ adjacent
to $z$, so $I_z=\1\{N_z\ge1\}$ and $\1_{T_z}\le N_z-I_z$. (Here $N_z$ may exceed $2$, so this is an
inequality.) If $z$ is open, every open neighbour of $z$ lies in $C_z$, so $\cK_z=\{C_z\}$; moreover
$C_z$ is $\{z\}$ together with the clusters of $F-z$ adjacent to $z$, so
$N_z=\max(I_z,\1\{z\text{ marked}\})$ and $0\le N_z-I_z\le\1\{z\text{ marked}\}$. Since $I_z$ is
independent of the state of $z$, $\E[I_z\1\{z\text{ closed}\}]=(q/p)\E[I_z\1\{z\text{ open}\}]$.
Combining,
\[
\Pp(T_z)\le\E[N_z\1\{z\text{ closed}\}]-\tfrac qp\,\E[N_z\1\{z\text{ open}\}]+q(1-e^{-h}).
\]
A closed vertex lies in $K\cup\partial K$ exactly when it lies in $\partial K$, so
$\sum_zN_z\1\{z\text{ closed}\}=\sum_{K\text{ marked}}|\partial K|$; similarly
$\sum_zN_z\1\{z\text{ open}\}=\sum_{K\text{ marked}}|K|$. Summing over $z$ and using
$q(1-e^{-h})\le h$,
\begin{equation}\label{eq:AKN-sum}
\sum_{z\in V(F)}\Pp(T_z)\le\E\sum_{K\text{ marked}}\Bigl(|\partial K|-\frac qp|K|\Bigr)+h|V(F)|.
\end{equation}

\emph{Exploration.} For a vertex $v$, explore $C_v$: query $v$, and then query, once each, every
unqueried vertex adjacent to the open set found so far, until none is left. If $v$ is open, the
queried set is $C_v\cup\partial C_v$, and the number of queries is
$T=|C_v|+|\partial C_v|\le(D+1)|C_v|$. The answers are fresh Bernoulli$(p)$ bits; after stopping,
extend them by independent auxiliary bits, and let $Z_j$ be their centred partial sums, a martingale.
Then $Z_T=|C_v|-pT=-p\bigl(|\partial C_v|-\tfrac qp|C_v|\bigr)$. Writing the cluster sum as a vertex
sum and averaging over the marks, for which $\Pp(C_v\text{ marked}\mid\text{sites})=1-e^{-h|C_v|}$,
\[
\E\sum_{K\text{ marked}}\Bigl(|\partial K|-\frac qp|K|\Bigr)
\le\frac1p\sum_v\E\Bigl[\1\{v\text{ open}\}\,|Z_T|\,\frac{1-e^{-h|C_v|}}{|C_v|}\Bigr]
\le\frac{D+1}p\sum_v\E\Bigl[\frac{|Z_T|}{T}\min(hT,1)\Bigr],
\]
using $(1-e^{-hm})/m\le\min(h,1/m)$ and $m=|C_v|\ge T/(D+1)$. Doob's $L^2$ maximal inequality gives
$\E\max_{j\le N}|Z_j|\le2(pqN)^{1/2}$. Splitting according to $2^k\le T<2^{k+1}$,
\[
\E\Bigl[\frac{|Z_T|}{T}\min(hT,1)\Bigr]\le\sum_{k\ge0}2^{-k}\min(2^{k+1}h,1)\cdot2(pq\,2^{k+1})^{1/2}
\le C_3(pq)^{1/2}h^{1/2},
\]
since the sum, split where $2^kh$ first exceeds $1$, consists of two geometric pieces of order
$h^{1/2}$.

\emph{Conclusion.} On $H^F_s(z)$, conditionally on the sites, the two large clusters are both marked
with probability at least $(1-e^{-hs})^2$, and then $T_z$ occurs. Take $h=1/s$. By
\eqref{eq:AKN-sum} and the exploration bound,
\[
(1-e^{-1})^2\sum_z\Pp(H^F_s(z))\le\sum_z\Pp(T_z)\le\Bigl((D+1)C_3\bigl(\tfrac qp\bigr)^{1/2}s^{-1/2}
+s^{-1}\Bigr)|V(F)|,
\]
and $(q/p)^{1/2}\le p_*^{-1/2}$, $s^{-1}\le s^{-1/2}$.
\end{proof}

\section{Proofs for Section~\ref{sec:polynomial}}\label{app:polynomial}

\subsection{Proof of Lemma~\ref{lem:failure}}\label{app:failure}

\begin{proof}[Proof of Lemma~\ref{lem:failure}]
If $A=\varnothing$ the event is empty. If $o\in A$, then $\{o\lr A\}=\{o\text{ open}\}$, and
$o\lr T$ implies that $o$ is open. Since $a=o$ is allowed in the hypothesis,
$\Pp(o\lr T)\ge1-b$, so
\[
\Pp(o\text{ open},\ o\nlr T)=\Pp(o\text{ open})-\Pp(o\lr T)\le\Pp(o\text{ open})-(1-b)\le b\,\Pp(o\text{
open}),
\]
because $(1-b)(1-\Pp(o\text{ open}))\ge0$. Assume now that $o\notin A$.

Let $V_n$ be finite vertex sets with $V_n\uparrow V(\Gamma)$ and $o\in V_n$, and put
$\Gamma_n=\Gamma[V_n]$ and $T_n=T\cap V_n$. We use the incidence hypergraph $\mathcal H_n$ of
$\Gamma_n$, as in~\cite[proof of Corollary~2.3]{OAIZ3}; the construction is
from~\cite[``One inequality for both models'']{Site26}. Its nodes are $x^*$ for $x\in V_n$ and $c_e$
for $e\in E(\Gamma_n)$; for each $x\in V_n$ there is a hyperedge $h_x=\{x^*\}\cup\{c_e:e\ni x\}$,
open if and only if $x$ is open. The node $x^*$ lies only in $h_x$, and $c_e$ lies only in $h_u$ and
$h_v$, where $e=uv$. So for distinct $x,z$, $x^*\lr z^*$ in $\mathcal H_n$ if and only if there is
an open site path from $x$ to $z$ in $\Gamma_n$, while $x^*\lr x^*$ always holds.

Let $A'\subseteq A\cap V_n$ be finite and nonempty. Since $o\notin A'$, the event $\{o^*\lr A'^*\}$
forces $h_o$ to be open, and on it the connections of $o^*$ to starred nodes coincide with the site
connections of $o$, including the connection of $o$ to itself when $o\in T_n$. Hence
\[
\{o\lr A'\}_{\Gamma_n}=\{o^*\lr A'^*\}_{\mathcal H_n},\qquad
\{o\lr A',\,o\lr T_n\}_{\Gamma_n}=\{o^*\lr A'^*,\,o^*\lr T_n^*\}_{\mathcal H_n},
\]
and $\Pp_{\mathcal H_n}(a^*\lr T_n^*)\ge\Pp_{\Gamma_n}(a\lr T_n)$ for every $a$.
The joint connection comparison~\cite[Proposition~2.1]{OAIZ3}, which holds on finite hypergraphs
with arbitrary hyperedge probabilities in $[0,1]$ and nonempty $A'^*$, therefore gives
\[
\Pp_{\Gamma_n}(o\lr A',\ o\lr T_n)\ge\Pp_{\Gamma_n}(o\lr A')\min_{a\in A'}\Pp_{\Gamma_n}(a\lr T_n).
\]
As $n\to\infty$, every connection has a finite witness, so the three site events increase to their
versions in $\Gamma$, and the minimum over the finite set $A'$ converges. This gives
$\Pp(o\lr A',\ o\lr T)\ge(1-b)\Pp(o\lr A')$. Letting $A'\uparrow A$, both events increase, so
$\Pp(o\lr A,\ o\lr T)\ge(1-b)\Pp(o\lr A)$. Subtracting this from $\Pp(o\lr A)$ proves the lemma.
\end{proof}

\subsection{The corridor construction for sites}\label{app:corridors}

We now carry out Step~5 of the proof of Theorem~\ref{thm:structured}, as outlined in
Section~\ref{sec:corridors}. Throughout this subsection the hypotheses of
Proposition~\ref{prop:moves} hold. (Section~\ref{sec:Z2} runs the same construction under the
hypotheses of Proposition~\ref{prop:moves-Z2}, which give the conclusion of
Proposition~\ref{prop:moves}; Remark~\ref{rem:interface} lists what the construction uses.)

\paragraph{Layout.} We use the deterministic layout of~\cite[Section~9.1]{OAIQT}, with corridors
regarded as vertex sets. Fix $C=100$, $\mu=1/4$, $B=2C+10$ and $H=3B$, and integers
$J>10(H/\mu+C)$ and $L>10(J+B)$; put $T=L+\frac12$. For a site $v=(a,b)$ of the oriented lattice
$\N_0^2$, let $c_v=((a+b)T,(a-b)\mu T)$. Its children are $(a+1,b)$ and $(a,b+1)$, displaced from $v$
by $(T,\sigma\mu T)$ with $\sigma=1$ and $\sigma=-1$ respectively. All regions below are sets of
vertices of $G$ defined through the coordinates $(t,z)=\Phi\pi$, relative to the indicated centre.
Let
\[
Q_v=\bigl\{|t-c_v^{(1)}|\le J,\ |z-c_v^{(2)}|\le\mu J+H\bigr\},
\]
and for a parent--child pair $v,x$ of sign $\sigma$, let the corridor $D_{vx}$ be the union of $Q_v$,
$Q_x$ and the tube
$\bigl\{0\le t-c_v^{(1)}\le T,\ |z-c_v^{(2)}-\sigma\mu(t-c_v^{(1)})|\le H\bigr\}$.

\begin{lemma}[{\cite[Lemma~9.1]{OAIQT}}, vertex statements]\label{lem:corridors}
Distinct sets $Q_v$ are disjoint. Corridors with no common endpoint are disjoint; corridors sharing
an endpoint $v$ meet only in $Q_v$; and a corridor misses $Q_w$ for every $w$ that is not one of its
endpoints.
\end{lemma}

\paragraph{Prospective graphs.} Fix a vertex $o$ with $\pi(o)=0$. For a finite or countable family
$\cD$ of vertex sets, let $\Gamma(\cD)$ be the graph with vertex set $\bigcup\cD\cup\{*\}$ whose edges
are the edges of $G[D]$ for $D\in\cD$, together with an edge from a synthetic source $*$ to each
vertex of $B(o,m)$, where $m$ is fixed below. The source is deterministically open. (In~\cite{OAIQT}
the domains are edge sets; here each vertex domain contributes its induced edges.)

\paragraph{Parameters.} We make the choices of~\cite[Section~9.2]{OAIQT}, in this order:
\begin{itemize}
\item $\eps>0$ with $\sum_{l\ge1}4^l\eps^{l/4}<1$; $\delta=\eps/4$; $\kappa=\eps\delta/(8(L+1))$;
$\lambda=\kappa/4$; $K=\log(4/\kappa)$;
\item $e>0$ with $(L+3)e<1/100$, and $0<\eta_0\le\kappa\lambda/(4(K+1))$;
\item the integer $m$ given by Proposition~\ref{prop:moves} with $(e,\eta_0)$;
\item integers $k>V_+(4m+2)\bigl\lceil K/(p_c/2)^{m+1+V_+(m)}\bigr\rceil$ and
$R>m+4(1-p_c)^{-Dk}/\kappa$;
\item $\rho>0$ with $(R+m+1)\rho<e/10$;
\item $\Phi$ and $p'\in[p_c/2,p_c)$ given by Proposition~\ref{prop:moves} with $\rho_0=\rho$.
\end{itemize}
In particular $m$ is fixed before $k$, $R$ and $\rho$, and these before $\Phi$ and $p'$.

\paragraph{Relay regions.} Let $M_v=\{0\le t-c_v^{(1)}\le\rho,\ |z-c_v^{(2)}|\le B\}$. In a corridor
$v,x$ of sign $\sigma$, put $B_0=M_v$, $B_{L+1}=M_x$, and for $1\le i\le L$
\[
B_i=\bigl\{|t-c_v^{(1)}-i|\le(i+1)e,\ |z-c_v^{(2)}-\sigma\mu i|\le b_i\bigr\},\qquad
b_i=\max(2,B-i/2).
\]
The estimates of~\cite[Section~9.2]{OAIQT} that follow these definitions are coordinate arithmetic
and hold verbatim. For $0\le i\le L$ they show:
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=2.6em]
\item\label{R1} the collar $\cC_i=\{y\in V:d(y,B_i)\le R\}$ is contained in $D_{vx}$;
\item\label{R2} for every $y\in\cC_i$, one of the two moves $E_{\pm1}(y)$ reaches $B_{i+1}$ by paths
inside $D_{vx}$; since a prefix of a site-open path is site-open, Proposition~\ref{prop:moves} gives
$\Pp_{p'}(B(y,m)\lr B_{i+1}\text{ in }G[D_{vx}])\ge1-\eta_0$.
\end{enumerate}

\paragraph{Fresh-collar transfer.} The next estimate adapts Kozma and Nitzan's
Lemma~10~\cite[Section~4]{KN24} as in~\cite[Proposition~9.2]{OAIQT}. The main change is that the exterior contacts are
sites whose states are part of the exterior exploration, so the seed trials must start strictly
inside them.

\begin{proposition}[Site fresh-collar transfer]\label{prop:transfer}
Let $\hat\Gamma$ be a countable graph whose edges are edges of $G$, together with edges from a
source $*$ to finitely many vertices, the wired vertices. Its sites are independent; $*$ is open,
and the other sites have arbitrary probabilities except as specified. Let $T_*$ and $B_*$ be vertex
sets, and let $D_*$ be a vertex set containing the collar $\cC=\{x\in V:d(x,B_*)\le R\}$, such that
$\hat\Gamma$ contains every edge of $G[D_*]$ and the sites of $D_*$ are independent with parameter
$p'$. Suppose that every $y\in\cC$ satisfies
$\Pp_{p'}(B(y,m)\lr T_*\text{ in }G[D_*])\ge1-\eta_0$, and that the wired vertices lie outside
$\cC$. Then, for connections in $\hat\Gamma$,
\[
\Pp(*\lr B_*,\ *\nlr T_*)\le\kappa.
\]
\end{proposition}

\begin{proof}
Let $\ell(x)=d(x,B_*)$ for $x\in V$, the \emph{level} of $x$; the level of $*$ is taken to exceed
$R$. Along an edge of $G$ the level changes by at most one.

\emph{A shell with enough contacts.} For $m+1\le j\le R$, let $X_j$ be the set of level-$j$ vertices
joined to $*$ by a site-open path that uses only $*$ and vertices of level at least $j$. Since the
wired vertices have level greater than $R$, $X_j$ is measurable with respect to
$\cF_{\ge j}=\sigma(\text{sites of level}\ge j)$, and $X_j$ consists of open sites. A path from $*$ to
$B_*$ has a first vertex of level at most $j$; that vertex has level exactly $j$ and lies in $X_j$.
So hitting $B_*$ forces $X_j\ne\varnothing$. On $\{1\le|X_j|<k\}$, consider the event that every
level-$(j-1)$ neighbour of $X_j$ is closed. These are at most $Dk$ sites, all in $\cC\subseteq D_*$
and independent of $\cF_{\ge j}$, so this event has conditional probability at least
$(1-p')^{Dk}\ge(1-p_c)^{Dk}$. On it the minimum level reached by the cluster of $*$ is exactly $j$:
a first visit to a level at most $j-1$ would be a closed level-$(j-1)$ neighbour of a vertex of
$X_j$. These events are therefore disjoint in $j$, and there is a deterministic $j$ with
\begin{equation}\label{eq:few-contacts}
\Pp(1\le|X_j|<k)\le\frac{(1-p_c)^{-Dk}}{R-m}<\frac\kappa4.
\end{equation}

\emph{A relay set.} For every level-$j$ vertex $v$, fix an inward geodesic
$v=u_0,u_1,\dots,u_{m+1}=y_v$ with $\ell(u_i)=j-i$, and let
$\mathrm{Tr}_v=\{u_1,\dots,u_{m+1}\}\cup B(y_v,m)$. Every site of $\mathrm{Tr}_v$ has level between
$j-2m-1$ and $j-1$, so $\mathrm{Tr}_v\subseteq\cC\subseteq D_*$. Moreover
$|\mathrm{Tr}_v|\le m+1+V_+(m)$ and $\mathrm{Tr}_v\subseteq B(v,2m+1)$. Let
$W_v=\{\text{all sites of }\mathrm{Tr}_v\text{ are open}\}$, so that
$s_v:=\Pp(W_v)\ge s_0:=(p_c/2)^{m+1+V_+(m)}$. Let $\xi$ be the configuration on the union of all the
sets $\mathrm{Tr}_v$; it is independent of $\cF_{\ge j}$. Put
$g_v(\xi)=\Pp(B(y_v,m)\lr T_*\mid\xi)$, integrating over all other sites, including those that
generate $\cF_{\ge j}$. This function is increasing in $\xi$, and $\E g_v\ge1-\eta_0$ because
$\hat\Gamma$ contains $G[D_*]$ and the sites of $D_*$ are independent with parameter $p'$. Harris's
inequality gives $\E[\1_{W_v}(1-g_v)]\le s_v\eta_0$, so by Markov's inequality
\begin{equation}\label{eq:good-trial}
\Pp(W_v,\ g_v<1-\lambda)\le s_v\eta_0/\lambda.
\end{equation}
Let $A(\xi)=\{y_v:\ell(v)=j,\ W_v\text{ occurs},\ g_v(\xi)\ge1-\lambda\}$. Given $\xi$, each
$y_v\in A(\xi)$ is open and joined by open sites to all of the connected set $B(y_v,m)$, so
$\Pp(y_v\lr T_*\mid\xi)\ge g_v(\xi)\ge1-\lambda$. The conditional law given $\xi$ is a product law
on the remaining sites, and $A(\xi)$ is fixed. Lemma~\ref{lem:failure}, with $o=*\notin A(\xi)$,
gives
\[
\Pp(*\lr A(\xi),\ *\nlr T_*\mid\xi)\le\lambda.
\]
(The bond proof uses the level-$j$ vertex $v$ itself as the relay. For sites the state of $v$ is an
exterior bit, measurable with respect to $\cF_{\ge j}$ and not part of $\xi$, so the relay is $y_v$.)

\emph{Reaching a relay.} Fix an enumeration of the vertices. If $|X_j|\ge k$, select greedily, using
$\cF_{\ge j}$ only, vertices of $X_j$ at pairwise distances greater than $4m+2$, until $\sum s_v$
first reaches $[K,K+1)$. Each selection excludes at most $V_+(4m+2)$ candidates and $s_v\ge s_0$, so
the choice of $k$ makes this possible. The selected sets $\mathrm{Tr}_v$ are pairwise disjoint,
since $\mathrm{Tr}_v\subseteq B(v,2m+1)$. Conditionally on $\cF_{\ge j}$, the probability that no
selected $W_v$ occurs is at most $\prod(1-s_v)\le e^{-K}=\kappa/4$. By~\eqref{eq:good-trial}, the
probability that some selected $v$ has $W_v$ and $g_v<1-\lambda$ is at most
$(K+1)\eta_0/\lambda\le\kappa/4$. Otherwise some selected $v\in X_j$ has $W_v$ and
$g_v\ge1-\lambda$; then $*\lr v$, $v\sim u_1$ and $\mathrm{Tr}_v$ is open, so $*\lr y_v\in A(\xi)$.
Together with~\eqref{eq:few-contacts},
\[
\Pp(*\lr B_*,\ *\nlr A(\xi))\le\frac{3\kappa}4,\qquad\text{so}\qquad
\Pp(*\lr B_*,\ *\nlr T_*)\le\frac{3\kappa}4+\lambda=\kappa.\qedhere
\]
\end{proof}

\paragraph{Exploration.} The adaptive exploration of~\cite[Proposition~9.3]{OAIQT}, which develops
the stored-prediction argument of Kozma and Nitzan~\cite[proof of Theorem~6]{KN24}, transfers with
vertex domains in place of edge domains.

\begin{proposition}[Site exploration]\label{prop:exploration}
With the choices above, site percolation at $p'$ has an infinite cluster with positive probability.
\end{proposition}

\begin{proof}
We follow the proof of~\cite[Proposition~9.3]{OAIQT} and justify each change.

\emph{Setup.} Wire $*$ to $B(o,m)$. Since edge increments are at most $\rho$, the coordinates of
$B(o,m)$ lie within $m\rho<e/10$ of $(0,0)$, so $B(o,m)\subseteq Q_0$. A \emph{revealed history} is
a family of vertex domains, namely $Q_0$ and incoming corridors $D_{wv}$, together with the actual
$p'$-states of their sites. A prospective graph $\Gamma(\cD)$ adds one more domain, whose unrevealed
sites keep their conditional product law. Unlike in the bond proof, $*$ need not reach $M_0$, because
$o$ may be closed. This is never used: the root only stores predictions, and the conclusion uses
the events $A_v$ of good non-root sites, each of which is an actual site-open path from $*$.

\emph{Initialization.} At the root, the two moves from $o$ reach the corresponding regions $B_1$
with probability at least $1-\eta_0$, and a site-open path starting at a vertex of $B(o,m)$ joins
$*$ to its endpoint. From $B_1$ on, the wired vertices lie outside the input collars, by time
separation and the choice of $\rho$. Proposition~\ref{prop:transfer} applies at each relay of a
child corridor, so $*$ misses the child mark with probability at most $\eta_0+L\kappa$. Reveal $Q_0$
and condition on the $Q_0$-measurable event that both predictions for reaching the child marks are
at least $1-\delta$. By Markov's inequality this event has probability at least
$1-2(\eta_0+L\kappa)/\delta>0$. Declare the root good and store the two predictions.

\emph{Test of a site $v$ with parent $w$.} Sites are processed by increasing layer $a+b$, in a fixed
order within each layer; a non-root site is tested if it has a good parent, and one such parent $w$
is chosen deterministically. Let $I$ be the revealed history before the test. By
Lemma~\ref{lem:corridors}, two facts hold. First, $D_{wv}$ meets the revealed vertex set only in
$Q_w$, which was known when $w$ became good. Second, each outgoing corridor $D_{vx}$ misses the
revealed set: earlier tests reveal only their own incoming corridors, and all sites of the preceding
layer are processed first.

The first fact preserves the prediction
$\Pp(*\lr M_v\text{ in }\Gamma(F_w\cup\{D_{wv}\})\mid F_w)\ge1-\delta$ stored when $w$ became good,
where $F_w$ is the history at that time: given $I$, the sites of $D_{wv}\setminus Q_w$ are still
independent with parameter $p'$, and $\Gamma(I\cup\{D_{wv}\})$ contains $\Gamma(F_w\cup\{D_{wv}\})$,
with fixed states on the extra vertices, so open paths can only be added and
\begin{equation}\label{eq:stored}
\Pp(A_v\mid I)\ge1-\delta,\qquad A_v=\{*\lr M_v\text{ in }\Gamma(I\cup\{D_{wv}\})\}.
\end{equation}
By the second fact, in $\Gamma(I\cup\{D_{wv},D_{vx}\})$ every site of $D_{vx}$, including those of
$Q_v=D_{wv}\cap D_{vx}$, is independent with parameter $p'$ given $I$, and the graph contains
$G[D_{vx}]$. Apply Proposition~\ref{prop:transfer} to the $L+1$ consecutive relays $(B_i,B_{i+1})$,
$0\le i\le L$, with $D_*=D_{vx}$, $B_*=B_i$ and $T_*=B_{i+1}$. The other sites have their
conditional laws, fixed for revealed sites and independent with parameter $p'$ on
$D_{wv}\setminus(Q_w\cup Q_v)$; the move hypothesis holds by~\ref{R2}, because the move paths lie in
$G[D_{vx}]$; and the wired vertices lie outside the input collars by time separation. A hit of
$M_v$ followed by a miss of $M_x$ entails a hit followed by a miss at some consecutive pair, so
\[
\Pp(A_v,\ *\nlr M_x\text{ in }\Gamma(I\cup\{D_{wv},D_{vx}\})\mid I)\le(L+1)\kappa.
\]
Now reveal $D_{wv}$ and call the enlarged history $F$. Put
$q_x(F)=\Pp(*\lr M_x\text{ in }\Gamma(F\cup\{D_{vx}\})\mid F)$, and declare $v$ good if $A_v$ holds and
$q_x(F)\ge1-\delta$ for both children $x$; otherwise $v$ fails. Since $A_v$ is $F$-measurable,
$\E[\1_{A_v}(1-q_x(F))\mid I]\le(L+1)\kappa$, and with~\eqref{eq:stored} and Markov's inequality,
\[
\Pp(v\text{ fails}\mid I)\le\delta+\frac{2(L+1)\kappa}\delta\le\eps.
\]

\emph{Countable domains and the boundary count.} The conditional-kernel argument
in~\cite[proof of Proposition~9.3]{OAIQT}, which justifies these product-law statements for countable
reveal domains, applies verbatim with site coordinates in place of edge coordinates. The contour
argument there is combinatorics of the tested sites in $\N_0^2$ and also applies verbatim: for every
finite set $S$ of non-root sites, $\Pp(\text{every site of }S\text{ is tested and fails})\le\eps^{|S|}$,
and the set of good sites is finite with probability at most $\sum_l4^l\eps^{l/4}<1$. If infinitely
many sites are good, $*$ is joined by site-open paths, whose states later reveals do not change, to
marks $M_v$ with unbounded time coordinate; so one of the finitely many wired vertices lies in an
infinite open cluster. Since the initialization event has positive probability, there is an infinite
cluster with positive $\Pp_{p'}$-probability. The numerical hypotheses hold:
$2(\eta_0+L\kappa)\le2(L+1)\kappa=\eps\delta/4<\delta$ and $\delta+2(L+1)\kappa/\delta=\eps/2$.
\end{proof}

Since $p'<p_c$, Proposition~\ref{prop:exploration} completes Step~5, and with it the proofs of
Theorem~\ref{thm:structured} and of case (1) of Theorem~\ref{thm:main}.

\section{The site Burton--Keane theorem}\label{app:BK}

This appendix proves Proposition~\ref{prop:BK}. We follow the proof of~\cite[Theorem~7.6]{LP16}. An open
vertex $u$ is a \emph{site-furcation} if closing all vertices adjacent to $u$ splits $C_u$ into at
least three infinite clusters, that is, if $G[C_u\setminus N[u]]$ has at least three infinite
components~\cite[p.~243]{LP16}. Let $\Lambda_s$ be the set of site-furcations. For $R\ge1$ let
$S(o,R)=\{x:d(o,x)=R\}=\partial B(o,R-1)$.

\begin{proof}[Proof of Proposition~\ref{prop:BK}]
Suppose that there are at least two infinite clusters with positive probability. By
Newman--Schulman there are then infinitely many, almost surely.

\emph{Step 1: a site-furcation with positive probability.} Fix $o$. For some $r$, the ball $B(o,r)$
meets three distinct infinite clusters with positive probability; fix $R>r$. On this event, take
infinite self-avoiding open paths in three distinct infinite clusters, starting in $B(o,r)$, and let
$x_i$ be the last vertex of the $i$th path in $B(o,R)$. Then $x_i\in S(o,R)$, and the rest of the
path avoids $B(o,R)$. For distinct $x,y,z\in S(o,R)$, let $E(x,y,z)$ be the event that
$S(o,R)\setminus\{x,y,z\}$ is closed and that $x,y,z$ are open and lie in three distinct infinite
clusters $\eta_x,\eta_y,\eta_z$ of $G[V\setminus B(o,R-1)]$. This event depends only on the sites
outside $B(o,R-1)$, and on it $\eta_x\cap B(o,R)=\{x\}$, and likewise for $y$ and $z$. Closing
$S(o,R)\setminus\{x_1,x_2,x_3\}$ keeps the three clusters of the $x_i$ in $G[V\setminus B(o,R-1)]$
distinct, because closing only splits clusters, and infinite, because the tails of the paths survive.
By finite energy and the pigeonhole principle over the finitely many triples, there is a fixed
triple with $\Pp_p(E(x,y,z))>0$.

Let $P_1$ be a geodesic from $x$ to $y$ in $G[B(o,R-1)\cup\{x,y\}]$, and let
$P_2=(z=q_0,q_1,\dots,q_k)$ be a geodesic from $z$ to $V(P_1)$ in $G[B(o,R-1)\cup\{x,y,z\}]$; put
$u=q_{k-1}$. Let $A'$ be the event that $E(x,y,z)$ occurs, that $V(P_1)\cup V(P_2)$ is open, and that
$B(o,R-1)\setminus(V(P_1)\cup V(P_2))$ is closed. Since $E(x,y,z)$ depends only on sites outside
$B(o,R-1)$,
\[
\Pp_p(A')\ge\min(p,1-p)^{|B(o,R-1)|}\,\Pp_p(E(x,y,z))>0.
\]
We claim that $u$ is a site-furcation on $A'$. The paths $P_1$ and $P_2$ are induced paths of $G$,
being geodesics in induced subgraphs, and for $j\le k-2$ the vertex $q_j$ has no neighbour in
$V(P_1)$, since otherwise $P_2$ would not be a geodesic. On $A'$ the open vertices of $B(o,R)$ are
exactly those of $V(P_1)\cup V(P_2)$, and vertices outside $B(o,R)$ are adjacent to $B(o,R)$ only
through $S(o,R)$, whose only open vertices are $x,y,z$. Hence
$C_u=V(P_1)\cup V(P_2)\cup\eta_x\cup\eta_y\cup\eta_z$. Moreover $\eta_x,\eta_y,\eta_z$ are pairwise
nonadjacent (in particular $x,y,z$ are pairwise nonadjacent), and $\eta_x\setminus\{x\}$ has no neighbour in $B(o,R-1)\cup\{y,z\}$, since its vertices
lie at distance at least $R+1$ from $o$ and a neighbour $y$ or $z$ would join two of the clusters;
likewise for $y$ and $z$. Now close $N(u)$. The vertex $q_k\in V(P_1)$ is a neighbour of $u$. Split
$C_u\setminus N[u]$ into the following sets: the \emph{$x$-side}, consisting of $\eta_x$ and the
vertices of $P_1$ before its first vertex in $N(u)$; the \emph{$y$-side}, consisting of $\eta_y$ and
the vertices of $P_1$ after its last vertex in $N(u)$; the \emph{$z$-side}, consisting of $\eta_z$
and $q_0,\dots,q_{k-2}$; and the remaining vertices of $P_1$; in each case with $N[u]$ removed. By
the facts above and because $P_1$ is induced, no two of these sets are adjacent, the remaining
vertices of $P_1$ form finite pieces, and each side contains $\eta\setminus N[u]$ for one of the
infinite connected sets $\eta\in\{\eta_x,\eta_y,\eta_z\}$, which has an infinite component because
$N[u]$ is finite. So $G[C_u\setminus N[u]]$ has at least three infinite components, and $u$ is a
site-furcation.

The vertex $u$ is determined by $(x,y,z)$. So $c:=\Pp_p(u\in\Lambda_s)\ge\Pp_p(A')>0$, and by
invariance $\Pp_p(w\in\Lambda_s)=c$ for every $w$ in the orbit $O=\Aut(G)u$.

\emph{Step 2: a deterministic bound.} Fix an infinite cluster $\eta$ and a finite set $K$. Take a
set $F'\subseteq K\cap\Lambda_s\cap\eta$ that is maximal among sets whose points are at pairwise
graph distance at least $3$, and extend the disjoint stars, formed by the edges from each $u\in F'$
to $N(u)\cap\eta$, to a spanning tree $\mathcal T$ of $G[\eta]$. Let $\mathcal T(\eta)$ be the tree
obtained by repeatedly removing vertices of degree one; its vertices are those with at least two
infinite branches, and the degree of a vertex in $\mathcal T(\eta)$ is its number of infinite
branches.

We claim that each $u\in F'$ has a vertex $b(u)\in N[u]$ with at least three infinite branches in
$\mathcal T$. Let $S=N[u]\cap\eta$. Then $\mathcal T[S]$ is exactly the star at $u$, since another edge
inside $S$ would close a cycle. The forest $\mathcal T-S$ has finitely many components, each attached
to $S$ by exactly one edge of $\mathcal T$, at a neighbour of $u$, and each contained in one component
of $G[\eta\setminus N[u]]$. Each of the at least three infinite components $I_1,I_2,I_3$ of
$G[\eta\setminus N[u]]$ is a finite union of components of $\mathcal T-S$, so it contains an infinite
component $Q_i$ attached at some $a_i\in N(u)$. If $a_1,a_2,a_3$ are distinct, $u$ has three infinite
branches. If two coincide, say $a_1=a_2=a$, then $a$ has the three infinite branches $Q_1$, $Q_2$ and
the one containing $u$ (which contains $Q_3$, or $Q_3$ is itself a branch at $a$). This proves the
claim, so $b(u)$ has degree at least three in $\mathcal T(\eta)$.

The sets $N[u]$, $u\in F'$, are disjoint and contained in $K\cup\partial K$, so the vertices $b(u)$
are distinct elements of $K''=(K\cup\partial K)\cap\mathcal T(\eta)$. By maximality, every point of
$K\cap\Lambda_s\cap\eta$ lies within distance $2$ of $F'$, so $|F'|\ge|K\cap\Lambda_s\cap\eta|/V_+(2)$.
By~\cite[Exercise~7.3]{LP16}, for a tree without leaves and a finite nonempty set of its vertices,
the outer boundary has at least two more vertices than the set has vertices of degree at least
three. The outer boundary of $K''$ in $\mathcal T(\eta)$ lies in
$\partial(K\cup\partial K)\cap\eta$. Hence $|\partial(K\cup\partial K)\cap\eta|\ge|F'|$. Summing over
the finitely many infinite clusters meeting $K$,
\[
|\partial(K\cup\partial K)|\ge|K\cap\Lambda_s|/V_+(2).
\]
Every vertex of $\partial(K\cup\partial K)$ is adjacent to $\partial K$, so
$|\partial(K\cup\partial K)|\le D|\partial K|$. Taking expectations,
$D|\partial K|\ge c|K\cap O|/V_+(2)$.

\emph{Step 3: orbit density.} For $v\in K$ choose $w\in O$ with $d(v,w)\le C_0$. If $w\notin K$, a
geodesic from $v$ to $w$ leaves $K$, and its first vertex outside $K$ lies in $\partial K$ within
distance $C_0$ of $v$. Hence $|K|\le V_+(C_0)\bigl(|K\cap O|+|\partial K|\bigr)$.

\emph{Step 4: conclusion.} Steps 2 and 3 give
$|K|\le V_+(C_0)\bigl(DV_+(2)/c+1\bigr)|\partial K|$ for every finite $K$. Since
$|\partial_EK|\ge|\partial K|$, $G$ is nonamenable, a contradiction.
\end{proof}

\begin{remark}\label{rem:LP}
The site modification sketched in~\cite[proof of Theorem~7.6]{LP16} needs two adjustments, which we
have given. In Step 1, $P_1$ joins the sphere points $x,y$ themselves inside $B(o,R-1)\cup\{x,y\}$,
all other vertices of $B(o,R)$ off the two paths are closed, and $u$ is the vertex of $P_2$ preceding
its endpoint on $P_1$; this keeps the three outer clusters apart once $N(u)$ is closed. In Step 2, the
spanning tree is chosen to contain the stars at a $3$-separated set of furcations, so that a
furcation or a neighbour has degree at least three in the pruned tree; the constant becomes
$1/V_+(2)$.
\end{remark}

\section{Completion of the proof of Theorem~\ref{thm:HH}}\label{app:intermediate}

We use the notation of Section~\ref{sec:intermediate}.

\begin{lemma}[Site version of {\cite[Lemma~4.2]{HH21}}]\label{lem:kappa}
Let $G$ be quasi-transitive with unimodular automorphism group and degrees at most $M$, satisfying
\eqref{eq:HK} for some $c>0$ and $0<\gamma\le1$, and let $\alpha=(1-\gamma)/\gamma$ and $p<\ps(G)$.
Let $\rho$ be a random root, independent of the percolation, and put
$\Psi_\beta(p)=\E_p\exp[\log^\beta\max(1,|C_\rho|)]\ge1$. Then for every $\beta\in(0,1]$ there is
$c_2=c_2(\beta,\alpha,c,M)>0$ such that, for every $k\ge1$,
\[
\kappa_p(k)\le\E_p\bigl[\mathrm P_\rho(X_k\in C_\rho)\bigr]
\le2M^{1/2}\,\Psi_\beta(p)\exp\bigl(-c_2k^{\beta/(\alpha+\beta)}\bigr),
\]
where $\mathrm P_\rho$ is the law of a simple random walk $(X_k)$ started at $\rho$, independent of
the percolation.
\end{lemma}

\begin{proof}
\emph{First inequality.} $\E_p\mathrm P_\rho(X_k\in C_\rho)=\E_\mu\sum_vp_k(\rho,v)\tau_p(\rho,v)\ge\kappa_p(k)$,
since $p_k(\rho,v)>0$ forces $d(\rho,v)\le k$.

\emph{Mass transport.} Let $F(u,v)=\E_p\bigl[\1\{u\text{ open}\}\1\{v\in C_u\}|C_u|^{-1}\mathrm P_u(X_k\in
C_u)\bigr]$. All clusters are finite almost surely because $p<p_c$, and $F$ is diagonally invariant
because the site law and the walk are $\Aut(G)$-invariant. Then
$\sum_vF(\rho,v)=\E_p[\1\{\rho\text{ open}\}\mathrm P_\rho(X_k\in C_\rho)]=\E_p\mathrm P_\rho(X_k\in C_\rho)$,
because $C_\rho=\varnothing$ when $\rho$ is closed, and
$\sum_vF(v,\rho)=\E_p[\1\{\rho\text{ open}\}\mathrm P_{\mu_{C_\rho}}(X_k\in C_\rho)]$, where
$\mu_D$ is the uniform distribution on a finite set $D$. By~\eqref{eq:MTP} the expectations of the
two sums over $\rho$ agree.

\emph{Conclusion.} On $\{\rho\text{ open}\}$, the cluster $D=C_\rho$ is finite and nonempty, and its
degree ratio is at most $M$. The escape estimate~\cite[Proposition~3.1]{HH21} gives
$\mathrm P_{\mu_D}(X_k\in D)\le M^{1/2}\exp(-c_1\min\{k/\log^\alpha|D|,\,k^\gamma\})$ with
$c_1=c_1(\gamma,c,M)$, where $k/\log^\alpha1=\infty$ for $\alpha>0$. Hence
\[
\E_p\mathrm P_\rho(X_k\in C_\rho)\le M^{1/2}\,\E_p\Bigl[\exp\Bigl(-\frac{c_1k}{\log^\alpha\max(1,|C_\rho|)}\Bigr)
+e^{-c_1k^\gamma}\Bigr].
\]
The rest is the calculus of~\cite[proof of Lemma~4.2]{HH21}. With $h(x)=\exp(\log^\beta x)$ and
$g(x)=\exp(-c_1k/\log^\alpha x)$ for $x\ge1$, $\E g(|C|)\le\sup_x[g(x)/h(x)]\,\E h(|C|)$, and
$\inf_{t>0}(t^\beta+c_1kt^{-\alpha})\ge c\,k^{\beta/(\alpha+\beta)}$ for a constant
$c=c(\beta,\alpha,c_1)>0$. Finally $\gamma=1/(1+\alpha)\ge\beta/(\alpha+\beta)$ because $\beta\le1$,
and $\Psi_\beta\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:HH}]
Let $0<\beta<1-\alpha$, so that $\alpha+\beta<1$; the case $\beta=0$ is trivial, and the final
assertions use any $\beta\in(0,(2\gamma-1)/\gamma)$, a nonempty interval because $\gamma>1/2$.

\emph{Setup.} There are at most $M(M-1)^{n-1}$ self-avoiding paths of $n$ steps from a vertex, and
each needs $n+1$ open sites, so $\ps(G)\ge1/(M-1)>1/(2M)$. The graph has subexponential growth, so it
is amenable (fact (i) of Section~\ref{sec:prelim}), hence unimodular (fact (ii)), and
Lemma~\ref{lem:kappa} applies. Fix $p\in[1/(2M),\ps(G))$. Proposition~\ref{prop:two-cluster} with
$p_*=1/(2M)$ gives $\sup_z\Pp_p(H_n(z))\le C_Gn^{-1/2}$, with $C_G$ independent of $p$. With
Lemmas~\ref{lem:surgery} and~\ref{lem:kappa}, for all $n,k\ge1$,
\[
P_p(n)^2\le C_G\Bigl(\sum_{j=0}^{k-2}(2M)^j\Bigr)n^{-1/2}+2M^{1/2}\Psi_\beta(p)\exp\bigl(-c_2k^{\beta/(\alpha+\beta)}\bigr).
\]

\emph{Choice of $k$.} Take $k=\max\bigl(1,\lceil\tfrac14\log_{2M}n\rceil\bigr)$. Then
$\sum_{j\le k-2}(2M)^j\le(2M)^k\le2Mn^{1/4}$, so the first term is at most $2MC_Gn^{-1/4}$. Since
$\beta/(\alpha+\beta)\le1$, we have $n^{-1/4}\le C\exp(-c\log^{\beta/(\alpha+\beta)}n)$, and with
$\Psi_\beta\ge1$,
\[
P_p(n)^2\le C_2'\,\Psi_\beta(p)\exp\bigl(-c_3\log^{\beta/(\alpha+\beta)}n\bigr).
\]

\emph{From the infimum to the supremum over $v$.} Let $C_0$ be as in Lemma~\ref{lem:orbit-growth}.
For $u,v$, choose $w$ in the orbit of $u$ with $d(w,v)\le C_0$; Harris's inequality gives
$\Pp(|C_u|\ge n)=\Pp(|C_w|\ge n)\ge\tau_p(w,v)\Pp(|C_v|\ge n)\ge p^{C_0+1}\Pp(|C_v|\ge n)$. Hence
\[
\sup_v\Pp_p(|C_v|\ge n)\le(2M)^{C_0+1}P_p(n)\le C_4\,\Psi_\beta(p)^{1/2}\exp\bigl(-\tfrac{c_3}2\log^{\beta/(\alpha+\beta)}n\bigr).
\]

\emph{Integration.} Let $Y_v=\exp(\log^\beta\max(1,|C_v|))\ge1$. For $x\ge1$,
\[
\Pp(Y_v>x)\le\sup_v\Pp\bigl(|C_v|\ge\exp(\log^{1/\beta}x)\bigr)\le C_4\Psi_\beta(p)^{1/2}
\exp\bigl(-\tfrac{c_3}2\log^{1/(\alpha+\beta)}x\bigr).
\]
Since $1/(\alpha+\beta)>1$, the integral
\[
\int_1^\infty\exp\Bigl(-\tfrac{c_3}2\log^{1/(\alpha+\beta)}x\Bigr)\,dx
=\int_0^\infty\exp\Bigl(t-\tfrac{c_3}2t^{1/(\alpha+\beta)}\Bigr)\,dt
\]
is finite. So $\Psi_\beta(p)\le\sup_v\E_pY_v\le1+C_5\Psi_\beta(p)^{1/2}$.

\emph{Finiteness and rearrangement.} Let $p<p_c$. Since $\exp(\log^\beta y)\le ey$ for $y\ge1$,
sharpness (Section~\ref{sec:prelim}) gives $\Psi_\beta(p)\le e\,\E_p\max(1,|C_\rho|)<\infty$.
So the inequality can be rearranged, giving $\Psi_\beta(p)\le C_6$ and
$\sup_v\E_pY_v\le1+C_5C_6^{1/2}=:K_\beta$ uniformly in $p\in[1/(2M),p_c)$. Since $|C_v|$ is
nondecreasing in $p$ under the standard monotone coupling, the same bound holds for $p<1/(2M)$.

\emph{Passage to $p_c$.} In the monotone coupling $\omega_p=\{x:U_x<p\}$, every finite open path at
$p_c$ is open at some $p<p_c$, so $C_v(p)\uparrow C_v(p_c)$ as $p\uparrow p_c$. Monotone convergence
gives $\E_{p_c}Y_v\le K_\beta$. So $|C_v|<\infty$ almost surely at $p_c$ for every $v$, and by
countability there is no infinite cluster.

\emph{$\ps(G)<1$.} If $\ps(G)=1$, the last step at $p=1$ would give $\E_1Y_v\le K_\beta$, whereas at
$p=1$ the cluster $C_v=V$ is infinite.
\end{proof}

\section{Proofs for Section~\ref{sec:nonunimod}}\label{app:nonunimod}

This appendix proves the results of Section~\ref{sec:nonunimod} whose proofs are not given there.
Throughout, $G$ and $\Gamma=\Aut(G)$ are as in that section, with the heights, levels and
mass-transport principles of Section~\ref{sec:tilted}.

\subsection{Monotone paths, finite modifications and the levels}\label{app:tools}

\begin{lemma}[Monotone paths]\label{lem:descend}
For every vertex $y$ and every $T>0$ there is a path from $y$ to a vertex $z$ with $h(z)\le h(y)-T$,
along which $h$ is nonincreasing and strictly decreases at the last step; in particular $z$ is the
unique lowest vertex of the path. The same holds with all inequalities between heights reversed.
\end{lemma}

\begin{proof}
By (H3), a vertex without a neighbour of strictly smaller height has all its neighbours at its own
height. If no vertex of the component $Q$ of $y$ in $G[\{h=h(y)\}]$ had a strictly lower neighbour,
then $Q$ would be closed under adjacency, so $Q=V$ and $h$ would be constant, which is false. The
smallest positive height difference $\delta_0$ across an edge is positive, as there are finitely many
orbits of edges. Walking inside $Q$ to a vertex with a strictly lower neighbour and stepping down,
and repeating this $\lceil T/\delta_0\rceil$ times, gives the path. The reversed
statement has the same proof, since harmonicity also excludes a level component in which no vertex
has a strictly higher neighbour.
\end{proof}

\paragraph{Finite modifications.} Let $0<p<1$, let $B\subseteq V$ be finite, and let $T$ be a
measurable map of configurations with $T(\omega)=\omega$ off $B$. Then
\begin{equation}\label{eq:finite-mod}
\Pp_p(A)\ge\min(p,1-p)^{|B|}\,\Pp_p(T(\omega)\in A)\qquad\text{for every event }A.
\end{equation}
Indeed, writing $\omega=(\omega_B,\omega_{B^c})$, $\Pp_p(T(\omega)\in A)\le\sum_\zeta\Pp_p((\zeta,\omega_{B^c})\in A)$
over $\zeta\in\{0,1\}^B$, and by independence
$\Pp_p((\zeta,\omega_{B^c})\in A)\le\min(p,1-p)^{-|B|}\Pp_p(\omega_B=\zeta,\ \omega\in A)$. The same holds
when $\omega$ comes with independent extra randomness that $T$ does not change.

\begin{lemma}[{Site, quasi-transitive form of~\cite[Lemma~5.1]{Tim06}}]\label{lem:forest-degree}
Let $H$ be an equivariant random forest whose components are finite and whose edges join vertices of
one class of the $1$-partition. Then $\E\deg_H(\rho)\le2e^{t_0}\,\Pp(\rho\in V(H))$.
\end{lemma}

\begin{proof}
Let each $x\in V(H)$ send mass $\deg_H(x)/|K|$ to each vertex of its component $K$. The mass sent
from $\rho$ is $\deg_H(\rho)$, and on $\{\rho\in V(H)\}$ the mass received is the mean degree of a
finite tree, which is less than $2$. Apply~\eqref{eq:MTP-class}.
\end{proof}

\begin{lemma}[{Site, quasi-transitive form of~\cite[Lemma~5.2]{Tim06}}]\label{lem:unbounded}
Let $0<p<1$. Then $\Pp_p$-almost surely every infinite cluster is unbounded below and every heavy
cluster is unbounded above.
\end{lemma}

\begin{proof}
Suppose that with positive probability some infinite cluster is bounded below. By countability there
is a vertex $x$ such that, with positive probability, $C_x$ is infinite and $\inf_{C_x}h>h(x)-1$. Take
the path $\pi$ of Lemma~\ref{lem:descend} from $x$ with $T=2$; its endpoint $z$ is its unique lowest
vertex and lies below $C_x$. Open $\pi$ and close every vertex of $\partial\pi$ outside $C_x$. The
cluster of $x$ becomes $C_x\cup\pi$, whose unique lowest vertex is $z$, so by~\eqref{eq:finite-mod},
with positive probability some infinite cluster has a unique lowest vertex. Let every vertex of such a
cluster send mass $1$ to that vertex. The mass sent from $\rho$ is at most $1$. With positive
probability $\rho$ is the lowest vertex of such a cluster $C$, and then the mass received, weighted
as in~\eqref{eq:tilted-MTP}, is $\sum_{v\in C}\Delta(\rho,v)\ge|C|=\infty$ by (H1). This
contradicts~\eqref{eq:tilted-MTP}.

If with positive probability some heavy cluster is bounded above, the reversed form of
Lemma~\ref{lem:descend} produces in the same way a heavy cluster with a unique highest vertex; enlarging
a cluster keeps it heavy. Let every vertex of such a cluster send mass $1$ to it. At the highest
vertex $\rho$ of $C$ the weighted mass received is
$\sum_{v\in C}e^{t_0(h(v)-h(\rho))}=\infty$, since $C$ is heavy, which again
contradicts~\eqref{eq:tilted-MTP}.
\end{proof}

\begin{lemma}[{Exhaustion of the levels; quasi-transitive form of~\cite[Proposition~5.4]{Tim06}}]\label{lem:levels-exhaust}
Let $A\subseteq\R$ be the additive group generated by the differences $h(x)-h(y)$ over edges
$\{x,y\}$. Then $A\cong\Z^n$ for some $n\ge1$, every height lies in $A$, and there are random partitions
$\cP_1,\cP_2,\dots$ of $h(V)$ into finite classes, independent of everything else, such that the law of
each $\cP_i$ is invariant under $\Gamma$ and $\Pp(\lambda,\lambda'\text{ lie in different classes of
}\cP_i)\to0$ as $i\to\infty$ for all $\lambda,\lambda'\in h(V)$.
\end{lemma}

\begin{proof}
By (H2) the differences are $\Gamma$-invariant, and there are finitely many orbits of edges, so $A$ is a
finitely generated, torsion-free abelian group, hence $A\cong\Z^n$; $n\ge1$ since $t_0>0$. As $h(o)=0$
and $G$ is connected, $h(V)\subseteq A$, and $\gamma$ acts on $h(V)$ by the translation by
$h(\gamma o)\in A$. Fix an isomorphism $\iota:A\to\Z^n$. For $i\ge1$ let $X$ be uniform on
$\{1,\dots,i\}^n$, and let $\lambda,\lambda'$ lie in one class of $\cP_i$ if and only if
$\lfloor(\iota(\lambda)_j-X_j)/i\rfloor=\lfloor(\iota(\lambda')_j-X_j)/i\rfloor$ for every $j\le n$. The
law of this partition of $\Z^n$ into boxes is invariant under all translations of $\Z^n$, its
classes are finite, and the probability that $\lambda,\lambda'$ are separated is at most
$\sum_j|\iota(\lambda-\lambda')_j|/i$.
\end{proof}

Tim\'ar's proof of~\cite[Proposition~5.4]{Tim06} uses that $\Aut(G)$ acts transitively on the levels;
the proof above uses only that $\Gamma$ acts on $h(V)$ by translations in $A$.

\subsection{Proof of Theorem~\ref{thm:light}}\label{app:light}

For a vertex
$u$ let $d_u=\max_{v\sim u}(h(u)-h(v))\in[0,1]$, which depends only on the orbit of $u$. When $d_u>0$,
fix a neighbour $u'$ of $u$ with $h(u')=h(u)-d_u$, let $H(u)=\{v:h(v)\le h(u)-d_u\}$, and let
\[
N_u=\bigl\{u\text{ is open, }C_u\text{ is infinite and light, and }C_u\setminus\{u\}\subseteq H(u)\bigr\}.
\]
All probabilities in Lemmas~\ref{lem:L1} and~\ref{lem:L2} are under $\Pp_{p_c}$; recall that $0<p_c<1$, since $p_c$ is at least the inverse of the maximum degree (Section~\ref{sec:prelim}) and $p_c<1$ by hypothesis.

\begin{lemma}\label{lem:L1}
If $\Pp_{p_c}(\text{there is an infinite light cluster})>0$, then
$q:=\min\{\Pp_{p_c}(N_u):d_u>0\}>0$.
\end{lemma}

\begin{proof}
A light infinite cluster attains its maximum height, so by countability and invariance there is an
orbit $O_*$ such that every $v\in O_*$ is, with the same probability $q_*>0$, a highest vertex of an
infinite light cluster $C_v$. Let $R_0$ be the largest distance from a vertex to $O_*$, and let
$d_u>0$. Lemma~\ref{lem:descend} gives a path from $u'$ to some $z$ with $h(z)\le h(u')-R_0-2$ inside
$\{h\le h(u')\}$; continue it by a path of length at most $R_0$ to some $v\in O_*$. The concatenation
$\pi$ lies in $\{h\le h(u')\}$, and $h(v)<h(u')-1$. Let $S$ be the closed neighbourhood of
$\{u\}\cup\pi$. On the event that $v$ is a highest vertex of an infinite light cluster $C_v$, open
$\{u\}\cup\pi$ and close every vertex of $S$ outside $\{u\}\cup\pi\cup C_v$. Then
$C_u=\{u\}\cup\pi\cup C_v$, which is infinite and light, and $C_u\setminus\{u\}\subseteq\{h\le
h(u')\}=H(u)$. By~\eqref{eq:finite-mod}, $\Pp(N_u)\ge\min(p_c,1-p_c)^{|S|}q_*>0$. There are finitely
many orbits.
\end{proof}

For $t>0$ and $u$ open, let $C^+_t(u)$ be the component of $u$ in $G[C_u\cap\{h>h(u)-t\}]$, and let
$\mathrm{Ex}_t(u)$ be the set of its vertices that have a neighbour of height at most $h(u)-t$.

\begin{lemma}[Exits, uniformly in the cut]\label{lem:L2}
Let $d_u>0$ and $k\ge1$. Then $\sup_{t\ge T}\Pp(N_u\cap\{|\mathrm{Ex}_t(u)|<k\})\to0$ as $T\to\infty$.
\end{lemma}

\begin{proof}
Let $A_t=N_u\cap\{|\mathrm{Ex}_t(u)|<k\}$. On $A_t$ the cluster $C_u$ is light and infinite, so
$C^+_t(u)$ is finite and $\mathrm{Ex}_t(u)\ne\varnothing$. Close the set $Z$ of the at most $kD$ vertices
of height at most $h(u)-t$ adjacent to $\mathrm{Ex}_t(u)$. Every open neighbour of $C^+_t(u)$ outside it
has height at most $h(u)-t$ and is adjacent to $\mathrm{Ex}_t(u)$, so afterwards $C_u=C^+_t(u)$: it is
finite, with minimum height in $(h(u)-t,h(u)-t+1]$ by (H1). The set $Z$ can be read off from the new
configuration, so~\eqref{eq:finite-mod}, applied for each value of $Z$, shows that the event $I_t$ that
$C_u$ is finite with minimum height in $(h(u)-t,h(u)-t+1]$ has probability at least
$\min(p_c,1-p_c)^{kD}\Pp(A_t)$. The events $I_t$ and $I_{t'}$ are disjoint when $|t-t'|\ge1$. Hence
$\sum_j\Pp(A_{t_j})\le\min(p_c,1-p_c)^{-kD}$ for every sequence $(t_j)$ with gaps at least $1$, which
forces $\sup_{t\ge T}\Pp(A_t)\to0$.
\end{proof}

Lemma~\ref{lem:L2} gives the count of exits uniformly over the position of the cut; this is what the
branching construction needs when the levels are dense (item~(b) of Appendix~\ref{app:timar}).

\begin{lemma}[{Branching~\cite[Lemma~4.1]{Tim06}}]\label{lem:L3}
Let $O_0,O_1,\dots$ be the generations of a random rooted tree, with $|O_0|=1$, and let $\cF_m$ be
generated by $O_0,\dots,O_m$ and the other randomness used up to stage $m$. Suppose that, given
$\cF_m$, each vertex of $O_m$ has exactly $k$ children with conditional probability exactly $p_0$ and
none otherwise; that for each $x\in O_m$, all $y\in O_m$ outside a set of at most $\alpha$ vertices
have this event conditionally independent of that of $x$ given $\cF_m$; and that $kp_0>1$. Then the
tree is infinite with positive probability.
\end{lemma}

\begin{proof}
Given $\cF_m$ with $|O_m|=n$, let $X$ be the number of children. Then $\E[X\mid\cF_m]=kp_0n$ and,
counting the at most $(\alpha+1)n$ dependent ordered pairs, including the diagonal ones,
$\E[X^2\mid\cF_m]\le(kp_0n)^2+(\alpha+1)k^2n$. So $Y_m=|O_m|/(kp_0)^m$ is a martingale with
$\E Y_m^2\le1+(\alpha+1)k^2\sum_{i\ge1}(kp_0)^{-i}<\infty$; it converges in $L^2$ to a limit of mean
$1$, which is positive with positive probability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:light}]
Suppose that $\Pp_{p_c}(\text{there is an infinite light cluster})>0$, and let $q$ be as in
Lemma~\ref{lem:L1}. Choose parameters in the following order, each uniformly over the finitely many
orbits, which is possible because light clusters meet $\{h>c\}$ in finite sets, by
Lemma~\ref{lem:L2}, and because $p_c\ge1/D>0$.
\begin{itemize}
\item $m$ with $\Pp_{p_c}(N_u,\ C_u\cap\{h>h(u)-2\}\not\subseteq B(u,m))\le q/8$ whenever $d_u>0$;
\item $N_0=1+\max_u|B(u,2m+2)|$, and an integer $k>2N_0/q$;
\item $J\ge3$ with $\sup_{t\ge J}\Pp_{p_c}(N_u\cap\{|\mathrm{Ex}_t(u)|<k\})\le q/8$ whenever $d_u>0$;
\item $r\ge2m+2$ with $\Pp_{p_c}(N_u,\ C_u\cap\{h>h(u)-J-1\}\not\subseteq B(u,r-1))\le q/8$ whenever $d_u>0$;
\item $\eps\in(0,p_c)$ with $\eps\max_u|B(u,r)|\le q/8$, and $\tilde p=p_c-\eps$.
\end{itemize}

\emph{Roots.} Fix $u_0$ with $d_{u_0}>0$, and put $\ell_0=h(u_0)-d_{u_0}$, $\ell_g=\ell_0-gJ$ and
$R_g=\{\ell_{g+1}<h\le\ell_g\}$. A \emph{root of generation $g$} is an open vertex $u$ with
$h(u)\in(\ell_g,\ell_g+1]$ that has a neighbour of height at most $\ell_g$; then $d_u>0$ and
$H(u)\subseteq\{h\le\ell_g\}$. If $u_0$ is open, it is a root of generation $0$. For a root $u$ of
generation $g$, let $K_u$ be the union of the components of $G[\omega\cap R_g]$ that contain a
neighbour of $u$, let $\mathrm{Ex}(K_u)$ be the set of vertices of $K_u$ with a neighbour of height at
most $\ell_{g+1}$, and let
\[
G_u=\bigl\{K_u\subseteq B(u,r-1),\ K_u\cap\{h>\ell_g-1\}\subseteq B(u,m),\ |\mathrm{Ex}(K_u)|\ge k\bigr\},
\]
an event determined by the sites of $R_g\cap B(u,r)$.

\emph{(i) Good roots are likely.} Let $u$ be a root of generation $g$ and $t=h(u)-\ell_{g+1}\in(J,J+1]$.
On $N_u$, every vertex of $C_u\setminus\{u\}$ lies in $H(u)\subseteq\{h\le\ell_g\}$. Every neighbour
of $u$ has height at least $h(u)-1>\ell_{g+1}$, so $u\notin\mathrm{Ex}_t(u)$, and the open ones lie in
$C_u\setminus\{u\}$, hence in $R_g$. Hence $K_u=C^+_t(u)\setminus\{u\}$ and
$\mathrm{Ex}(K_u)=\mathrm{Ex}_t(u)$; moreover $K_u\subseteq C_u\cap\{h>h(u)-J-1\}$, and
$K_u\cap\{h>\ell_g-1\}\subseteq C_u\cap\{h>h(u)-2\}$ because $h(u)\le\ell_g+1$. By the choice of $m$,
$J$ and $r$, $\Pp_{p_c}(G_u)\ge q-3q/8$. In the monotone coupling the configurations at $p_c$ and
$\tilde p$ differ on $B(u,r)$ with probability at most $\eps|B(u,r)|\le q/8$, so
$\Pp_{\tilde p}(G_u)\ge q/2$, uniformly over roots and over the position $\ell_0$ of the lines.

From now on the configuration is Bernoulli($\tilde p$), and we build generations $O_0=\{u_0\}$ (on the
event that $u_0$ is open, which is independent of all sites used below), $O_1,O_2,\dots$ of roots.

\emph{(ii) Parents.} Given $O_g$, attach fresh independent uniform priorities to its vertices, and
call $u\in O_g$ \emph{parental} if its priority exceeds that of every other $w\in O_g$ with
$d(u,w)\le2m+2$. Given the past, $u$ is parental with probability at least $1/N_0$, and distinct
parental vertices are at distance greater than $2m+2$.

\emph{(iii) Disjointness.} If $u\ne w$ are parental and $G_u$ and $G_w$ occur, then
$K_u\cap K_w=\varnothing$. Otherwise they share a component of $G[\omega\cap R_g]$, which contains a
neighbour $w^*$ of $w$ with $h(w^*)\ge h(w)-1>\ell_g-1$; so $w^*\in K_u\cap\{h>\ell_g-1\}\subseteq
B(u,m)$ and $d(u,w)\le m+1$, a contradiction.

\emph{(iv) Children.} Let $O_{g+1}$ consist, for every parental $u\in O_g$ for which $G_u$ occurs and
an independent coin described in (v) succeeds, of the first $k$ vertices of $\mathrm{Ex}(K_u)$ in a
fixed enumeration of $V$. These are open, have height in $(\ell_{g+1},\ell_{g+1}+1]$ and a neighbour of
height at most $\ell_{g+1}$, so they are roots of generation $g+1$; each is joined to $u$ by an open path
in $K_u\cup\{u\}$; and children of distinct parents are distinct by (iii).

\emph{(v) Independence.} Stage $g$ reads only the sites of $R_g$, which earlier stages did not read
(they read $u_0$ and sites of $R_{g'}$ for $g'<g$, all in $\{h>\ell_g\}$), and fresh priorities and
coins. The event that $u$ is parental and $G_u$ occurs depends on $R_g\cap B(u,r)$ and on priorities
in $B(u,2m+2)$, and has conditional probability at least $(1/N_0)(q/2)$ given the past; thin it by an
independent coin to conditional probability exactly $p_0:=q/(2N_0)$. For $d(u,w)>2r$ the outcomes for
$u$ and $w$ are conditionally independent, so Lemma~\ref{lem:L3} applies with
$\alpha=\max_u|B(u,2r)|$ and $kp_0>1$. With positive probability the tree is infinite, and then
$C_{u_0}$ is infinite at $\tilde p<p_c$, a contradiction.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:55s}}\label{app:heavy}

As in Section~\ref{sec:heavy}, $0<p<1$, the configuration $\omega$ is Bernoulli($p$), and $\omega^S$ is
$\omega$ with every site of a finite set $S$ closed.

We use three facts about site clusters. Two distinct clusters are never adjacent. If $S$ is open and
connected, the cluster of $S$ is $S$ together with the clusters of $\omega^S$ adjacent to $S$. If $C$
is a cluster and $S\subseteq C$ is finite, then every component of $C\setminus S$ is a cluster of
$\omega^S$.

\begin{lemma}\label{lem:F2}
Almost surely, for every finite $S\subseteq V$, every heavy cluster $D$ of $\omega^S$ and every slab
$Y$, the set $D\cap Y$ is infinite.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:unbounded} and~\eqref{eq:finite-mod}, almost surely the conclusions of
Lemma~\ref{lem:unbounded} hold simultaneously for the countably many configurations $\omega^{S'}$
with $S'$ finite. Suppose that $D\cap Y$ is finite, where $Y=\{a\le h<b\}$, and let
$S'=S\cup(D\cap Y)$. The components of $D\setminus Y$ are finitely many, each containing a neighbour of
$D\cap Y$ unless $D\cap Y=\varnothing$, and each is a cluster of $\omega^{S'}$. Each lies in $\{h<a\}$
or in $\{h\ge b\}$, because $Y$ separates. One of them is heavy. If it lies in $\{h<a\}$ it is a heavy
cluster bounded above, and if it lies in $\{h\ge b\}$ it is an infinite cluster bounded below; both
are excluded.
\end{proof}

\begin{lemma}\label{lem:F3}
Let $C=F\cup D_1\cup\dots\cup D_m$ be connected, with $F$ finite and $D_1,\dots,D_m$ pairwise disjoint
and pairwise nonadjacent sets such that $G[D_j\cap L]$ has only finite components for every finite
union $L$ of levels. Then $G[C\cap L]$ has only finite components for every such $L$. In particular, an
infinite cluster that is the union of a finite set and finitely many distinct clusters of one
configuration, each finite or bad, is bad.
\end{lemma}

\begin{proof}
Let $Q$ be a component of $G[C\cap L]$. A connected subset of $Q\setminus F$ lies in one $D_j$, by
nonadjacency, hence in a finite component of $G[D_j\cap L]$. If $Q$ meets $F$, every component of
$G[Q\setminus F]$ contains a neighbour of $F$, so there are at most $|\partial F|$ of them.
\end{proof}

\paragraph{Candidates.} Fix $K\in\N$. A \emph{candidate} is a finite connected set $S$ with
$|S|\le K$, contained in a bad cluster $C$, such that $C\setminus S$ has at least three heavy
components. Let $\cW_0=\cW_0(\omega;K)$ be the set of candidates. Candidates replace Tim\'ar's
encounter points.

\begin{lemma}[Existence of candidates]\label{lem:E}
If $\Pp_p(N_{\mathrm{bad}}\ge3)>0$, then for some $R$, with $K=|B(o,R)|$,
$\Pp_p(B(o,R)\in\cW_0)>0$.
\end{lemma}

\begin{proof}
Choose $R$ so that the event $E$ that at least three distinct bad heavy clusters meet $B:=B(o,R)$ has
positive probability, and put $\Sigma=B(o,R+1)\setminus B=\partial B$. If $C_1,C_2,C_3$ are distinct
bad heavy clusters meeting $B$, then $C_i\setminus B$ has finitely many components, each adjacent to
$C_i\cap B$, and one of them, $D_i$, is heavy. It is a cluster of $\omega^B$ adjacent to $B$, and it is
bad, since every component of $G[D_i\cap L]$ lies in a component of $G[C_i\cap L]$. So the set $\cD$ of
bad heavy clusters of $\omega^B$ adjacent to $B$ has at least three members on $E$, and it is finite,
since its members are disjoint and meet $\Sigma$. Let $T(\omega)$ agree with $\omega$ off $B\cup\Sigma$, with all of $B$ open
and a site of $\Sigma$ open if and only if it lies in $\bigcup\cD$. Put $\omega'=T(\omega)$. Each
$D\in\cD$ is still a cluster of $(\omega')^B$: its sites stay open, and its outer boundary was closed and
meets no member of $\cD$. A cluster of $(\omega')^B$ adjacent to $B$ contains an open site of $\Sigma$,
hence a site of $\bigcup\cD$, so it belongs to $\cD$. Since $B$ is open and connected in $\omega'$, its
cluster is $C'=B\cup\bigcup\cD$, and the components of $C'\setminus B$ are the members of $\cD$: at
least three, all heavy. $C'$ is bad by Lemma~\ref{lem:F3}, so $B\in\cW_0(\omega';|B|)$ on $E$,
and~\eqref{eq:finite-mod} gives $\Pp_p(B\in\cW_0)\ge\min(p,1-p)^{|B\cup\Sigma|}\Pp_p(E)>0$.
\end{proof}

No single vertex needs to separate, in contrast to the site-furcations of
Proposition~\ref{prop:BK}. From now on $K$ is the constant of Lemma~\ref{lem:E}. Let $c_K$ be the
maximum over $v$ of the number of connected sets $S\ni v$ with $|S|\le K$, and $D_K=Kc_K$, a bound on
the number of such sets meeting a given one.

\paragraph{Labels and members.} Attach independent uniform labels $\xi_1(S),\xi_2(S),\xi_3(S)$ to
finite sets $S$, $\xi_4(S,S')$ to unordered pairs of finite sets, and $\eta(v)$ to vertices, and
independent marks $m(S)\in\{0,1\}$ with $\Pp(m(S)=1)=\eps_1:=\tfrac12e^{-2t_0}$, all independent of
$\omega$ and $U$; almost surely all labels are distinct. A candidate $S$ is a \emph{member} if
$\xi_1(S)>\xi_1(S')$ for every candidate $S'\ne S$ that meets $S$. Let $\cW$ be the set of members.

\begin{lemma}[Members]\label{lem:S}
Members are pairwise disjoint, and almost surely $\cW\ne\varnothing$ whenever $\cW_0\ne\varnothing$.
\end{lemma}

\begin{proof}
Two intersecting members would each have the larger label. For the second claim, consider the graph on
connected sets of size at most $K$ in which distinct sets are adjacent when they meet; its degrees are
at most $D_K$. A path $S_0,\dots,S_n$ in it along which $\xi_1$ increases visits distinct sets, so it
has probability $1/(n+1)!$, and there are at most $D_K^n$ paths from $S_0$. So almost surely there is
no infinite $\xi_1$-increasing path. Starting from a candidate and passing repeatedly to a meeting
candidate with a larger label therefore stops, at a member.
\end{proof}

The \emph{representative} $r(S)$ of a member $S$ is its site with the smallest $\eta$, and $S$
\emph{belongs to} the class of the $1$-partition containing $r(S)$. For a class $L_0$, the
\emph{$L_0$-members} are the members belonging to $L_0$. Distinct members have distinct
representatives. Every transport below sends mass only between vertices of one class,
so~\eqref{eq:MTP-class} applies to it.

Let $S$ be a member and $C$ its cluster. We use three topological facts.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=2.6em]
\item A member $S'\ne S$ contained in $C$ lies in a single component of $C\setminus S$, being connected
and disjoint from $S$.
\item If a member $S'$ lies in a component $D$ of $C\setminus S$, and $E$ is a component of
$C\setminus S'$ not containing $S$, then $E\subseteq D$. Indeed $E$ is connected and disjoint from $S$,
and it contains a neighbour $y$ of $S'$; since $y\notin S$ and $y$ is adjacent to $S'\subseteq D$,
$y\in D$.
\item $C\setminus S$ has at most $|\partial S|\le DK$ components.
\end{enumerate}

\begin{lemma}[{Site form of~\cite[Lemma~5.3]{Tim06}}]\label{lem:53s}
Almost surely, for every class $L_0$, every $L_0$-member $S$ with cluster $C$ and every heavy
component $D$ of $C\setminus S$, some $L_0$-member lies in $D$. Consequently $D$ contains infinitely
many $L_0$-members.
\end{lemma}

\begin{proof}
Call $(S,D)$ a \emph{dead end} if $S$ is an $L_0$-member, $D$ is a heavy component of $C\setminus S$,
and no $L_0$-member lies in $D$. For each dead end $(S,D)$ and each $y\in D\cap L_0$, send mass $1$ from
$y$ to $r(S)$; both lie in $L_0$.

\emph{Each vertex sends at most $1$.} Let $y\in D\cap L_0$ and $y\in D'\cap L_0$ for dead ends $(S,D)$
and $(S',D')$ with $S\ne S'$; distinct dead ends with $S=S'$ have disjoint $D$. Since $S'$ is an
$L_0$-member, $S'\not\subseteq D$, so by (S1) $S'$ lies in a component of $C\setminus S$ other than
$D$; likewise $S$ lies in a component of $C\setminus S'$ other than $D'$. Take a shortest path in $C$
from $y$ to $S\cup S'$, and say that it ends in $S$. Its other vertices form a connected subset of
$C\setminus S'$ containing $y\in D'$, so they lie in $D'$, and the last of them is adjacent to $S$.
Since $S$ is connected and disjoint from $S'$, it lies in $D'$, a contradiction. The case of $S'$ is
symmetric.

\emph{The mass received is infinite.} At $r(S)$, for a dead end $(S,D)$, the mass received is at least
$|D\cap L_0|$, which is infinite by Lemma~\ref{lem:F2}, because $D$ is a heavy cluster of $\omega^S$
and $L_0$ is a slab.

If dead ends existed with positive probability, then $\rho$ would be the representative of one with
positive probability, and~\eqref{eq:MTP-class} would fail. For the last claim, let $S_1\subseteq D$ be
an $L_0$-member. At most one of the at least three heavy components of $C\setminus S_1$ contains $S$, and
by (S2) the others lie in $D\setminus S_1$. One of them, $D_1$, contains an $L_0$-member $S_2$.
Iterating gives $D\supset D_1\supset D_2\supset\cdots$ with $S_{j+1}\subseteq D_j$ and $S_j\cap
D_j=\varnothing$, so the $S_j$ are distinct.
\end{proof}

\paragraph{The graph $\Gamma_\cW$.} Fix a class $L_0$; everything below is done inside the set of
$L_0$-members, simultaneously for all classes. Let $\Gamma_\cW$ be the graph on the $L_0$-members in
which $S\ne S'$ are adjacent if they lie in one cluster $C$ and some path $(z_0,\dots,z_k)$ in $G[C]$
has $z_0\in S$, $z_k\in S'$, and $z_1,\dots,z_{k-1}$ in no $L_0$-member.

\begin{lemma}[Cut sets]\label{lem:T1}
Let $S$ be an $L_0$-member with cluster $C$. Two $L_0$-members $S',S''\ne S$ contained in $C$ are joined
in $\Gamma_\cW\setminus S$ if and only if they lie in one component of $C\setminus S$. Every component of
$\Gamma_\cW\setminus S$ consisting of members in $C$ is adjacent to $S$ in $\Gamma_\cW$, and at least
three of them are infinite.
\end{lemma}

\begin{proof}
If $S',S''$ lie in a component $D$ of $C\setminus S$, take a path $\pi$ in $D$ from $S'$ to $S''$. Put
$T_0=S'$; given $T_j\ne S''$, let $T_{j+1}$ be the first $L_0$-member that $\pi$ meets after its last
visit to $T_j$. The piece of $\pi$ in between gives an edge $T_j\sim T_{j+1}$ of $\Gamma_\cW$, and $\pi$
does not return to $T_0,\dots,T_j$, so the $T_j$ are distinct and the process stops at $S''$. Each
$T_j$ is connected, meets $D$ and is disjoint from $S$, so $T_j\subseteq D$ and $T_j\ne S$. Conversely,
a path in $\Gamma_\cW\setminus S$ gives a path in $C\setminus S$, because members are connected and the
interior of a path defining an edge of $\Gamma_\cW$ meets no $L_0$-member, in particular not $S$.

Let $I$ be a component of $\Gamma_\cW\setminus S$ of members in $C$, corresponding to a component $D$ of
$C\setminus S$; let $S'\in I$ minimize the distance in $G[C]$ to $S$, and let $(z_0,\dots,z_k)$ be a
shortest path in $G[C]$ from $S$ to $S'$. Its vertices after $z_0$ avoid $S$ and form a connected subset
of $C\setminus S$ ending in $D$, so they lie in $D$. If some $z_j$ with $0<j<k$ lay in an $L_0$-member
$T$, then $T\subseteq D$, so $T\in I$, and $T$ would be closer to $S$ than $S'$. So $S\sim S'$. By
Lemma~\ref{lem:53s} each of the at least three heavy components of $C\setminus S$ contains infinitely
many $L_0$-members.
\end{proof}

\paragraph{The forest $F$.} For each $L_0$-member $S$ and each component $I$ of $\Gamma_\cW\setminus S$
adjacent to $S$, put an arc $S\to S'$, where $S'$ is the member of $I$ at minimal distance from $S$ in
$G[C]$ with the smallest $\xi_2$; there are finitely many at that distance, members being disjoint. By
the proof of Lemma~\ref{lem:T1} each arc is an edge of $\Gamma_\cW$. Let $M$ be the simple graph
underlying these arcs. The out-degree of $S$ is at most $DK$ by (S3). Sending mass $1$ from $r(S)$ to
$r(S')$ along each arc, \eqref{eq:MTP-class} gives $\E[\text{in-degree at }\rho]\le e^{t_0}DK$, so
almost surely all in-degrees are finite and $M$ is locally finite.

\begin{lemma}[{Cycles; \cite[proof of Theorem~5.5]{Tim06}}]\label{lem:T2}
Every finite $2$-connected subgraph of $M$ with at least three vertices is a cycle. Distinct cycles of
$M$ share at most one vertex, and each edge lies in at most one cycle.
\end{lemma}

\begin{proof}
Let $X$ be such a subgraph, and suppose that $S\in V(X)$ is the tail of two arcs $S\to S_1$, $S\to S_2$
with edges in $X$. By construction $S_1$ and $S_2$ lie in different components of
$\Gamma_\cW\setminus S$. But $X\setminus S$ is connected and contained in $M\setminus S\subseteq
\Gamma_\cW\setminus S$, a contradiction. So each vertex of $X$ is the tail of at most one arc whose edge
lies in $X$, and every edge of $X$ comes from such an arc, so $|E(X)|\le|V(X)|$. Minimum degree at
least $2$ gives $|E(X)|\ge|V(X)|$, with equality only if $X$ is $2$-regular, that is, a cycle. Two
distinct cycles sharing two vertices have a $2$-connected union that is not a cycle, and two cycles
through one edge share its endpoints.
\end{proof}

Delete from each cycle of $M$ its edge with the smallest $\xi_4$, and call the result $F$.

\begin{lemma}[The forest]\label{lem:T3}
$F$ is a locally finite forest on the $L_0$-members, every vertex has $F$-degree at least $3$, every
component is infinite, and every edge of $F$ joins two members of one cluster.
\end{lemma}

\begin{proof}
A cycle of $F$ would be a cycle of $M$ that lost an edge. Let $S$ be an $L_0$-member, $I$ one of the at
least three components of $\Gamma_\cW\setminus S$ adjacent to $S$ (Lemma~\ref{lem:T1}), and $S\to S_I$
its arc. If the edge $SS_I$ was deleted, it lies in a cycle through $S$, whose other edge at $S$ joins
$S$ to a vertex $a$; the rest of the cycle joins $a$ to $S_I$ in $M\setminus S\subseteq
\Gamma_\cW\setminus S$, so $a\in I$, and the edge $Sa$ lies in no other cycle (Lemma~\ref{lem:T2}), so it
survives. Either way $S$ has an edge of $F$ into $I$, and these edges are distinct for distinct $I$. A
forest with all degrees in $[3,\infty)$ has only infinite components, and edges of $\Gamma_\cW$ join
members of one cluster.
\end{proof}

\paragraph{Cells and the forest $\Phi$.} A member $S$ is \emph{marked} if $m(S)=1$. For an
$L_0$-member $S$ let $s(S)$ be the marked $L_0$-member at minimal $F$-distance from $S$ with the
smallest $\xi_3$. It exists almost surely, since components of $F$ are infinite and the marks are
independent of $F$, and ties involve finitely many members because $F$ is locally finite. The
\emph{cell} of a marked $S$ is $\mathrm{cell}(S)=\{S':s(S')=S\}$.

\begin{lemma}[Cells]\label{lem:B}
Almost surely cells are $F$-connected and finite, and
\[
\E\bigl[|\mathrm{cell}(S)|;\ \rho=r(S),\ S\text{ marked}\bigr]\ge e^{-t_0}\,\Pp(\rho\in r(\cW))
=(e^{t_0}\eps_1)^{-1}\,\Pp(\rho\in r(\cW_{\mathrm{marked}})),
\]
where $\cW_{\mathrm{marked}}$ is the set of marked members.
\end{lemma}

\begin{proof}
Let $s(S')=S$ at $F$-distance $j\ge1$, and let $S''$ be the neighbour of $S'$ on the $F$-geodesic to $S$.
For every marked $T$, $d_F(S'',T)\ge d_F(S',T)-1\ge j-1=d_F(S'',S)$, so $S$ is a nearest mark of $S''$.
Any other nearest mark $T$ of $S''$ has $d_F(S',T)\le j$, so it is a nearest mark of $S'$ and
$\xi_3(S)<\xi_3(T)$. Hence $s(S'')=S$, and by induction the cell is $F$-connected. Now let every
$L_0$-member $S'$ send mass $1$ from $r(S')$ to $r(s(S'))$. The mass sent from $\rho$ is
$\1\{\rho\in r(\cW)\}$, and the mass received is $|\mathrm{cell}(S)|$ on $\{\rho=r(S),\ S\text{
marked}\}$. By~\eqref{eq:MTP-class} the expected mass received is at most $e^{t_0}$, so cells are finite,
and at least $e^{-t_0}\Pp(\rho\in r(\cW))$. The marks are independent of the members and their
representatives, so $\Pp(\rho\in r(\cW_{\mathrm{marked}}))=\eps_1\Pp(\rho\in r(\cW))$.
\end{proof}

Let $\Phi$ be the graph on $\{r(S):S\text{ a marked member}\}$ in which $r(S)$ and $r(S')$ are adjacent
when some edge of $F$ joins $\mathrm{cell}(S)$ to $\mathrm{cell}(S')$; its edges join vertices of one
class of the $1$-partition.

\begin{lemma}\label{lem:Phi}
$\Phi$ is a forest, every edge of $\Phi$ joins two vertices of one bad cluster, and
$\E\deg_\Phi(\rho)\ge(2e^{t_0}+2)\,\Pp(\rho\in V(\Phi))$.
\end{lemma}

\begin{proof}
Contracting the connected cells of a forest gives a forest. If $Q$ is a finite subtree of $F$ with all
$F$-degrees at least $3$, then the number of edges of $F$ leaving $Q$ is
$\sum_{S\in Q}\deg_F(S)-2(|Q|-1)\ge|Q|+2$, and distinct leaving edges lead to distinct cells, since
otherwise $F$ would contain a cycle. So $\deg_\Phi(r(S))\ge|\mathrm{cell}(S)|+2$, and
Lemma~\ref{lem:B} with $(e^{t_0}\eps_1)^{-1}=2e^{t_0}$ gives the bound. Cells consist of members of one
cluster (Lemma~\ref{lem:T3}), and members lie in bad clusters.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:55s}]
Suppose not. Lemmas~\ref{lem:E} and~\ref{lem:S} give $\Pp(\cW\ne\varnothing)>0$, so
$\Pp(\rho\in r(\cW))>0$ and $\Pp(\rho\in V(\Phi))=\eps_1\Pp(\rho\in r(\cW))>0$. Let $\omega_{\mathrm{bad}}$
be the union of the bad clusters, and let $(\cP_i)$ be as in Lemma~\ref{lem:levels-exhaust},
independent of everything else. For a class $\mathcal A$ of $\cP_i$ let $L_{\mathcal A}$ be the union
of its levels; every component of $G[\omega_{\mathrm{bad}}\cap L_{\mathcal A}]$ is finite, by badness.
Let $x,y\in V(\Phi)$ lie in one class of $R_i$ if they lie in one component of
$G[\omega_{\mathrm{bad}}\cap L_{\mathcal A}]$ for some class $\mathcal A$, and let $R_i\subseteq\Phi$
consist of the edges of $\Phi$ inside these classes. Then $R_i$ is an equivariant forest with finite
components and edges inside classes of the $1$-partition, so by Lemma~\ref{lem:forest-degree}
\begin{equation}\label{eq:Ri}
\E\deg_{R_i}(\rho)\le2e^{t_0}\,\Pp(\rho\in V(\Phi))\qquad\text{for every }i.
\end{equation}
Fix $x,y\in V$. On $\{xy\in\Phi\}$ let $\pi$ be the first path, in a fixed enumeration, from $x$ to $y$
in $G[C]$, where $C$ is their common bad cluster, and let $\Lambda(\pi)$ be its finite set of heights.
If $\Lambda(\pi)$ lies in one class $\mathcal A$ of $\cP_i$, then $\pi$ lies in
$\omega_{\mathrm{bad}}\cap L_{\mathcal A}$, so $xy\in R_i$. Since $(\cP_i)$ is independent of the rest,
\[
\Pp(xy\in\Phi\setminus R_i)\le\E\Bigl[\1\{xy\in\Phi\}\min\Bigl\{1,\sum_{\lambda,\lambda'\in\Lambda(\pi)}
\Pp(\lambda,\lambda'\text{ lie in different classes of }\cP_i)\Bigr\}\Bigr]\to0
\]
by dominated convergence. Writing $\E\deg_{R_i}(\rho)=\sum_{o'\in\cO}\nu(o')\sum_y\Pp(o'y\in R_i)$,
Fatou's lemma and Lemma~\ref{lem:Phi} give
$\liminf_i\E\deg_{R_i}(\rho)\ge\E\deg_\Phi(\rho)>2e^{t_0}\,\Pp(\rho\in V(\Phi))$,
contradicting~\eqref{eq:Ri}.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:level-components}}\label{app:level-components}

\begin{proof}[Proof of Lemma~\ref{lem:level-components}]
For a group $\Gamma'$ of automorphisms and vertices $x,y$, write $\Gamma'_x=\{\gamma\in\Gamma':\gamma
x=x\}$ and $\Gamma'_xy=\{\gamma y:\gamma\in\Gamma'_x\}$. Let $\Lambda=\{\gamma\in\Gamma:\gamma
H_L=H_L\}$. An element of $\Lambda$ shifts heights by a constant $s$ by (H2) and preserves the finite
set of heights of $H_L$, so $s=0$. Conversely, if $x,y\in H_L$ and $y=\gamma x$ with $h(y)=h(x)$, then
$\gamma$ has shift $0$, preserves every level and hence $G[L]$, and maps the component of $x$ to that
of $y$, so $\gamma\in\Lambda$. In particular $\Gamma_x\subseteq\Lambda$ for $x\in H_L$, and the
$\Lambda$-orbits in $H_L$ are the sets $\Gamma x\cap\{h=h(x)\}\cap H_L$, finitely many. For $x\in H_L$
and $y\in\Lambda x$ we have $\Lambda_xy=\Gamma_xy=\Stab_xy$, and $\Delta(x,y)=|\Stab_yx|/|\Stab_xy|$
because $[x]=[y]$, while $\Delta(x,y)=1$ by (H1); so $|\Lambda_xy|=|\Lambda_yx|$. The restriction
$\Lambda'$ of $\Lambda$ to $H_L$ is therefore a quasi-transitive unimodular group of automorphisms of
the simple graph $H_L$, in the sense of~\cite[p.~280]{LP16}. Then $\Gamma'=\Aut(H_L)\supseteq\Lambda'$
is quasi-transitive and unimodular~\cite[Exercise~8.8]{LP16}: for $x,y$ in one $\Gamma'$-orbit, the
mass-transport principle for $\Lambda'$~\cite[Corollary~8.11]{LP16}, applied to
$f(u,v)=\1\{(u,v)\in\Gamma'(x,y)\}$, gives
$\sum_{o\in\cO'\cap\Gamma'x}\mu(o)\bigl(|\Gamma'_xy|-|\Gamma'_yx|\bigr)=0$, where $\cO'$ is a set of
$\Lambda'$-orbit representatives and the weights $\mu(o)$ are positive, so
$|\Gamma'_xy|=|\Gamma'_yx|$. The orbits of $\Gamma'$ are infinite, so Bernoulli($p$) site percolation on
$H_L$ is ergodic~\cite[Proposition~7.3]{LP16}, and by
Newman--Schulman (Section~\ref{sec:prelim}) its number of infinite clusters is almost surely a constant,
here at least $2$, hence infinite. By Proposition~\ref{prop:BK}, $H_L$ is nonamenable. The site case
of~\cite[Theorem~8.21]{LP16}, which Lyons and Peres state with the remark that ``the proof for site
percolation is similar'' (see also~\cite[Theorem~1.1 and p.~1349]{BLPS99a}) and which we use as a cited input, gives $\theta^{H_L}(\ps(H_L))=0$; since
$H_L$ percolates at $p$, $p>\ps(H_L)$. Finally $\ps(H_L)\ge\ps(G)$ because $H_L\subseteq G$.
\end{proof}

\section{Remarks on~\texorpdfstring{\cite{Tim06}}{Tim\'ar's paper}}\label{app:timar}

The four steps of~\cite{Tim06} referred to in Remark~\ref{rem:timar} are the following.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item The first assertion of~\cite[Lemma~5.3]{Tim06}, that when there are infinitely many heavy
clusters every heavy cluster contains infinitely many encounter points, is justified there by
insertion tolerance, and the lemma is said to have the same proof as a similar lemma
in~\cite{BLPS99a}. There, insertion tolerance (via Burton and Keane) is used only to show that the set of
encounter points of $\omega$ is nonempty~\cite[Section~4]{BLPS99a}, and the mass-transport principle then
gives encounter points in every branch at an encounter point~\cite[Lemma~4.2]{BLPS99a}; Benjamini, Lyons,
Peres and Schramm remark that in the nonunimodular case it was not known whether, for $p\in(p_c,p_u)$,
every infinite cluster contains infinitely many encounter points~\cite[Remark~5.1]{BLPS99a}. Insertion tolerance produces encounter points in a
cluster obtained by merging, and merging a bad cluster with a good one gives a good cluster; we could
not verify the assertion when exactly one heavy cluster is bad and infinitely many are good. Lyons and Peres make a related general observation
about tolerance arguments: insertion and deletion tolerance give that at least one infinite cluster has
a furcation, and they derive statements about every cluster from the mass-transport principle on
unimodular graphs~\cite[Section~8.6]{LP16}. The statement of~\cite[Theorem~5.5]{Tim06} refers to every
infinite component; since light clusters are always bad, we read it, as its proof does, for heavy
components. That proof needs encounter points in the union of the bad heavy clusters, which, when there is exactly one, means in that cluster. Theorem~\ref{thm:55s} proves only
that there are at most two bad heavy clusters, and Corollary~\ref{cor:Nbad} at most one; two good
clusters suffice for the corollaries (Corollary~\ref{cor:two-good}).
\item In the proof of~\cite[Theorem~4.3]{Tim06}, the sentence ``Clearly, there is also a uniform
choice'' asserts that the parameters chosen for one vertex work for all vertices below it. When the
group $A$ of Lemma~\ref{lem:levels-exhaust} has rank $1$, the vertices of a generation lie at
finitely many offsets from the separating levels and this is clear. When it has rank at least $2$
the offsets take infinitely many values, and~\cite[Lemma~4.2]{Tim06} concerns one fixed sequence of
separating sets; we could not derive the uniform choice from its statement. The argument of its
proof, applied to all separating slabs at mutual distance at least $1$, gives the uniform bound, which
is Lemma~\ref{lem:L2}.
\item In the proof of~\cite[Corollary~5.6]{Tim06}, $L_3$ is chosen so that $L=L_1\cup L_2\cup L_3$ ``is
connected'', where a union of levels stands for the subgraph it induces. We could not verify that such
an $L_3$ exists in general. Corollary~\ref{cor:two-good} uses instead the component of $G[L]$ that
contains a path joining the two infinite pieces.
\item In the construction of bags in the proof of~\cite[Theorem~5.5]{Tim06}, ties are broken ``by a
random uniform choice''. Made separately at each vertex, such a choice can disconnect a bag: in a tree
containing a path $a,b,c,T_1$ and a path $b,d,T_2$, with $T_1,T_2$ marked and no other marked vertex
within distance $3$ of $a$, both $a$ and $b$ are equidistant from $T_1$ and $T_2$, and $a$ may choose
$T_1$ while $b$ chooses $T_2$; then the bag of $T_1$ contains $a$ but not $b$, through which the tree
path from $a$ to $T_1$ passes. Connectedness of the bags is what gives $\deg_\Phi\ge|\mathrm{cell}|+2$ and makes $\Phi$ a forest.
Lemma~\ref{lem:B} breaks ties by one label attached to each marked member.
\end{enumerate}

\section{Proofs for Section~\ref{sec:further}}\label{app:further}

This appendix proves the results of Section~\ref{sec:further}, in the order of its subsections.

\subsection{Proofs for Section~\ref{sec:continuity}}\label{app:continuity}

\begin{proof}[Proof of Proposition~\ref{prop:continuity}]
(a) Let $f_n(p)=\Pp_p(|C_x|\ge n)$. The event depends only on the sites of $B(x,n-1)$
(Lemma~\ref{lem:basic}(f)), so $f_n$ is a nondecreasing polynomial in $p$, and
$\theta_x=\inf_nf_n$ is nondecreasing. For $p<1$ and $h\downarrow0$,
$\theta_x(p)\le\theta_x(p+h)\le f_n(p+h)\to f_n(p)$ for every $n$; letting $n\to\infty$ gives
right-continuity.

(b) Use the monotone coupling, in which a vertex $z$ is open at level $p$ if and only if $U_z<p$,
for independent uniform variables $U_z$ on $[0,1]$. The events $A_p=\{|C_x(p)|=\infty\}$ increase in
$p$, so $\theta_x(p)-\lim_{q\uparrow p}\theta_x(q)=\Pp\bigl(A_p\setminus\bigcup_{q<p}A_q\bigr)$. Fix
$p\in(p_c,1]$ and $p_1\in(p_c,p)$. For every $q>p_c$ there is almost surely an infinite cluster at
level $q$, since existence is a tail event (Lemma~\ref{lem:basic}(b)) of positive probability. By
the merging theorem~\cite[Theorem~7.21]{LP16}, which is stated for quasi-transitive graphs and whose
proof treats site percolation ``in an identical manner''~\cite[p.~257]{LP16}, almost surely every
infinite cluster at level $p$ contains an infinite cluster at level $p_1$; for $p=1$ this is trivial,
since $C_x(1)=V$. On $A_p$ choose such an infinite cluster $C_1\subseteq C_x(p)$ at level $p_1$, a
vertex $y\in C_1$ and a path $\pi$ from $x$ to $y$ that is open at level $p$. Then
$s=\max(p_1,\max_{z\in\pi}U_z)<p$, because $\pi$ is finite and $U_z<1$ almost surely. For
$q\in(s,p)$ the path $\pi$ is open at level $q$ and $C_1$ lies in one cluster at level $q$, so $A_q$
holds. Hence $\Pp(A_p\setminus\bigcup_{q<p}A_q)=0$.

(c) This is the definition of $p_c$.

By (a)--(c), $\theta_x$ is continuous on $[0,p_c)$ and on $(p_c,1]$. Since $p_c\ge1/D>0$
(Lemma~\ref{lem:basic}(a)), the left limit at $p_c$ is $0$. If $p_c<1$, then $\theta_x$ is
right-continuous at $p_c$, so it is continuous there if and only if $\theta_x(p_c)=0$. If $p_c=1$,
both sides of the equivalence fail, since $\theta_x(1)=1$. For the listed graphs $p_c<1$ (a
hypothesis of Theorem~\ref{thm:main} and a conclusion of Theorem~\ref{thm:HH}) and
$\theta_x(p_c)=0$. Finally $p_u\ge p_c$, so continuity at $p_u$ is included.
\end{proof}

\subsection{Proofs for Section~\ref{sec:sharpness}}\label{app:sharpness}

Here and in the rest of this appendix, $G$, $\Gamma$ and the notation are those of
Section~\ref{sec:sharpness}.

\begin{proof}[Proof of Lemma~\ref{lem:DT}]
(a) For $u=\gamma r$ with $r\in\cO$ and $\gamma\in\Gamma$, put $S_u=\gamma S_r$ for one such $\gamma$;
then $\varphi_c(u,S_u)<1/(2D)$ and $|S_u|\le s:=\max_r|S_r|$. Fix a finite set $W\subseteq V$, let
$\tau^W(u,x)$ be the probability of an open path from $u$ to $x$ inside $W$, and put
$\chi^W(u)=\sum_{x\in W}\tau^W(u,x)$ and $M_W=\sup_u\chi^W(u)\le|W|$. Let $x\in W\setminus S_u$, take
a self-avoiding open path $u=z_0,\dots,z_m=x$ in $W$, let $j$ be the first index with $z_j\notin S_u$,
and put $y=z_j\in\partial S_u$. Then $z_0,\dots,z_{j-1}$ is an open path in $S_u$ from $u$ to a
neighbour of $y$; $y$ is open; and if $y\ne x$, then $z_{j+1},\dots,z_m$ is an open path in $W$ from a
neighbour $w$ of $y$ to $x$. These three events occur on disjoint sets of sites, so the van den
Berg--Kesten inequality~\cite{vdBK85}, which holds for product measures on finitely many sites with
arbitrary marginals, gives
\[
\tau^W(u,x)\le\sum_{y\in\partial S_u}\Pp_c\bigl(u\lr N(y)\text{ in }S_u\bigr)\,c_{i(y)}
\Bigl[\1\{y=x\}+\sum_{w\sim y}\tau^W(w,x)\Bigr].
\]
Summing over $x\in W\setminus S_u$ and bounding each term with $x\in S_u$ by $1$,
\[
\chi^W(u)\le s+\varphi_c(u,S_u)\,(1+DM_W)\le s+\frac{1+DM_W}{2D}.
\]
Taking the supremum over $u$ gives $M_W\le2s+1/D$. As $W\uparrow V$, $\tau^W\uparrow\tau_c$, because every
connection has a finite witness, so $\chi_u(c)\le2s+1$ for every $u$.

(b) First, $\chi_u(a)=\infty$ for every $u$: Harris's inequality gives
$\tau_a(u,y)\ge\tau_a(u,x)\tau_a(x,y)$, and $\tau_a(u,x)\ge a_{\min}^{d(u,x)+1}>0$. By (a), some
$r\in\cO$ has $\varphi_a(r,S)\ge1/(2D)$ for every finite $S\ni r$. Fix this $r$ and $n\ge1$, let
$S(r,n+1)=\{z:d(r,z)=n+1\}$ as in Appendix~\ref{app:BK}, and let $A_n=\{r\lr S(r,n+1)\}$. This
event depends only on the sites of $B(r,n+1)$, and $F_n(c):=\Pp_c(A_n)$. For a site $y$, let
$\mathrm{Piv}_y$ be the event, which does not depend on the state of $y$, that $A_n$ holds when $y$ is
open and fails when $y$ is closed.

\emph{Claim.} For every $c\in(0,1]^k$,
\[
\sum_{y\in B(r,n+1)}c_{i(y)}\Pp_c(\mathrm{Piv}_y)\ge\min\Bigl(c_{i(r)},\ \inf_S\varphi_c(r,S)\Bigr)
\bigl(1-F_n(c)\bigr),
\]
the infimum being over the sets $S$ with $r\in S\subseteq B(r,n)$.

For $z\in B(r,n+1)$ write $z\leadsto$ if there is a path $z=z_0,z_1,\dots,z_m$ in $B(r,n+1)$, with
$m\ge0$ and $z_m\in S(r,n+1)$, whose vertices $z_1,\dots,z_m$ are open; the state of $z$ itself does
not matter. Let $\cS$ be the set of $z\in B(r,n)$ for which $z\leadsto$ fails: the vertices of $B(r,n)$
that would not be joined to $S(r,n+1)$ inside $B(r,n+1)$ even if they were opened.
\begin{itemize}
\item \emph{For each $S\subseteq B(r,n)$, the event $\{\cS=S\}$ depends only on the sites outside
$S$.} Let $\omega,\omega'$ agree off $S$, with $\cS(\omega)=S$. If $z\in B(r,n)\setminus S$, then the
open vertices $z_1,\dots,z_m$ of a $\leadsto$-path of $z$ in $\omega$ satisfy $z_i\leadsto$ through the
rest of the path, so they lie outside $S$ and the path works in $\omega'$. If some $z\in S$ had a
$\leadsto$-path in $\omega'$, let $j$ be the last index with $z_j\in S$; then $j<m$, and
$z_{j+1},\dots,z_m$ lie outside $S$ and are open in $\omega$, so $z_j\leadsto$ in $\omega$, which
contradicts $z_j\in\cS(\omega)$. So $\cS(\omega')=S$.
\item \emph{Boundary vertices are closed and pivotal.} Let $y\in\partial\cS$, and $s\in\cS$ with
$s\sim y$. Then $y\in B(r,n+1)$ and $y\leadsto$ (with $m=0$ if $y\in S(r,n+1)$). If $y$ were open,
$s$ followed by a $\leadsto$-path of $y$ would give $s\leadsto$; so $y$ is closed. On
$\{r\lr N(y)\text{ in }\cS\}$ the event $A_n$ fails, since $A_n$ would give $r\leadsto$, while opening
$y$ joins $r$, through $y$ and a $\leadsto$-path of $y$, to $S(r,n+1)$. So
$\mathrm{Piv}_y\cap\{y\text{ closed}\}$ holds.
\item \emph{The root.} If $r\notin\cS$ and $A_n$ fails, then $r\leadsto$ through open
$z_1,\dots,z_m$ with $m\ge1$, so $r$ is closed and opening it gives $A_n$:
$\mathrm{Piv}_r\cap\{r\text{ closed}\}$ holds.
\end{itemize}
Since $\mathrm{Piv}_y$ does not depend on the state of $y$,
$\Pp(\mathrm{Piv}_y)\ge\Pp(\mathrm{Piv}_y,\ y\text{ closed})$. The complement of $A_n$ is the disjoint
union of $\{r\notin\cS\}\setminus A_n$ and $\{r\in\cS\}$, and for $S\ni r$ the events $\{\cS=S\}$ and
$\{r\lr N(y)\text{ in }S\}$ are independent, as they depend on the sites outside and inside $S$.
Using the root for $y=r$, and for $y\ne r$ the boundary vertices of the sets $S\ni r$,
\[
\sum_yc_{i(y)}\Pp_c(\mathrm{Piv}_y)\ge c_{i(r)}\Pp_c\bigl(r\notin\cS,\ A_n^c\bigr)
+\sum_{S\ni r}\Pp_c(\cS=S)\,\varphi_c(r,S)\ge\min\Bigl(c_{i(r)},\inf_S\varphi_c(r,S)\Bigr)\Pp_c(A_n^c),
\]
which proves the claim.

\emph{Integration.} Let $c^u=a+u(b-a)$ for $u\in[0,1]$, and $g(u)=1-F_n(c^u)$. Since $\Pp_c(A_n)$ is a
multilinear polynomial in the individual probabilities of the sites of $B(r,n+1)$, whose partial
derivatives are $\Pp_c(\mathrm{Piv}_y)$,
\[
-g'(u)=\sum_y(b-a)_{i(y)}\Pp_{c^u}(\mathrm{Piv}_y)\ge\delta\sum_yc^u_{i(y)}\Pp_{c^u}(\mathrm{Piv}_y)
\ge\delta m_0\,g(u),\qquad m_0=\min\bigl(a_{\min},1/(2D)\bigr),
\]
by $c^u\le\1$, the claim, $c^u_{i(r)}\ge a_{\min}$ and $\varphi_{c^u}(r,S)\ge\varphi_a(r,S)\ge1/(2D)$.
Hence $1-F_n(b)=g(1)\le e^{-\delta m_0}$. As $n\to\infty$ the events $A_n$ decrease to
$\{|C_r|=\infty\}$ by local finiteness, so $\theta_r(b)\ge1-e^{-\delta m_0}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sharpness}]
If $\chi_x(a)=\infty$, Lemma~\ref{lem:DT}(b) gives $\theta_r(b)>0$ for some $r$. For the last
assertion take $a=p\1$ and $b=p'\1$ with $p<p'<\ps(G)$; the case $p=0$ is trivial.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:chi}]
As in the proof of Lemma~\ref{lem:DT}(b), $\chi_x(q)<\infty$ for one $x$ gives it for every $x$. For
$r\in\cO$, a vertex $y\in\partial B(r,n)$ is at distance $n+1$ from $r$, so its neighbours in
$B(r,n)$ are at distance $n$, and
\[
\varphi_q(r,B(r,n))\le\sum_{d(r,y)=n+1}\ \sum_{w\sim y,\ d(r,w)=n}\tau_q(r,w)\le D\sum_{d(r,w)=n}\tau_q(r,w),
\]
which tends to $0$ as $n\to\infty$, because the sum over all $n$ is $\chi_r(q)<\infty$. Fix $n$ with
$\varphi_q(r,B(r,n))<1/(4D)$ for every $r\in\cO$. Each $\varphi_c(r,B(r,n))$ is a polynomial in $c$,
so $\varphi_{q+\eps\1}(r,B(r,n))<1/(2D)$ for small $\eps>0$, and Lemma~\ref{lem:DT}(a) gives
$\chi(q+\eps\1)<\infty$; then all clusters are finite almost surely at $q+\eps\1$. If
$q\notin\cP$ lies in the closure of $\cP$, then $q+\eps\1\in\cP$ for every $\eps>0$ with
$q+\eps\1\in(0,1)^k$, because some $q'\in\cP$ satisfies $q'\le q+\eps\1$ and $\cP$ is an up-set; so
$\chi_x(q)=\infty$. Finally, take $\Gamma=\Aut(G)$. Then $\ps\ge1/D>0$ and $p\1\in\cP$ for $\ps<p<1$, so $\ps\1$
lies in the closure of $\cP$; if it lies in $\cP$, then $\theta_x(\ps)>0$ for every $x$
(Lemma~\ref{lem:basic}(d)), and the assertion is trivial.
\end{proof}

\subsection{Proofs for Section~\ref{sec:openness}}\label{app:openness}

\begin{proof}[Proof of Corollary~\ref{cor:curves}]
If $p(t_c)\in\cP$, then by openness and continuity $p(t)\in\cP$ for some $t<t_c$, which contradicts
the definition of $t_c$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mixed}]
Let $\tilde G$ be the subdivision of $G$: its vertex set is $V\sqcup\{m_e:e\in E\}$, and the midpoint
$m_e$ is adjacent to the two endpoints of $e$. Mixed configurations on $G$ correspond bijectively to
site configurations on $\tilde G$, with $m_e$ open if and only if $e$ is, and the mixed cluster of
$x\in V$ is the intersection with $V$ of the site cluster of $x$ in $\tilde G$. A site cluster of
$\tilde G$ with at least two vertices has at most $1+D$ times as many vertices as its trace on $V$,
since each of its midpoints is adjacent to a vertex of $V$ in it; so it is infinite if and only if its
trace is. The group $\Gamma=\Aut(G)$ acts on $\tilde G$ with orbits the vertex orbits and the edge
orbits of $G$, finitely many because the degrees are bounded, and the parameter vector is constant on
these orbits. So the corollary is Theorem~\ref{thm:open} for $(\tilde G,\Gamma)$, once the hypotheses
are transferred.
\begin{itemize}
\item \emph{Growth.} For $x,y\in V$, $d_{\tilde G}(x,y)=2d_G(x,y)$, and every midpoint is adjacent to
$V$. Hence $|B_G(x,r)|\le|B_{\tilde G}(x,2r)|\le|B_{\tilde G}(x,2r+1)|\le(1+D)|B_G(x,r)|$ for $x\in V$,
and a ball of $\tilde G$ centred at a midpoint lies in the ball of radius one larger centred at an
endpoint. So polynomial scales, $\log V_+(r)=o(r)$ and exponential growth pass from $G$ to $\tilde G$.
\item \emph{Amenability.} For finite nonempty $K\subseteq V$, let $\tilde K$ consist of $K$ and the
midpoints of the edges with both endpoints in $K$. The edges of $\tilde G$ leaving $\tilde K$ are the
edges $\{x,m_e\}$ with $x\in K$ and $e$ an edge with exactly one endpoint in $K$, so
$|\partial_E\tilde K|=|\partial_EK|$, while $|\tilde K|\ge|K|$.
\item \emph{Unimodularity.} By~\cite[Theorem~8.10]{LP16} there are weights $\mu>0$ on the vertices
of $\tilde G$ with $\mu_x/\mu_y=|\Gamma_xy|/|\Gamma_yx|$ for all $x,y$, and $\Gamma$ is unimodular on
$\tilde G$ if and only if $\mu$ is constant on its orbits~\cite[p.~282]{LP16}. The right side is
invariant under $(x,y)\mapsto(\gamma x,\gamma y)$, so $\mu_{\gamma y}/\mu_y=\mu_{\gamma x}/\mu_x$ for all
$x,y$ and $\gamma\in\Gamma$. For $x,y\in V$ the sets $\Gamma_xy$ are those of $G$, so if $\Aut(G)$ is
unimodular, then $\mu_{\gamma x}=\mu_x$ for $x\in V$, hence $\mu_{\gamma y}=\mu_y$ for every vertex $y$
of $\tilde G$.
\item \emph{Return probabilities.} $\tilde G$ is bipartite, so its odd return probabilities vanish.
From $x\in V$, two steps of simple random walk on $\tilde G$ move to the midpoint of a uniform incident
edge and then to one of its endpoints with probability $1/2$ each. So the two-step chain on $V$ is
the lazy walk $(I+P_G)/2$, and \eqref{eq:HK} on $G$ and Hoeffding's inequality give
\[
p^{\tilde G}_{2n}(x,x)=\sum_{j=0}^n\binom nj2^{-n}p^G_j(x,x)
\le\Pp\bigl(\mathrm{Bin}(n,\tfrac12)<\tfrac n4\bigr)+e^{-c(n/4)^\gamma}\le e^{-n/8}+e^{-c(n/4)^\gamma}.
\]
For the midpoint $m$ of $\{u,w\}$, reversibility, with stationary measure the degree, and the
Cauchy--Schwarz inequality give
$p^{\tilde G}_{2n}(m,m)\le2\max_{a,b\in\{u,w\}}p^{\tilde G}_{2n-2}(a,b)\le2D^{1/2}\max_{a\in V}p^{\tilde
G}_{2n-2}(a,a)$. Moreover, $p^{\tilde G}_{2n}(v,v)$ is nonincreasing in $n$ for every $v$, because the
transition operator is a self-adjoint contraction on $\ell^2$ of the degree measure, and
$p^{\tilde G}_2(v,v)\le3/4$: it is $1/2$ for $v\in V$, and $(1/\deg u+1/\deg w)/2\le3/4$ for the midpoint
of $\{u,w\}$, since $G$ is infinite and connected. These bounds give \eqref{eq:HK} on $\tilde G$ with
the same $\gamma$ and a smaller constant $c'>0$.
\end{itemize}
Cases (1)--(3) of Theorem~\ref{thm:open} for $(\tilde G,\Gamma)$ give the first assertion. For the
second, the set of percolating pairs $(s,b)$ is the preimage of an open set under the continuous map
$(s,b)\mapsto(s,\dots,s,b,\dots,b)$, hence open, and counting paths gives $b_c(s)\ge1/D>0$. An
infinite mixed cluster with positive probability at $(s,b_c(s))$ would by openness give one at
$(s,b_c(s)-\eps)$ for some $\eps>0$, contradicting the definition of $b_c(s)$; and similarly for
$s_c(b)$.
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:open}.} Case (4) is the homogeneous statement: for $k=1$ the
parameter is a number $p$, the set $\cP$ is $(\ps,1)$ or $[\ps,1)$ (empty if $\ps=1$), and openness is
$\theta(\ps)=0$, which is Theorem~\ref{thm:main} or Theorem~\ref{thm:HH}. In cases (1)--(3), suppose
that $\cP$ is not open, so that some $q\in\cP$ has no neighbourhood in $\cP$. If $q-\eps\1\in\cP$ for
some $\eps>0$, then $\{q'\in(0,1)^k:q'>q-\eps\1\}$ is a neighbourhood of $q$ contained in $\cP$. Hence,
with $q^\eps:=q-\eps\1$ and $\eps_0:=q_{\min}/2$,
\begin{equation}\label{eq:star}
q\in\cP,\qquad\text{and}\qquad q^\eps\notin\cP\ \text{ for every }\eps\in(0,\eps_0].
\tag{$\star$}
\end{equation}
We derive a contradiction in each case. All parameters below lie in
$[q_{\min}/2,q_{\max}]^k\subset(0,1)^k$, and the following facts replace the homogeneous ones of
Lemma~\ref{lem:basic} and Section~\ref{sec:prelim}.
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=2.6em]
\item \emph{Continuity.} For an event $A$ depending on finitely many sites, $\eps\mapsto\Pp_{q^\eps}(A)$ is
a polynomial. In the monotone coupling, every finite open path at level $q$ is open at level $q^\eps$
for small $\eps$; so connection events and the events $\{|C_x|\ge n\}$ at level $q^\eps$ increase to
the same events at level $q$ as $\eps\downarrow0$, and $C_x(q^\eps)\uparrow C_x(q)$.
\item \emph{Correlation and finite energy.} Harris's inequality and the van den Berg--Kesten
inequality hold for product measures with arbitrary site probabilities. Prescribing the states of a
fixed finite set $F$ costs at most a factor $\min(q_{\min}/2,1-q_{\max})^{|F|}$.
\item \emph{Ergodicity.} The distance to a $\Gamma$-orbit is constant on $\Gamma$-orbits, so there is
$C_0$ such that every $\Gamma$-orbit meets every ball of radius $C_0$; in particular the orbits are
infinite. By~\cite[Lemma~7.4]{LP16} every $\Gamma$-invariant event is almost surely equal to a tail
event, so $\Pp_{q^\eps}$ is $\Gamma$-ergodic for $\eps\in[0,\eps_0]$ by Kolmogorov's $0$--$1$ law. The
proof of~\cite[Theorem~7.5]{LP16}, which uses only ergodicity, finite energy and infinite orbits,
then shows that the number $N_\infty$ of infinite clusters is almost surely a constant in
$\{0,1,\infty\}$. Finally $\theta:=\min_x\theta_x(q)>0$, by~\eqref{eq:star} and the argument of
Lemma~\ref{lem:basic}(d) with $p_c^\ell$ replaced by $q_{\min}^\ell$.
\end{enumerate}
The polynomial and intermediate cases also need the two-cluster bound and uniqueness for these
laws. These are
Lemmas~\ref{lem:two-cluster-orbit} and~\ref{lem:uniqueness-orbit} of Section~\ref{sec:openness}, which we
prove first.

\begin{proof}[Proof of Lemma~\ref{lem:two-cluster-orbit}]
We indicate the changes to the proofs of Lemma~\ref{lem:finite-AKN} and
Proposition~\ref{prop:two-cluster}. Let $F$ be a finite graph of maximum degree at most $D$, with site
probabilities $p_z\in[p_*,1)$, and put $\bar p_z=1-p_z$. Since $I_z$ does not depend on the state of
$z$, $\E[I_z\1\{z\text{ closed}\}]=(\bar p_z/p_z)\E[I_z\1\{z\text{ open}\}]$. With the deterministic
bounds $\1_{T_z}\le N_z-I_z$ for closed $z$ and $N_z-I_z\le\1\{z\text{ marked}\}$ for open $z$, this
gives
\[
p_z\Pp(T_z)\le p_z\E[N_z\1\{z\text{ closed}\}]-\bar p_z\E[N_z\1\{z\text{ open}\}]+p_z\bar p_z(1-e^{-h}).
\]
Summing over $z$, with $\sum_zp_zN_z\1\{z\text{ closed}\}=\sum_{K\text{ marked}}\sum_{z\in\partial K}p_z$
and $\sum_z\bar p_zN_z\1\{z\text{ open}\}=\sum_{K\text{ marked}}\sum_{z\in K}\bar p_z$,
\[
p_*\sum_z\Pp(T_z)\le\E\sum_{K\text{ marked}}\Bigl(\sum_{z\in\partial K}p_z-\sum_{z\in K}\bar p_z\Bigr)
+h|V(F)|.
\]
The exploration of $C_v$ queries the sites of $C_v\cup\partial C_v$, each answer being a fresh
Bernoulli$(p_z)$ bit, and the centred sum of the answers is
$Z_T=\sum_{z\in C_v}\bar p_z-\sum_{z\in\partial C_v}p_z$. So the summand above is $-Z_T\le|Z_T|$,
without the factor $1/p$ of the homogeneous proof, and since the increments have variance at most
$1/4$, Doob's inequality gives $\E\max_{j\le N}|Z_j|\le N^{1/2}$. The rest of the proof of
Lemma~\ref{lem:finite-AKN} is unchanged and gives $\sum_z\Pp(H^F_s(z))\le C_2'|V(F)|s^{-1/2}$ with
$C_2'=C_2'(D,p_*)$. The passage to a single vertex in the proof of
Proposition~\ref{prop:two-cluster} uses the $\Gamma$-orbit of $z$, the radius $C_0$ of (F3) and
$\Gamma$-invariance, with $F$ carrying the restricted site probabilities.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:uniqueness-orbit}]
The proof of Lemma~\ref{lem:uniqueness} applies, with Lemma~\ref{lem:two-cluster-orbit} for
$p_*=c_{\min}$ in place of Proposition~\ref{prop:two-cluster}, and with the factor $p^{k-1}$ of that
proof replaced by $\prod_{i<k}c_{i(x_i)}>0$. Existence of an infinite cluster is a tail event, as in
Lemma~\ref{lem:basic}(b), so it has probability one.
\end{proof}

\emph{Case \textup{(1)}.} The proof of~\cite[Proposition~7.2]{OAIQT} holds with $\Aut(G)$ replaced by
$\Gamma$. It uses only that the orbits are finitely many and meet every ball of radius $C_0$, that
the image of the group on one orbit is a transitive group of automorphisms of an auxiliary graph, to
which~\cite[Corollary~2.4]{TT21} applies without assuming that group closed, and an
orbit--stabilizer count. So Proposition~\ref{prop:nilpotent} holds with a subgroup $\Lambda\le\Gamma$
of finite index. Then $\Lambda$ has finitely many orbits, $q$ is constant on them, and
$\log V_+(r)=o(r)$ as in the proof of case (1) of Theorem~\ref{thm:main}. For data
$(G,\Lambda,\varrho,N)$ as in Theorem~\ref{thm:structured}, consider the statement
\begin{enumerate}[label=\textup{(H)},leftmargin=2.6em]
\item if $q'\in(0,1)^V$ is constant on $\Lambda$-orbits and $\Pp_{q'}$ has an infinite cluster with
positive probability, then so does $\Pp_{q'-\eps\1}$ for some $\eps>0$.
\end{enumerate}
Since $\Lambda\le\Gamma$, statement (H) for the data of Proposition~\ref{prop:nilpotent}
contradicts~\eqref{eq:star}, by the up-set property. We prove (H) by induction on the number $h$ of
infinite factors, as in the proof of Theorem~\ref{thm:structured}, which follows the polynomial branch
of~\cite{OAIQT}. If (H) fails for some $q$, then by the up-set property $q$
satisfies~\eqref{eq:star} with $\Lambda$ in place of $\Gamma$; we derive a contradiction, with the
following changes.
\begin{itemize}
\item If $h=0$, then $G$ is finite, which is excluded.
\item \emph{Step 2.} The bands $S_t$ are entirely closed with probability at least
$(1-q_{\max})^{J\ell}$, independently, so every cluster is finite when $q_{\max}<1$. This contradicts
$q\in\cP$, so we may fix $\phi:N\to\Z^2$ as before.
\item \emph{Step 3.} If a component $G'$ of $G[\pi^{-1}(Q)]$ carries an infinite cluster at $q$ with
positive probability, then $q|_{G'}$ has the same property on $G'$, while $q|_{G'}-\eps\1$ does not for
$\eps\in(0,\eps_0]$, because a cluster of $G'$ lies in a cluster of $G$. The group $\Lambda'$ of
Step~3 is contained in $\Lambda$, so $q|_{G'}$ is constant on $\Lambda'$-orbits, and (H) for $G'$,
which has fewer infinite factors, gives a contradiction. So at $q$ there is almost surely no infinite
open self-avoiding path with bounded $\pi$-projection.
\item \emph{Step 4.} Lemma~\ref{lem:uniqueness-orbit} for $\Lambda$ gives uniqueness at $q$.
Proposition~\ref{prop:moves} then holds with $p_c$ replaced by $q$ and its parameter
$p'\in[p_c/2,p_c)$ replaced by $q':=q^\eps$ for some $\eps\in(0,\eps_0]$: its proof uses only the
$\Lambda$-invariance of the law, uniqueness, the ray exclusion, Harris's inequality and $\theta>0$,
tail events under finite modifications, and finite-witness continuity (F1) in the final passage to
$q'$.
\item \emph{Step 5.} Appendix~\ref{app:corridors} runs at $q'$ with two changes. The constants
$(1-p_c)^{-Dk}$ and $(p_c/2)^{m+1+V_+(m)}$, in the choice of parameters and in the proof of
Proposition~\ref{prop:transfer}, become $(1-q_{\max})^{-Dk}$ and $(q_{\min}/2)^{m+1+V_+(m)}$, which is
valid because every site probability of $\Pp_{q'}$ lies in $[q_{\min}/2,q_{\max}]$. In
Propositions~\ref{prop:transfer} and~\ref{prop:exploration}, ``independent with parameter $p'$''
becomes ``independent with the marginals of $\Pp_{q'}$''; the move hypothesis is a statement about
$\Pp_{q'}$ on $G[D_*]$, and Lemma~\ref{lem:failure} allows arbitrary site probabilities.
Proposition~\ref{prop:exploration} then gives an infinite cluster at $q'$, contradicting~\eqref{eq:star}.
\end{itemize}
This proves (H), and with it case (1).

\emph{Case \textup{(2)}, $G$ amenable.} We run Hutchcroft's argument~\cite{Hut16} and the site
Burton--Keane theorem as in Section~\ref{sec:exponential}, at $q$, with
$\kappa_c(n)=\inf\{\tau_c(x,y):d(x,y)\le n\}$.
\begin{itemize}
\item \emph{Steps 1--3.} Harris's inequality gives $\kappa_{q^\eps}(m+n)\ge\kappa_{q^\eps}(m)\kappa_{q^\eps}(n)$,
and $\kappa_{q^\eps}(n)\ge(q_{\min}/2)^{n+1}>0$. For $\eps\in(0,\eps_0]$, Corollary~\ref{cor:sharpness}
with $a=q^\eps$ and $b=q^{\eps/2}$, which lies outside $\cP$ by~\eqref{eq:star}, gives
$\chi_\rho(q^\eps)<\infty$; hence $\kappa_{q^\eps}(n)|B(\rho,n)|\le\chi_\rho(q^\eps)$ and Fekete's lemma
gives $\kappa_{q^\eps}(n)\le\gr^{-n}$. As $\eps\downarrow0$, $\tau_{q^\eps}(x,y)\uparrow\tau_q(x,y)$ by
(F1), and $\kappa(n)$ is a minimum over the finitely many $\Gamma$-orbits of pairs at distance at most
$n$, so $\kappa_q(n)\le\gr^{-n}$.
\item \emph{Step 4.} A unique infinite cluster at $q$ would give $\tau_q(x,y)\ge\theta^2$ for all $x,y$
by Harris's inequality, which is impossible; so $N_\infty=\infty$ at $q$ by (F3).
\item \emph{Step 5.} Proposition~\ref{prop:BK} holds for $\Pp_q$: in Step~1 of its proof the
finite-energy bound of (F2) replaces $\min(p,1-p)^{|B(o,R-1)|}$, the orbit is $O=\Gamma u$, and
Step~3 uses the radius $C_0$ of (F3); Steps 2--4 are deterministic or use only invariance. So there
is at most one infinite cluster at $q$, contradicting Step~4.
\end{itemize}

\emph{Case \textup{(2)}, $G$ nonamenable and $\Gamma$ unimodular.} We rerun the proof
of~\cite[Theorem~8.21]{LP16} for site percolation and the group $\Gamma$. Lyons and Peres note that
the results of their Chapter~8 have such generalizations to unimodular groups $\Gamma$ acting
quasi-transitively~\cite[p.~286]{LP16}, and~\cite[Lemma~7.7]{LP16} is stated for $\Gamma$. Write
$\omega_c$ for the set of vertices open at level $c$ in the monotone coupling. By (F3) it suffices to
exclude $N_\infty\in\{1,\infty\}$ at $q$.
\begin{itemize}
\item $N_\infty=1$. Let $\omega'$ be the infinite cluster at $q$, and for each vertex $x$ choose,
independently and uniformly, a nearest vertex $W(x)\in\omega'$. Let $\xi_\eps$ be the set of edges
$\{x,y\}$ such that $W(x)$ and $W(y)$ lie in one cluster of $\omega_{q^\eps}$. The clusters of
$\omega_{q^\eps}$ are finite by~\eqref{eq:star}, and the mass-transport principle for $\Gamma$, with
mass $1$ sent from $x$ to $W(x)$, shows that every vertex equals $W(x)$ for finitely many $x$; so all
clusters of the $\Gamma$-invariant bond percolation $\xi_\eps$ are finite. Since $W(x)$ and $W(y)$ are
joined by a finite open path at level $q$, (F1) gives $\xi_\eps\uparrow E$ as $\eps\downarrow0$,
and~\cite[Corollary~8.17]{LP16} for $\Gamma$ then makes $G$ amenable, a contradiction.
\item $N_\infty=\infty$. By finite energy, as in~\cite[proof of Theorem~7.9]{LP16}, some infinite
cluster has at least three ends: opening a finite connecting set joins three infinite clusters, and
removing that set leaves three infinite pieces, because distinct site clusters are not adjacent.
Lemma~7.7 of~\cite{LP16}, applied to the edges of $G[\omega_q]$, gives a $\Gamma$-invariant random
forest $\mathcal F\subseteq G[\omega_q]$, a component of which has at least three ends with positive
probability. For $\eta\in(0,1)$, an independent
Bernoulli$(1-\eta)$ site thinning of $\omega_q$ has law $\Pp_{(1-\eta)q}$, which is dominated by
$\Pp_{q^\eps}$ with $\eps=\min(\eta,1/2)\,q_{\min}$, so it has only finite clusters. By Fubini's
theorem over rational $\eta$, the site critical point of $G[\omega_q]$, hence of every component of
$\mathcal F$, is almost surely $1$. On a
tree, site and bond critical points coincide, since the vertices other than a root correspond to
the edges to their parents; so every component of $\mathcal F$ has bond critical point $1$, which
contradicts~\cite[Theorem~8.19]{LP16} for $\Gamma$.
\end{itemize}

\emph{Case \textup{(3)}.} The graph $G$ is amenable, by fact (i) of Section~\ref{sec:prelim}, so
$\Gamma$ is unimodular~\cite[Proposition~8.14 and Exercise~8.30]{LP16}, and the mass-transport
principle~\eqref{eq:MTP} holds for $\Gamma$, with weights on $\Gamma$-orbit
representatives~\cite[Corollary~8.11]{LP16}. Let $p_*=q_{\min}/2$ and $\eps\in(0,\eps_0]$, and run
the site version of Hermon and Hutchcroft's argument~\cite{HH21} in Section~\ref{sec:intermediate} and
Appendix~\ref{app:intermediate}
under $\Pp_{q^\eps}$, with the following changes.
\begin{itemize}
\item Proposition~\ref{prop:two-cluster} is replaced by Lemma~\ref{lem:two-cluster-orbit}, which is
uniform in $\eps$.
\item In Lemma~\ref{lem:surgery}, the factor $p^{-(i-1)}$ becomes $\prod_{j<i}\bigl(q^\eps_{i(y_j)}\bigr)^{-1}\le
p_*^{-(i-1)}$.
\item In Lemma~\ref{lem:kappa}, the random root and the mass transport are those of $\Gamma$; $F$ is
diagonally $\Gamma$-invariant because $\Pp_{q^\eps}$ and the walk are, and the clusters are finite
by~\eqref{eq:star}.
\item In the proof of Theorem~\ref{thm:HH}, the path length becomes
$k=\max(1,\lceil\frac14\log_{1/p_*}n\rceil)$, so that $\sum_{j\le k-2}p_*^{-j}\le p_*^{-1}n^{1/4}$; the passage from the infimum to the supremum over $v$
costs $p_*^{-(C_0+1)}$; and Corollary~\ref{cor:sharpness}, with $a=q^\eps$ and $b=q^{\eps/2}\notin\cP$,
gives $\Psi_\beta(q^\eps)\le e\,\E_{q^\eps}\max(1,|C_\rho|)<\infty$.
\end{itemize}
The bootstrap then gives $\sup_v\E_{q^\eps}\exp[\log^\beta\max(1,|C_v|)]\le K_\beta$ uniformly in
$\eps\in(0,\eps_0]$. As $\eps\downarrow0$, $C_v(q^\eps)\uparrow C_v(q)$ by (F1), so by monotone
convergence the same bound holds at $q$. Then $|C_v|<\infty$ almost surely for every $v$, so
$q\notin\cP$, which contradicts~\eqref{eq:star}. This completes the proof of
Theorem~\ref{thm:open}.

\subsection{Proofs for Section~\ref{sec:pc-less-one}}\label{app:pc-less-one}

\begin{proof}[Proof of Corollary~\ref{cor:site-bond}]
The inequality $\pb(G)\le\ps(G)$ holds for every graph~\cite[(0.1), p.~1789]{GS98}, and
$\ps(G)\le1-(1-\pb(G))^{\Delta-1}$ for every connected graph of maximum degree
$\Delta<\infty$~\cite[Theorem~3, p.~1791]{GS98}. Quasi-transitive graphs have bounded degree. For
superlinear growth we use the theorem of Duminil-Copin, Goswami, Raoufi, Severo and
Yadin~\cite{DGRSY20} in the form stated by Hermon and Hutchcroft~\cite[Section~1]{HH21}: $0<\pb(G)<1$
for every quasi-transitive graph of superlinear volume growth.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:lattices}]
By Lemma~\ref{lem:action-growth} for $\Lambda=\Z^d$ with its standard generators and trivial
stabilizers, $|B(x,r)|\le L(2Lr+1)^d$, so $G$ is quasi-transitive with polynomial scales. Given
$\ps(G)<1$, part (a) is Theorem~\ref{thm:main}(1) together with $\ps(G)\ge1/D$
(Lemma~\ref{lem:basic}(a)); part (b) is Theorem~\ref{thm:open}(1) for the image of $\Z^d$ in
$\Aut(G)$; and part (d) is Proposition~\ref{prop:continuity}.

\emph{$\ps(G)<1$.} This follows from Corollary~\ref{cor:site-bond}; the following direct argument,
that of~\cite[proof of Theorem~7.15]{LP16}, avoids~\cite{DGRSY20}. Let $g_1,g_2$ be the first two
standard generators of $\Z^d$, write $g^z=g_1^{z_1}g_2^{z_2}$ for $z\in\Z^2$, fix a vertex $o$, and for
$i=1,2$ fix a path $P_i$ from $o$ to $g_io$ with at most $L'$ edges. Apply~\cite[Proposition~7.14]{LP16}
to the set $V$ of sites, the edge set $E(\Z^2)$ of the square lattice, and the relation
$D'\subseteq V\times E(\Z^2)$ consisting of the pairs $(a,\{z,z+e_i\})$ such that $a$ is a vertex of
$g^zP_i$. Each edge of $\Z^2$ is related to at
most $L'+1$ sites. Each site $a$ is related to at most $2(L'+1)$ edges, because for each $i$ and each
vertex $w$ of $P_i$ at most one $z$ has $g^zw=a$, the action being free. So, under $\Pp_p$ with
$p\in(0,1)$, the configuration on the edges of $\Z^2$ in which $\{z,z+e_i\}$ is open if and only if every
site of $g^zP_i$ is open stochastically dominates Bernoulli bond percolation on $\Z^2$ with parameter
$(1-(1-p)^{1/(2L'+2)})^{L'+1}$, which tends to $1$ as $p\to1$. Since $\pb(\Z^2)<1$~\cite[Theorem~7.16]{LP16},
this configuration has an infinite cluster with positive probability for $p$ close to $1$. The union of
the paths $g^zP_i$ over the edges of such a cluster is a connected open set, because $g^zP_i$ joins
$g^zo$ to $g^{z+e_i}o$, and it contains the vertices $g^zo$ of the cluster, which are distinct because
the action is free. So $\ps(G)<1$.

\emph{Part (c).} The group $\Z^d$ acts on the subdivision $\tilde G$ of the proof of
Corollary~\ref{cor:mixed} with finitely many orbits, namely the vertex orbits and the edge orbits of
$G$, and $\tilde G$ has polynomial scales by the growth estimate in that proof. As there, mixed
percolation on $G$ is site percolation on $\tilde G$, and Theorem~\ref{thm:open}(1) for $\tilde G$ and
the image of $\Z^d$ gives (c).
\end{proof}

\section{Site pivotal second moment}\label{app:pivotal}

This appendix proves the site form of the depth-first pivotal second-moment
bound~\cite[Lemma~3.3]{OAIQT}, one of the inputs that a site form of the finite interpolation
of~\cite[Section~4]{OAIQT} would need (Section~\ref{sec:discussion}). We follow the proof
of~\cite[Lemma~3.3]{OAIQT}. Two points change for sites. Deleting a pivotal site splits the rest of
the search into several branches; we use one tilted martingale for each branch
(Lemma~\ref{lem:branches}), and a single tilt for the whole phase does not suffice
(Remark~\ref{rem:single-tilt}). And a later site can touch three residual components at once, which
costs the factor $q^{-(D-1)}$ (Lemma~\ref{lem:one-query}).

\subsection{Statement}

Let $F$ be a finite simple graph of maximum degree at most $D$, let $w$ be a vertex and $B$ a
deterministic vertex set, and let $\mu$ be Bernoulli site percolation on $F$ with parameter
$0<p<1$; put $q=1-p$ and $E=\{w\lr B\}$. The \emph{site lazy depth-first search} queries $w$ first.
On reaching an open site it pushes the unqueried neighbours of that site onto a stack, in a fixed
order. It pops the last entry, skips it if it has been queried, and otherwise queries it, reaching it
if it is open. It stops on reaching a site of $B$ or on exhausting the stack. A \emph{query prefix}
records the queried sites and their states. At a query of $e$ put
\[
h=\mu(E\mid\text{prefix}),\qquad h_b=\mu(E\mid\text{prefix},\ e\text{ has state }b),\qquad
d_e=h_1-h_0.
\]
These condition only on the search's own prefix. Since $E$ is increasing, $0\le d_e\le1$. A queried
site is an \emph{actual open pivot} if it is open and closing it destroys $E$ in the full
configuration.

\begin{theorem}\label{thm:pivotal}
For the site lazy depth-first search let
\[
W=\sum_{e\text{ queried actual open pivot}}qd_e.
\]
Then
\[
\E_\mu W\le\Var_\mu(\1_E)\le\frac14,\qquad
\E_\mu W^2\le\bigl(1+2q^{-(D-1)}\bigr)\Var_\mu(\1_E)\le\frac{1+2q^{-(D-1)}}4.
\]
If $q\ge p_*>0$, then $\E_\mu W^2\le(1+2p_*^{-(D-1)})/4$ and
$\E_\mu[W(1+W)]\le(1+p_*^{-(D-1)})/2$.
\end{theorem}

The bond bound is $\E W\le1$ and $\E W^2\le3$~\cite[Lemma~3.3]{OAIQT}. The estimate for pairs of
pivots is the following lemma, proved in Section~\ref{app:pivotal-assembly}.

\begin{lemma}[Pair bound]\label{lem:pair}
For every query $f$, with the prefix of $f$ fixed and $f$ open,
\[
\E\Bigl[\1\{f\text{ actual pivot}\}\sum_{e\text{ later actual open pivot}}qd_e\Bigm|
\text{prefix of }f,\ f\text{ open}\Bigr]\le q^{-(D-1)}d_f,
\]
and the left side is at most $d_f$ when $f=w$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:pivotal}]
The claims are immediate if $w\in B$ or $B=\varnothing$. Along the search the conditional
probabilities $h$ form a martingale, and at a query of $e$ its conditional variance increment is
$pqd_e^2$. The search decides $E$: it stops on reaching a site of $B$, and otherwise it has reached the
whole open cluster of $w$ and queried its outer boundary without reaching $B$. Hence
\begin{equation}\label{eq:pivotal-budget}
\E_\mu\sum_{e\text{ queried}}pqd_e^2=\Var_\mu(\1_E)\le\frac14.
\end{equation}
Given the prefix before $e$, the probability that $e$ is an actual open pivot is $pd_e$, since the
state of $e$ is independent of the prefix and $d_e$ is the conditional probability that it decides
$E$. So $\E W=\E\sum_epd_e\cdot qd_e$ is the left side of~\eqref{eq:pivotal-budget}. The diagonal
terms of $\E W^2$ are $\E\sum_epd_e(qd_e)^2\le\Var_\mu(\1_E)$. For the cross terms, condition on the
prefix of an earlier pivot $f$; it is open with probability $p$, and Lemma~\ref{lem:pair} bounds the
rest, so the sum over ordered pairs is at most $q^{-(D-1)}\E\sum_fpqd_f^2=q^{-(D-1)}\Var_\mu(\1_E)$.
Hence $\E W^2\le(1+2q^{-(D-1)})\Var_\mu(\1_E)$. The last assertions follow from
$\Var_\mu(\1_E)\le1/4$ and $\E W+\E W^2\le(2+2q^{-(D-1)})/4$.
\end{proof}

\subsection{Avoidance for sites}

For a set $Z$ of vertices of a graph, let $C(Z)$ be the set of vertices joined to $Z$ by a path of open
sites, with $Z\subseteq C(Z)$ when the sites of $Z$ are declared open. Sets of vertices are ordered by
inclusion. The next lemma is the site form of~\cite[Lemma~3.2]{OAIQT}, and its proof is the
alternating-update argument there, which is the method of van den Berg, H\"aggstr\"om and
Kahn~\cite[Section~2.1]{vdBHK06}.

\begin{lemma}[Site avoidance]\label{lem:site-avoidance}
Let $H$ be a finite graph, let $X$ and $Y$ be disjoint nonempty vertex sets whose sites are declared
open, and let every other site $v$ be open independently with probability $p_v\in(0,1)$. Assume that
$\Pp(X\nlr Y)>0$. Conditional on $X\nlr Y$, the sets $C(X)$ and $C(Y)$ are each associated, and
\[
\Cov\bigl(f(C(X)),g(C(Y))\bigm|X\nlr Y\bigr)\le0
\]
for increasing functions $f$ and $g$.
\end{lemma}

Increasing functions of $C$ include ``$C$ meets $N(e)$'' and ``$S$ and $b$ lie in one component of
$H[C]$'': every site of $C(Z)$ is open, and the components of $H[C(Z)]$ are the open clusters of the
roots. Unlike for bonds, no edge data are needed.

\begin{proof}
\emph{Exact objects.} Call $K$ admissible if $\Pp(C(X)=K,\ X\nlr Y)>0$; then $X\subseteq K$, each
component of $H[K]$ meets $X$, and $K\cup\partial K$ misses $Y$. For such $K$,
$\{C(X)=K\}=\{K\setminus X\text{ open}\}\cap\{\partial K\text{ closed}\}$; this event implies $X\nlr Y$
and depends only on the sites of $K\cup\partial K$. So, given $C(X)=K$ under the conditioned law, the
sites off $K\cup\partial K$ are still independent, and $C(Y)$ is the cluster of $Y$ in
$H-(K\cup\partial K)$, since open paths from $Y$ cannot cross the closed set $\partial K$. Call this law
$\lambda_K$.

\emph{Monotonicity.} If $K\subseteq K'$, then $K\cup\partial K\subseteq K'\cup\partial K'$: a vertex of
$\partial K$ is adjacent to $K\subseteq K'$, so it lies in $K'$ or in $\partial K'$. In one
configuration the cluster of $Y$ in $H-(K'\cup\partial K')$ is contained in that in
$H-(K\cup\partial K)$. So $K\mapsto\E_{\lambda_K}g$ is decreasing on admissible $K$ for increasing
$g$; a monotone function on a subposet of a finite poset extends monotonically, which is all that is
used below.

\emph{Harris.} Under $\lambda_K$, $C(Y)$ is an increasing function of independent sites, so
increasing functions of it are positively correlated.

\emph{The chain.} Let $\varrho$ be the joint law of $(C(X),C(Y))$ given $X\nlr Y$; its two
conditional laws are $\lambda_K$ and the symmetric $\lambda'_L$. The two-step chain on the values of
$C(X)$ has the marginal $\varrho_X$ as a stationary law. For every admissible $L$, the set $\partial X$
misses $L$, since a site of $L$ in $\partial X$ would join $X$ to $Y$; so
$\lambda'_L(\{X\})=\prod_{v\in\partial X\setminus\partial L}(1-p_v)\ge\kappa:=\prod_{v\notin X\cup Y}(1-p_v)>0$.
The set $X$ itself is admissible, because $\Pp(X\nlr Y)>0$ forces $X$ to be nonadjacent to $Y$. By
Doeblin's argument, $\|\delta_XM^n-\varrho_X\|_{\mathrm{TV}}\le(1-\kappa)^n$, where $M$ is the two-step
kernel.

\emph{Association propagates.} If $K$ has an associated law $\nu$, then for increasing $g_1,g_2$ of the
next object,
$\Cov(g_1,g_2)=\E_\nu\Cov_{\lambda_K}(g_1,g_2)+\Cov_\nu(\E_{\lambda_K}g_1,\E_{\lambda_K}g_2)\ge0$, by
Harris and because the conditional means are two decreasing functions of an associated variable. The
same holds for the half-step from $Y$ to $X$. A point mass is associated, and association passes to
limits in total variation on a finite space; so $\varrho_X$ is associated, and so is
$\varrho_Y=\varrho_XP_{X\to Y}$.

\emph{Cross covariance.}
$\Cov_\varrho(f(C(X)),g(C(Y)))=\Cov_{\varrho_X}(f(K),\E_{\lambda_K}g)\le0$, since $f$ is increasing and
$K\mapsto\E_{\lambda_K}g$ is decreasing.
\end{proof}

\subsection{The branches of a pivotal site}

Fix a query $f$ with its prefix, and suppose that $f$ is open; if $f\in B$ the search stops at $f$
and there is nothing to prove. Let $A$ be the set of sites reached before $f$. If $f=w$ it is empty;
otherwise it is connected and open, contains $w$ and the site that pushed $f$, and contains no site of
$B$. On reaching $f$ the search
pushes the unqueried neighbours $z_1,\dots,z_k$ of $f$. The \emph{phase} of $f$ is the part of the
search until these entries have all been popped. Popping an entry $z_j$ that is still unqueried starts
\emph{branch} $j$, which queries $z_j$ and, if $z_j$ is open, explores from it. Connections ``in
$F\setminus f$'' are connections in the graph $F$ with $f$ deleted.

\begin{lemma}[Branches]\label{lem:branches}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Branch $j$ explores exactly the open cluster of $z_j$ in $F$ minus the sites reached before
$z_j$ is popped and the sites queried closed, up to the stop at $B$. It ends either on reaching $B$,
when it \emph{succeeds} and the search stops, or when the entries it pushed are exhausted, when it is
\emph{completed}.
\item A completed branch $S_i$ is not adjacent to any site reached later in the phase. Its neighbours
outside $S_i$ are queried closed or lie in $A\cup\{f\}$. So in $F\setminus f$ the set $S_i$ is joined
to $A$ if and only if it is adjacent to a site of $A$, and otherwise it is an open cluster of
$F\setminus f$ cut off from all other sites.
\item At the start of branch $j$ let $\hat A_j$ be the union of $A$ and the completed branches adjacent
to $A$. It is connected and open, and in $F\setminus f$ the open cluster of $A$ equals that of
$\hat A_j$.
\item Let $\pi_j$ be the prefix when branch $j$ starts, let
$U_j=\{\hat A_j\nlr\{z_j\}\cup B\text{ in }F\setminus f\}$, and put $U_{j,\mathrm{init}}=\mu(U_j\mid\pi_j)$
and $r_{j,\mathrm{init}}=\mu(z_j\lr B\text{ in }F\setminus f\mid\pi_j,U_j)$. Then, given $f$ open,
\[
\mu(f\text{ actual pivot},\ \text{branch }j\text{ succeeds}\mid\pi_j)
=\mu(U_j,\ z_j\lr B\text{ in }F\setminus f\mid\pi_j)=U_{j,\mathrm{init}}\,r_{j,\mathrm{init}},
\]
and
$\sum_j\E\bigl[\1\{\text{branch }j\text{ starts}\}U_{j,\mathrm{init}}r_{j,\mathrm{init}}\bigm|
\text{prefix of }f,\ f\text{ open}\bigr]=d_f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Branch $j$ runs on the part of the stack above the entry $z_j$. Every site it reaches pushes all
its unqueried neighbours, and these entries are popped, hence queried, before that part is exhausted.
By induction along open paths, the branch reaches exactly the sites joined to $z_j$ by open paths that
avoid the sites reached earlier and the sites queried closed.

(b) When branch $i$ is completed, every neighbour of $S_i$ has been queried; a site reached later was
unqueried at that time, so it is not adjacent to $S_i$. The reached neighbours of $S_i$ were reached
before branch $i$, so they lie in $A$, in $\{f\}$ or in an earlier completed branch, and the last case
is excluded by the first assertion for that branch. Since $A$ is connected, the second assertion
follows.

(c) Each added branch is connected, open and adjacent to $A$. By (b) the other completed branches are
cut off in $F\setminus f$.

(d) Since $E$ is increasing and the state of $f$ is independent of the unqueried sites,
$d_f=\mu(f\text{ pivotal}\mid\text{prefix of }f)$, and $f$ is an actual pivot when it is open and
pivotal. With $f$ open, $f$ is pivotal if and only if, in $F\setminus f$, $A\nlr B$ and some neighbour
$z\notin A$ of $f$ has $z\lr B$: with $f$ closed the cluster of $w$ is the cluster of $A$ in
$F\setminus f$, and with $f$ open it also contains $f$ and the clusters of the open neighbours of $f$.
Such a $z$ is open and not in $A$, so it was unqueried when $f$ was reached, and it is one of
$z_1,\dots,z_k$.

At $\pi_j$, suppose that $A\nlr B$ in $F\setminus f$. If $z_j\lr B$ in $F\setminus f$, the open cluster
of $z_j$ in $F\setminus f$ avoids $\hat A_j$ (otherwise $\hat A_j\lr B$, hence $A\lr B$), the cut-off
branches (which contain no site of $B$), $f$ and the sites queried closed; so it lies in the graph
explored by branch $j$, and branch $j$ reaches $B$. Conversely, if branch $j$ succeeds, then
$z_j\lr B$ in $F\setminus f$, and $A\nlr B$ together with $z_j\lr B$ gives $\hat A_j\nlr z_j$. This proves
the identity. If $f$ is an actual pivot, some branch succeeds: take $z$ as above; if its entry is popped
unqueried, its own branch succeeds, and otherwise $z$ was reached in an earlier branch, whose explored
set contains the open cluster of $z$ in $F\setminus f$ by the same argument. The branches run one after
another and the search stops at the first success, so the events that branch $j$ succeeds are disjoint.
Averaging over $\pi_j$ and summing over $j$ gives the last assertion.
\end{proof}

\subsection{One query inside a branch}

Fix a branch $j$ and a query $e$ of it, with prefix $\pi_e$. Let $U_0$ and $U_1$ be the conditional
probabilities of $U_j$ given $\pi_e$ with $e$ closed and open, $U_{\mathrm{pre}}=qU_0+pU_1$, and let
$r_0,r_1$ be the corresponding conditional probabilities of $z_j\lr B$ in $F\setminus f$ given $U_j$.

\begin{lemma}\label{lem:one-query}
Suppose $f\ne w$, let $e$ be a query of branch $j$, and let
\[
P_{fe}=\mu(f\text{ and }e\text{ are both actual open pivots}\mid\pi_e).
\]
If $P_{fe}>0$, then $U_1>0$ and
\[
pq\,\frac{U_0U_1}{U_{\mathrm{pre}}}\,(r_1-r_0)^2\ge q^{D-1}P_{fe}\,qd_e.
\]
\end{lemma}

\begin{proof}
\emph{The residual graph.} First let $e\ne z_j$. Then $e$ was pushed by a site reached in branch $j$,
its \emph{tail}. Let $H$ be the graph obtained from $F$ by deleting $f$, $e$, the sites queried closed
and the cut-off completed branches, and by adding an auxiliary vertex $b^*$ adjacent to every
remaining site of $B$. Keep $\hat A=\hat A_j$ and the set $S$ of sites reached in branch $j$ so far as
deterministically open roots; $S$ is nonempty and connected, and contains $z_j$ and the tail of $e$.
The vertex $b^*$ is open, and a vertex is joined to $b^*$ exactly when it is joined to an open site of
$B$. All other sites of $H$ are unqueried and, given $\pi_e$, independent with parameter $p$. Deleting
the cut-off branches changes no event below, by Lemma~\ref{lem:branches}(b). If $S$ is adjacent to
$\hat A$, then $U_j$ has failed and every quantity below vanishes; assume not. For a root set $X$ write
$X\sim e$ if the component of $X$ in $H$ contains a neighbour of $e$, and $X\sim f$ likewise; note
that $S\sim e$. Let
\[
\begin{array}{c|cccc}
\text{components of }\hat A,S,b^*&\text{all separate}&S,b^*\text{ only}&\hat A,S\text{ only}\\\hline
\text{probability}&u&v&x
\end{array}
\]
and
\[
\begin{aligned}
\tilde\alpha&=\Pp(\text{all separate},\ b^*\sim e,\ \hat A\not\sim e),&
\tilde\tau&=\Pp(\text{all separate},\ b^*\sim e,\ \hat A\sim e),\\
\beta&=\Pp(\text{all separate},\ \hat A\sim e),&
\gamma&=\Pp(S,b^*\text{ only},\ \hat A\sim e),\\
\sigma&=\Pp(\hat A,S\text{ only},\ b^*\sim e).
\end{aligned}
\]
The neighbours of $f$ in $H$ are the site of $A$ that pushed $f$, $z_j\in S$, and the pending
neighbours $z_i$; so $b^*\sim f$ holds if and only if the component of $b^*$ is that of $\hat A$ or of
$S$, or contains a pending neighbour of $f$.

\emph{Step 1: the pair event.} With $f$ open and $e$ closed, the open cluster of $w$ consists of the
component of $\hat A$, the site $f$, and the components of the neighbours of $f$, so $E$ holds if and
only if $b^*\sim f$. With $e$ also open, the cluster absorbs $e$ and the components of its neighbours,
among them $S$; so $e$ is pivotal if and only if $b^*\not\sim f$ and $b^*\sim e$. With $f$ closed and
$e$ open, the cluster of $w$ is the component of $\hat A$, together with $e$ and the components of its
neighbours if $\hat A\sim e$; given $b^*\not\sim f$ and $b^*\sim e$, $E$ then fails if and only if
$\hat A\not\sim e$. Hence
\[
\mu(f\text{ and }e\text{ both actual open pivots}\mid\pi_e)=p\alpha,\qquad
\alpha=\Pp(b^*\sim e,\ b^*\not\sim f,\ \hat A\not\sim e)\le\tilde\alpha,
\]
since $b^*\not\sim f$ separates the component of $b^*$ from those of $\hat A$ and $S$, and
$\hat A\not\sim e$ together with $S\sim e$ separates those of $\hat A$ and $S$.

\emph{Step 2: the weight.} With $f$ open, $d_e=\Pp(b^*\not\sim f,\ b^*\sim e)$. Since $b^*\not\sim f$
separates $b^*$ from $\hat A$ and $S$, $d_e\le\tilde\alpha+\tilde\tau+\sigma$. (Dropping the
condition that the component of $b^*$ misses the pending neighbours of $f$ only enlarges the bound.)

\emph{Step 3: triple points.} We show $\tilde\tau\le(q^{-(D-1)}-1)\tilde\alpha$. If $e$ has a
neighbour in $\hat A$, which by Lemma~\ref{lem:branches}(b) lies in $A$, then $\hat A\sim e$ always,
$\tilde\alpha=0$ and the pair probability vanishes. Otherwise, on the event defining $\tilde\tau$, let
$T$ be the set of neighbours of $e$ in the component of $\hat A$. They are unqueried open sites, not the
tail of $e$ (which lies in $S$), not $b^*$ or a site of $B$, and not $f$; so $1\le|T|\le D-1$. Closing
$T$ keeps the three components separate, does not change the component of $b^*$ (no site of $T$ is in
it or adjacent to it), and so keeps $b^*\sim e$, while the new component of $\hat A$ has no neighbour of
$e$. The image lies in the event defining $\tilde\alpha$. The map $\omega\mapsto(\omega',T)$ is
injective and $\mu(\omega)=(p/q)^{|T|}\mu(\omega')$; summing over nonempty $T$ inside a set of at most
$D-1$ sites gives the factor $(1+p/q)^{D-1}-1=q^{-(D-1)}-1$.

\emph{Step 4: avoidance and Harris.} Apply Lemma~\ref{lem:site-avoidance} in $H$ to the roots $\hat A$
and $S\cup\{b^*\}$, whose separation has probability $u+v$, with the increasing events $\hat A\sim e$
and ``$S$ and $b^*$ lie in one component'': it gives $\gamma(u+v)\le(\beta+\gamma)v$, that is,
$\gamma u\le v\beta$. With the roots $\{b^*\}$ and $\hat A\cup S$, whose separation has probability
$u+x$, and the events $b^*\sim e$ and ``$\hat A$ and $S$ lie in one component'', it gives
$\sigma(u+x)\le x(\tilde\alpha+\tilde\tau+\sigma)$, that is, $\sigma u\le x(\tilde\alpha+\tilde\tau)$.
The two decreasing events $\{\hat A\nlr S\cup\{b^*\}\}$ and $\{b^*\nlr\hat A\cup S\}$ have intersection of
probability $u$, so Harris's inequality gives $u\ge(u+v)(u+x)$.

\emph{Step 5: comparison.} If $u>0$, Steps 2--4 give
\[
d_e\le(\tilde\alpha+\tilde\tau)\frac{u+x}{u}\le\frac{\tilde\alpha+\tilde\tau}{u+v}
\le q^{-(D-1)}\frac{\tilde\alpha}{u+v}.
\]
If $u=0$, then $\tilde\alpha=0$.

\emph{Step 6: the tilted increment.} Given $\pi_e$, the event $U_j$ holds if and only if, in $H$, the
component of $\hat A$ is separate from $S$ and from $b^*$. With $e$ closed, $U_0=u+v$ and
$U_j\cap\{z_j\lr B\}$ has probability $v$. With $e$ open, $e$ joins the components it touches, $S$
among them, so $U_j$ fails if and only if it failed before or $\hat A\sim e$: $U_1=U_0-\beta-\gamma$,
and $U_j\cap\{z_j\lr B\}$ has probability $v-\gamma+\tilde\alpha$. Hence, if $U_1>0$,
\[
r_1-r_0=\frac{U_0\tilde\alpha+v\beta-u\gamma}{U_0U_1}\ge\frac{\tilde\alpha}{U_1}
\]
by Step 4, and $U_1\ge u-\beta=\Pp(\text{all separate},\ \hat A\not\sim e)\ge\tilde\alpha$.

\emph{Step 7: conversion.} If the pair probability is positive, then $\tilde\alpha>0$, so $u>0$ and
$U_1\ge\tilde\alpha>0$. Since $U_1,U_{\mathrm{pre}}\le U_0$, Steps 6, 5 and 1 give
\[
pq\frac{U_0U_1}{U_{\mathrm{pre}}}(r_1-r_0)^2\ge pq\frac{U_0\tilde\alpha^2}{U_{\mathrm{pre}}U_1}
\ge pq\frac{\tilde\alpha^2}{U_0}\ge pq\,q^{D-1}\tilde\alpha\,d_e
\ge q^{D-1}\,p\alpha\,qd_e.
\]

\emph{The first query of a branch.} Let $e=z_j$; then $S$ is empty. Let $H$ be as above with $f$ and
$z_j$ deleted and the roots $\hat A$ and $b^*$. With $z_j$ closed, $U_j=\{\hat A\nlr B\}$, so
$U_0=\Pp(\hat A\nlr b^*)$ and $r_0=0$. With $z_j$ open, $U_1=\Pp(\hat A\nlr b^*,\ \hat A\not\sim z_j)$,
and $U_j\cap\{z_j\lr B\}$ has probability
$R_1:=\Pp(\hat A\nlr b^*,\ \hat A\not\sim z_j,\ b^*\sim z_j)$, so $r_1=R_1/U_1$. As in Step 1, the pair
probability is $p\,\Pp(b^*\sim z_j,\ b^*\not\sim f,\ \hat A\not\sim z_j)\le pR_1$, where $b^*\sim f$
now refers to the neighbours of $f$ other than $z_j$. As in Step 2,
$d_{z_j}=\Pp(b^*\not\sim f,\ b^*\sim z_j)\le R_1+\tau_0$ with
$\tau_0=\Pp(\hat A\nlr b^*,\ b^*\sim z_j,\ \hat A\sim z_j)$, and the closing map of Step 3, applied to
the at most $D-1$ neighbours of $z_j$ other than $f$, gives $\tau_0\le(q^{-(D-1)}-1)R_1$; if one of
these neighbours lies in $\hat A$, it lies in $A$, and then $R_1=0$ and the pair probability vanishes.
So $d_{z_j}\le q^{-(D-1)}R_1$, and
\[
pq\frac{U_0U_1}{U_{\mathrm{pre}}}\Bigl(\frac{R_1}{U_1}\Bigr)^2\ge pq\frac{R_1^2}{U_1}\ge pqR_1^2
\ge q^{D-1}\,pR_1\,qd_{z_j}.
\]
No avoidance is needed at this query.
\end{proof}

\subsection{Assembly}\label{app:pivotal-assembly}

\begin{proof}[Proof of Lemma~\ref{lem:pair}]
Let $f\ne w$ first. By the tower property the left side is the sum over later queries $e$ of
$\E[\mu(f\text{ and }e\text{ both actual open pivots}\mid\pi_e)\,qd_e]$. If $f$ is an actual pivot,
the phase succeeds by Lemma~\ref{lem:branches}(d), so no query follows the phase; and every query of
the phase belongs to a branch. After a failed phase $f$ is not pivotal, since every neighbour of $f$
outside $A$ that is joined to $B$ in $F\setminus f$ lies in a completed branch; so those terms vanish.

Fix a branch $j$ that starts. If $U_{j,\mathrm{init}}=0$, then $U_0=0$ at every later prefix of the
branch, and the branch carries no pair weight by Lemma~\ref{lem:one-query}; so let
$U_{j,\mathrm{init}}>0$. Let $Q_j=\mu(\,\cdot\mid\pi_j,U_j)$ and let
$r_t=Q_j(z_j\lr B\text{ in }F\setminus f\mid\pi_t)$ along the queries of branch $j$. By Bayes's
formula $Q_j(\pi_t)=\mu(\pi_t\mid\pi_j)\,U_{\mathrm{pre}}(\pi_t)/U_{j,\mathrm{init}}$, and under $Q_j$
the queried site is open with probability $pU_1/U_{\mathrm{pre}}$ and closed with probability
$qU_0/U_{\mathrm{pre}}$. So $r$ is a bounded $Q_j$-martingale, and multiplying its variance budget by
$U_{j,\mathrm{init}}$ gives
\[
\E_\mu\Bigl[\sum_{e\text{ in branch }j}pq\frac{U_0U_1}{U_{\mathrm{pre}}}(r_1-r_0)^2\Bigm|\pi_j\Bigr]
=U_{j,\mathrm{init}}\,\E_{Q_j}\Bigl[\sum_e\Var_{Q_j}(\text{increment at }e)\Bigr]
\le U_{j,\mathrm{init}}\,r_{j,\mathrm{init}}.
\]
Prefixes with $U_{\mathrm{pre}}=0$ have $U_0=0$, hence carry no pair weight. By
Lemma~\ref{lem:one-query}, the sum over the queries $e$ of branch $j$ of
$\E[\mu(f\text{ and }e\text{ both actual open pivots}\mid\pi_e)\,qd_e\mid\pi_j]$ is at most
$q^{-(D-1)}U_{j,\mathrm{init}}r_{j,\mathrm{init}}$. Each branch is paid from its own budget, so
summing over $j$ and using Lemma~\ref{lem:branches}(d) bounds the left side by $q^{-(D-1)}d_f$.

Now let $f=w$. Then $A$ and $\hat A_j$ are empty, $U_j$ is the sure event and
$U_0=U_1=U_{\mathrm{pre}}=1$. At a query $e\ne z_j$ of branch $j$, in the residual graph with the roots
$S$ and $b^*$,
$r_1-r_0=\Pp(S\nlr b^*,\ b^*\sim e)=:\tilde\alpha$, $d_e=\Pp(b^*\not\sim w,\ b^*\sim e)\le\tilde\alpha$,
and the probability that $w$ and $e$ are both actual open pivots is $pd_e$, because $w$ is pivotal
whenever $E$ holds. So $pq(r_1-r_0)^2\ge pq\tilde\alpha d_e\ge pd_e\,qd_e$. At the first query of a
branch, $r_1-r_0=\Pp(b^*\sim z_j)\ge d_{z_j}$, with the same conclusion. The budgets add up to
$\sum_j\E[\1\{\text{branch }j\text{ starts}\}r_{j,\mathrm{init}}]=\mu(E\mid w\text{ open})=d_w$, so the
bound holds without the factor $q^{-(D-1)}$.
\end{proof}

\begin{remark}[Why one tilt per branch]\label{rem:single-tilt}
The event $U'=\{A\nlr B\text{ in }F\setminus f\}$ contains the event that $f$ is pivotal and satisfies
$\mu(U'\mid\cdot)\,\mu(\text{some neighbour of }f\text{ outside }A\lr B\mid\cdot,U')=d_f$ at the start of
the phase, so it is the natural analogue of the bond tilt~\cite[proof of Lemma~3.3]{OAIQT}. Tilting the
whole phase by $U'$ does not work. At a query $e$, in the residual graph with $f$ and $e$ deleted and
with $b^*\sim f$ and $A\sim e$ as above, let
$\alpha'=\Pp(b^*\sim e,\ b^*\not\sim f,\ A\not\sim e)$,
$\delta'=\Pp(b^*\sim e,\ b^*\not\sim f,\ A\sim e)$,
$\gamma''=\Pp(A\nlr b^*,\ b^*\sim f,\ A\sim e,\ b^*\sim e)$,
$u'=\Pp(A\nlr b^*,\ b^*\not\sim f)$, $R'_0=\Pp(A\nlr b^*,\ b^*\sim f)$, $U'_0=u'+R'_0$ and
$U'_1=U'_0-\gamma''-\delta'$. The tilted increment is
\[
r'_1-r'_0=\frac{U'_0\alpha'+R'_0\delta'-u'\gamma''}{U'_0U'_1},
\]
and its positivity needs $\gamma''u'\le R'_0\delta'$, that is, a negative correlation between
$\{b^*\sim f\}$ and $\{A\sim e,\ b^*\sim e\}$ given $A\nlr B$. Both events increase with the cluster of
$b^*$, so Lemma~\ref{lem:site-avoidance} does not give it, and it fails in a reachable state. Take
vertices $w,f,c,z_i,z_j,e,d$ with edges $wf$, $wc$, $ce$, $fz_j$, $z_je$, $fz_i$, $z_id$, $ed$, and
$B=\{d\}$. Let $w$ push $c$ and then $f$, let $f$ be open and push $z_i$ and then $z_j$, and let $z_j$
be open and push $e$. At the query of $e$, with $\Pp'=\Pp(\,\cdot\mid A\nlr B)$,
\[
\Pp'(b^*\sim f,\ A\sim e,\ b^*\sim e)=p^3>p^4=\Pp'(b^*\sim f)\,\Pp'(A\sim e,\ b^*\sim e).
\]
At $p=1/2$ the single-tilt converted variance at this query is $1/672$, below the pair term
$1/128$. The tilts of Lemma~\ref{lem:branches} avoid the problem: when branch $j$ runs, each earlier
branch has been merged into $\hat A_j$ or cut off, so its root $z_j$ plays the role of the bond
seed.
\end{remark}

\end{document}